%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\makeatletter
\AddToHook{cmd/paragraph/before}{\if@inlabel\leavevmode\par\fi}
\newcommand{\proofstep}[1]{\if@inlabel\leavevmode\else\par\fi\textbf{#1}\enspace}
\makeatother

\newcommand{\rev}{88450d3e4744aed552f3ca8af03589861e62b17f08e80a5fe7777de69b934705}
\newcommand{\revP}{main}

\newcommand{\lettered}[1]{\addtocounter{theorem}{-1}\renewcommand{\thetheorem}{#1}%
  \renewcommand{\theHtheorem}{main.#1}}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\nset}[1]{[#1]}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\op}[1]{#1^{\mathrm{op}}}
\newcommand{\nc}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\fs}[2]{#1^{(#2)}}
\newcommand{\Mat}[3]{\mathrm M_{#1\times #2}(#3)}
\newcommand{\cf}[2][]{D^{#1}_{#2}}
\newcommand{\tr}{\mathcal R}
\newcommand{\trof}{\iota}
\newcommand{\resX}[1]{#1_{X}}
\newcommand{\tw}[2]{#1^{#2}}
\newcommand{\ls}[1]{#1(\!(z)\!)}
\newcommand{\flt}[1]{#1^{\flat}}
\newcommand{\scx}[2]{#2_{#1}}
\newcommand{\Gn}[1]{G_{#1}}
\newcommand{\Pres}[1]{P_{#1}}
\newcommand{\loops}[2]{\Lambda_{#1}(#2)}
\newcommand{\fg}[2]{\pi(#1,#2)}
\newcommand{\pw}[1]{\overline{#1}}
\newcommand{\ho}[1]{\simeq_{#1}}
\newcommand{\pcl}[1]{[#1]}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\ir}{ir}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\edges}{edges}

\title{Hughes-free division rings for graphs of groups and coherence of one-relator group algebras}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Hughes-free division rings for graphs of groups}

\hypersetup{
  pdftitle={Hughes-free division rings for graphs of groups and coherence of one-relator group algebras},
  pdfauthor={Yifeng Li},
  pdfsubject={Let a locally indicable group G act on a tree without inversions, with arbitrary edge stabilisers, and let K*G be a crossed product of a division ring K with G whose restrictions to the vertex stabilisers have Hughes-free division rings D\_v; the tree ring, generated by K*G and the D\_v subject to the relations conjugating D\_v onto D\_gv by the distinguished units, has a universal division ring of fractions, and the restriction of every universal representation of the tree ring to K*G is Hughes-free; for every one-relator group G on an arbitrary generating set, every subgroup H of G and every field k the group algebra k[H] is left and right coherent, and if G is torsion-free every subgroup of G is Hughes-free embeddable; for a reducible polygonal two-complex with finitely many disks and without proper powers, the group algebra over every field of every subgroup of its fundamental group is left and right coherent, every such subgroup algebra has a Linnell homomorphism to a division ring, and every Linnell homomorphism has right flat dimension at most one; further results concern one-relator products of locally indicable groups, the Lewin property for trees with locally cyclic edge stabilisers, and Linnell division rings for groups acting on trees whose finitely generated subgroups are virtually locally indicable; all results are formalised in Lean 4 with Mathlib},
  pdfkeywords={Hughes-free division rings, locally indicable groups, crossed products, groups acting on trees, universal division rings of fractions, Linnell division rings, one-relator groups, coherent rings, formal verification}
}

\AtBeginBibliography{\raggedright}
\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let a locally indicable group $G$ act on a tree without inversions, with arbitrary edge
stabilisers, and let $K*G$ be a crossed product of a division ring $K$ with $G$ whose restrictions
to the vertex stabilisers $G_v$ have Hughes-free division rings $D_v$. Then the ring
generated by $K*G$ and the $D_v$, amalgamated over the restricted crossed products and subject to
$u_gD_vu_g^{-1}=D_{gv}$ along every intertwining isomorphism, which we call the tree ring, has a
universal division ring of
fractions. The restriction of every universal representation of this tree ring to $K*G$ is
Hughes-free. Over every field $k$, the group algebra $k[H]$ of every subgroup $H$ of a one-relator group $F(I)/\nc{r}$ on an
arbitrary set $I$ is left and right coherent, and every subgroup of a torsion-free one-relator group
is Hughes-free embeddable. For a reducible polygonal two-complex with finitely many disks and
without proper powers, the group algebra over every field of every subgroup of its fundamental group
is left and right coherent; every such subgroup algebra has a Linnell homomorphism to a division
ring, and every Linnell homomorphism has right flat dimension at most one. We also prove a relative
Hughes-free criterion for subgroups of one-relator products of locally indicable groups,
inheritance of the Lewin property along trees with locally cyclic edge stabilisers, and, for tree
actions of groups whose finitely generated subgroups are virtually locally indicable, that a crossed
product has a Linnell division ring, unique up to unique isomorphism, exactly when its vertex
restrictions have one. All results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{Crossed products, trees and paths}\label{sec:defs}

\input{sections/defs}

\section{A character for each matrix}\label{sec:test}

\input{sections/test}

\section{The Sylvester inequality on a tree}\label{sec:tree}

\input{sections/tree}

\section{Edge derivations and the proof of Theorem~A}\label{sec:edge}

\input{sections/edge}

\section{Locally cyclic edges and the proof of Theorem~E}\label{sec:lewin}

\input{sections/lewin}

\section{Finite-index comparison and the proof of Theorem~F}\label{sec:descent}

\input{sections/descent}

\section{Relative combination and the proof of Theorem~C}\label{sec:relator}

\input{sections/relator}

\section{Independent boundaries in arbitrary characteristic}\label{sec:fox}

\input{sections/fox}

\section{Disk attachment and the proof of Theorem~D}\label{sec:disks}

\input{sections/disks}

\section{One-relator group algebras and the proof of Theorem~B}\label{sec:one}

\input{sections/one}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Let $G$ be a torsion-free one-relator group. By \cref{thm:B}, every crossed product of a
division ring with $G$ has a Hughes-free division representation. Is $G$ a Lewin group, that is,
is that representation universal over the crossed product?
\item Let a locally indicable group $G$ act on a tree without inversions, with arbitrary edge
stabilisers, and suppose that every vertex stabiliser is a Lewin group. Is $G$ a Lewin group?
\item Let $G$ act on a tree without inversions and let $X$ be a crossed product of a division ring
with $G$ such that every vertex restriction has a Linnell division representation. Without the
hypothesis of \cref{thm:F} on the finitely generated subgroups of $G$, does the tree ring of a
family of Linnell vertex representations have a universal division representation whose
restriction to $X$ is Linnell?
\item In \cref{thm:D}(iii), can the hypothesis on a finite quotient in which the image of $w$ has
order $n$ be omitted?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Proofs of \texorpdfstring{\cref{lem:staggered} and \cref{prop:deletion}}{the staggering lemma and the deletion proposition}}\label{app:deletion}

\input{sections/appendix-deletion}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts or its proof passes
through unnumbered steps, and the files that contain them. A path such as
\texttt{B0192/Statements/Main.lean} denotes the file \path{batches/B0192/B0192/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0192}, and the names in it are relative to the namespace \texttt{B0192}. A path such as
\texttt{P0071/Theorems.lean} denotes the file \path{papers/P0071/lean/P0071/Theorems.lean} of the
Lake project \texttt{papers/P0071/lean} of \cite{li2026math}, which requires Mathlib and batch
\texttt{B0192}, and the names in it are relative to the namespace \texttt{P0071}. The declarations of a row are declarations of batch \texttt{B0192}, except those in
files \texttt{P0071/\dots}, which are declarations of that Lake project; the latter restate the
lettered theorems and prove those numbered statements that combine or specialise declarations of the
batch.

\input{leanmap}

\end{document}

%% file: sections/intro.tex
All notions are those of \cref{sec:defs}, except coherence and right flat dimension
(\cref{def:coherent}) and polygonal complexes (\cref{def:complex}). For a crossed product $X$ of a
division ring with a group acting on a tree, Fisher and Sánchez-Peralta construct a division ring
containing $X$ from compatible vertex division rings \cite[Theorem~3.10 and Corollary~3.11,
pp.~14--15]{FSP}, ask whether ``the embedding constructed in Corollary~3.11'' is Hughes-free when the
graph of groups is locally indicable \cite[Question~3.13, p.~15]{FSP}, and identify their universal
division ring with the Hughes-free one assuming the latter exists \cite[Lemma~7.6, p.~24]{FSP}. For
a graph of groups $\mathcal G$ and a field $k$ such that each $k[G_v]$ admits a Hughes-free
embedding, Fisher asks of the embedding $k[\pi_1(\mathcal G)]\hookrightarrow D$ of
\cite[Theorem~5.1.10]{Fisher}: ``(1) Is the embedding Linnell? (2) If $\pi_1(\mathcal G)$ is locally
indicable, is the embedding Hughes-free? (3) If $\pi_1(\mathcal G)$ is locally indicable, is the
embedding universal?'' \cite[Question~B.9, p.~86]{Fisher}. Fisher, Gardam and Sánchez-Peralta prove
that locally indicable Hughes-free embeddable vertex groups give a locally indicable Hughes-free
embeddable group when every edge group is a retract of its vertex groups or every composite
$G_e\to G_v\to H_1(G_v)$ is injective \cite[Theorem~1.2, p.~2]{FGS}, or when a homomorphism to a
group of their class is injective on the edge groups \cite[Corollary~2.8, p.~6]{FGS}, and ask whether
that class is closed under graphs of groups with locally indicable fundamental group
\cite[p.~5]{FGS}. We work with the tree ring $\tr=\tr(T,X,i)$ of \cref{def:treering} and arbitrary
edge stabilisers.

\begingroup\lettered{A}\begin{theorem}\label{thm:A}
\begin{enumerate}[label=(\roman*)]
\item Let $G$ be a locally indicable group, $T$ a tree action of $G$ on $V$, $X$ a crossed product
of a division ring $K$ with $G$, and $i=(i_v)_{v\in V}$ Hughes-free division representations
$i_v$ of $X_{G_v}$. Then $\tr(T,X,i)$ has a universal division representation, and $\resX U$ is a
Hughes-free division representation of $X_G$ for every universal division representation $U$ of
$\tr(T,X,i)$.
\item Let $T$ be a tree action of a group $G$ on $V$ such that $G_v$ is Hughes-free embeddable for
every $v\in V$. Then $G$ is Hughes-free embeddable if and only if $G$ is locally indicable.
\item Let $T$ be a tree action of a locally indicable group $G$ on $V$ such that $G_v$ is
hereditarily Hughes-free embeddable for every $v\in V$. Then $G$ is hereditarily Hughes-free
embeddable.
\end{enumerate}
\end{theorem}
\endgroup

In \cref{thm:A}(i) neither a condition on the edge groups nor the existence of a Hughes-free division
representation of $X_G$ is assumed. The universal property in (i) is that of $\tr$; \cref{thm:E}
gives universality over $X_G$ itself under its hypotheses. If $V$ has exactly one vertex $v$, then
$G_v=G$, and $G$ is Hughes-free embeddable (hereditarily Hughes-free embeddable) if $G_v$ is.
Let $A$, $B$ be locally indicable
groups with a common subgroup $C$ and $k$ a division ring such that $k[A]$ and $k[B]$ have
Hughes-free division rings $D_A$, $D_B$; in the universal division ring of fractions of the
coproduct of $D_A$ and $D_B$ over the division closure of $k[C]$, if $H\le A*_CB$ is finitely
generated and $N$ is a locally elliptic normal subgroup of $H$ with $H/N$ infinite cyclic generated
by $tN$, the powers of $t$ are left linearly independent over the division closure of $k[N]$
\cite[Theorem, item~3]{SauersMLa}. A graph of hereditarily Hughes-free embeddable groups is
hereditarily Hughes-free embeddable when some homomorphism to such a group is injective on the edge
groups \cite[Theorem, item~1]{SauersMLb}.

\begingroup\lettered{B}\begin{theorem}\label{thm:B}
Let $I$ be a set, $r\in F(I)$ and $G=F(I)/\nc r$. If $G$ is torsion-free, then $G$ is
hereditarily Hughes-free embeddable. For every subgroup $H$ of $G$ and every field $k$, the group
algebra $k[H]$ is left and right coherent.
\end{theorem}
\endgroup

Jaikin-Zapirain and Linton prove that $G$ and $K[G]$ are coherent for every one-relator group $G$
and every field $K$ of characteristic zero \cite[Theorem~1.1, p.~2]{JZL}, and that $K[G]$ is
coherent over every field when $G$ has torsion \cite[p.~4, before Theorem~1.6]{JZL}. Coherence of
$G$ and left coherence of $K[G]$ in characteristic zero, on an arbitrary alphabet, are proved in
Lean as \texttt{Submission.theorem\_1\_1} \cite[\texttt{Submission.lean}, line~37]{ORLean}, the
target theorem of \cite{Benchmark}. \Cref{thm:B} includes torsion-free one-relator groups over
fields of positive characteristic; in its proof left coherence passes from $k[G]$ to $k[H]$ for every
subgroup $H$ by coset decomposition, and inversion exchanges the two sides. It makes no assertion on
the coherence of $G$. Fisher conjectures that for a torsion-free one-relator group $G$ ``the $k[G]$
admits a Hughes-free and universal embedding into a division ring for every field $k$''
\cite[Conjecture~B.10, p.~86]{Fisher}; \cref{thm:B} gives the Hughes-free part, for every crossed
product of every subgroup. A segment criterion for Magnus rewrites puts certain one-relator groups
$\langle a,t\mid r\rangle$, with $t$ of exponent sum zero, among the hereditarily Hughes-free
embeddable groups \cite[Theorem, item~1]{SauersMLc}. Fisher and Sánchez-Peralta identify the
Lewin--Lewin construction, which embeds $k[G]$ in a division ring for every division ring $k$ and
every torsion-free one-relator group $G$ \cite{LewinLewin}, with the Hughes-free division ring
whenever the latter exists \cite[Theorem~7.8, p.~25]{FSP}, prove its Hughes-freeness over fields of
characteristic zero and, over every division ring, for virtually compact special groups
\cite[Corollary~7.11, p.~27]{FSP}, and ask whether it is always Hughes-free \cite[Question~7.13,
p.~27]{FSP}.

For groups $A,B$ and an admissible $w\in A*B$ (\cref{def:admissible}) let $q_n\colon A*B\to\Gn n$
be as there.

\begingroup\lettered{C}\begin{theorem}\label{thm:C}
Let $A,B$ be groups and $w\in A*B$ admissible.
\begin{enumerate}[label=(\roman*)]
\item Let $A$ and $B$ be locally indicable, $L\le\Gn1$, $K$ a division ring and $X$ a crossed
product of $K$ with $L$ such that $X_{L\cap gq_1(A)g^{-1}}$ and $X_{L\cap gq_1(B)g^{-1}}$ have
Hughes-free division representations for every $g\in\Gn1$. Then $X_L$ has a Hughes-free division
representation.
\item If $A$ and $B$ are Hughes-free embeddable, so is $\Gn1$.
\item If $A$ and $B$ are hereditarily Hughes-free embeddable, then for every $n>0$ a subgroup of
$\Gn n$ is hereditarily Hughes-free embeddable if and only if it is torsion-free.
\end{enumerate}
\end{theorem}
\endgroup

Antolín, Dicks and Linnell prove a local-indicability Freiheitssatz for staggerable relators
\cite[Theorem~4.3, p.~8]{ADL} and the single-relator local-indicability Cohen--Lyndon theorem
\cite[Theorem~5.11, p.~12]{ADL}; for strongly staggerable relators (their Setting~6.3) they show that
the torsion generates a free product of conjugates of finite cyclic groups and that every
torsion-free subgroup is locally indicable \cite[Corollary~6.4(i), (ii), p.~13]{ADL}.
\Cref{thm:C}(i) is a relative statement for an arbitrary subgroup and its own crossed product, with
hypotheses only on the intersections with conjugates of the factors, and (iii) turns
torsion-freeness into a criterion for the hereditary property. If $A$ is trivial, every element of
$A*B$ is conjugate to an element of $B$, and if $B$ is trivial, to an element of $A$.

\begingroup\lettered{D}\begin{theorem}\label{thm:D}
Let $Y$, $Z$ be polygonal complexes with disk sets $\Delta_Y$, $\Delta_Z$.
\begin{enumerate}[label=(\roman*)]
\item If $Y$ has no proper powers and every finite nonempty $\Sigma\subseteq\Delta_Y$ has a
reducing disk, then $\fg Yx$ is hereditarily Hughes-free embeddable for every vertex $x$ of $Y$.
\item If $\Delta_Y$ is finite and $Y$ is reducible without proper powers, then for every vertex $x$,
every $H\le\fg Yx$ and every field $k$, the algebra $k[H]$ is left and right coherent, it has a
Linnell homomorphism to a division ring, and every Linnell homomorphism $k[H]\to D$ has right
flat dimension at most one.
\item Let $\Delta_Y$ and $\Delta_Z$ be finite and $Y$, $Z$ reducible without proper powers, $x$, $y$
vertices of $Y$, $Z$, $A=\fg Yx$, $B=\fg Zy$, $w\in A*B$ admissible and $n>0$. If there are a
finite group $F$ in the lowest universe and a surjective homomorphism $f\colon\Gn n\to F$ with
$\ord f(q_n(w))=n$, then $k[H]$ is left and right coherent for every $H\le\Gn n$ and every field
$k$.
\end{enumerate}
\end{theorem}
\endgroup

Jaikin-Zapirain and Linton prove, for fundamental groups of finite reducible two-complexes without
proper powers, coherence of the group algebra in characteristic zero and, over every field, right
weak dimension at most one assuming a Hughes-free division ring exists \cite[Theorems~1.6
and~1.7, p.~4]{JZL}; their reducibility uses free homotopy \cite[\S2.5, pp.~12--13]{JZL}, ours the
path tests of \cref{def:complex} (see \cref{cor:paths}). Howie proves that fundamental groups of
reducible two-complexes without proper powers are locally indicable \cite[Theorem~4.2]{Howie82} (as
\cite[p.~4]{JZL} records). \Cref{thm:D}(ii) supplies a Linnell division ring in every
characteristic, for complexes with finitely many disks and possibly infinite one-skeleta, and for
all subgroups. Jaikin-Zapirain, Linton and Sánchez-Peralta prove coherence of $K[(A*B)/\nc w]$ for locally indicable $A$, $B$ with coherent group algebras over $K$
of characteristic zero and $w$ as in \cref{thm:C}, and propose the case of proper powers
\cite[Theorem~1.5 and the following paragraph, p.~3]{JZLS}. For the factors of
\cref{thm:D}(iii), fundamental groups of reducible complexes with finitely many disks and without
proper powers, \cref{thm:D}(iii) gives coherence of $k[H]$ for every subgroup $H$ and every field
$k$, including proper powers $w^n$ when the image of $w$ has order $n$ in a finite quotient; for
$n=1$ no finite quotient is needed (\cref{sec:disks}).

\begingroup\lettered{E}\begin{theorem}\label{thm:E}
Let $T$ be a tree action of a group $G$ on $V$ such that $G_v\cap G_w$ is locally cyclic for all
adjacent $v,w\in V$. If every $G_v$ is locally indicable, then $G$ is locally indicable. If every
$G_v$ is a Lewin group, then $G$ is a Lewin group.
\end{theorem}
\endgroup

Karrass and Solitar prove that graphs of locally indicable groups with cyclic edge groups are
locally indicable \cite[Theorem~9]{KS70}, as \cite[p.~2]{FGS} records, and that HNN extensions of
locally indicable groups with cyclic associated subgroups are locally indicable
\cite[Theorem~2, p.~631]{KS}; Fisher, Gardam and Sánchez-Peralta prove that graphs of free groups
with cyclic edge groups are Hughes-free embeddable \cite[Theorems~1.5 and~5.3, pp.~2, 11]{FGS}. With
\cref{thm:A}, \cref{thm:E} transfers (hereditary) Hughes-free embeddability along locally cyclic
edges (\cref{sec:lewin}). Jaikin-Zapirain conjectures that every crossed product of a division ring
with a locally indicable group has a Hughes-free division representation that is universal
\cite[Conjecture~1, p.~2]{JZ} and proves several closure properties of this class
\cite[Theorem~3.7, p.~16]{JZ}; the Lewin part of \cref{thm:E} adds one. If $V$ has exactly one
vertex $v$, no two vertices are adjacent, and $G$ is locally indicable (a Lewin group) if $G_v$ is.

\begingroup\lettered{F}\begin{theorem}\label{thm:F}
Let $T$ be a tree action of a group $G$ on $V$ such that every finitely generated subgroup of $G$
has a locally indicable subgroup of finite index, and let $X$ be a crossed product of a division
ring $K$ with $G$.
\begin{enumerate}[label=(\roman*),itemsep=0.6em]
\item $X$ has a unique Linnell representation if and only if $X_{G_v}$ has a Linnell division
representation for every $v\in V$.
\item Let $i=(i_v)_{v\in V}$ be Linnell division representations $i_v$ of $X_{G_v}$. Then
$\tr(T,X,i)$ is a Sylvester domain and has a universal division representation, and for every
universal division representation $U\colon\tr(T,X,i)\to D_U$:
\begin{enumerate}[label=(\alph*),itemsep=0.4em,topsep=0.5em]
\item $\resX U$ is Linnell;
\item for all $m,n\in\N$ and $A\in\Mat mn{\tr(T,X,i)}$, $\rk U(A)=\ir A$, and
$\rk\flt{\rho(A)}\le d\rk U(A)$ for every division ring $B$, $d\in\N$ and ring homomorphism
$\rho\colon\tr(T,X,i)\to\Mat ddB$;
\item for every $N\le G$, finite set $J$ and map $s\colon J\to G$ such that every $g\in G$ has some
$a\in J$ with $gs(a)^{-1}\in N$ and $s(a)s(b)^{-1}\in N$ implies $a=b$, the elements
$\resX U(u_{s(a)})$, $a\in J$, are left linearly independent over $\cf N$ and span $D_U$ as a left
$\cf N$-space, where $\cf N$ is formed for $\resX U$.
\end{enumerate}
\end{enumerate}
\end{theorem}
\endgroup

Fisher and Sánchez-Peralta prove existence and uniqueness of Linnell embeddings for several
classes of three-manifold groups \cite[Theorem~5.5, pp.~18--19]{FSP}, leaving a finite-index identification for closed graph
manifolds \cite[Theorem~5.6 and Remark~5.7, p.~20]{FSP}. Sánchez-Peralta proves that locally
indicable three-manifold groups are Lewin groups and, for torsion-free virtually free-by-cyclic
three-manifold groups, identifies the Hughes-free division ring as a crossed product of the one of a
finite-index normal free-by-cyclic subgroup with the finite quotient \cite[Theorems~1.5 and~3.4,
pp.~4, 9]{SP}. \Cref{thm:F} imposes no torsion-freeness hypothesis on $G$, the locally indicable
subgroups of finite index in its hypothesis need not be normal, and it holds in every
characteristic. For group algebras torsion is excluded: if $k$ is a field and some ring
homomorphism from $k[G]$ to a division ring is injective, then $G$ is torsion-free.
For crossed products it is not: there is a crossed product $X$ of $\mathbb R$ with the group
$\{1,g\}$ of order two whose ring is $\mathbb C$, with $c(a)=a$ for $a\in\mathbb R$ and $u_g=\sqrt{-1}$,
such that the inclusion $X_G\to\mathbb C$ is a Linnell representation of $X_G$, while no ring
homomorphism from $\mathbb R[\{1,g\}]$ to a division ring in the lowest universe is injective.

\paragraph{Methods.} \Cref{prop:matrix} reduces the Hughes condition to a twist by one nonzero
character for each square matrix, and \cref{sec:tree} proves the Sylvester inequality for $\tr$.
\Cref{sec:edge} encodes each coefficient of a basis of the kernel of the matrix, with its two changes of frame, by finitely many
added group elements; the edge derivation (\cref{lem:vary}) and the pivot rows of
\cref{lem:restrict-rank} force a character killing the tested subgroup to kill them too. After a
relation is imposed, the subgroup and its crossed product are given only in the quotient;
\cref{sec:relator} proves the relative statement \cref{thm:C}(i) by induction on the number of edge
transporters of a period (\cref{prop:transporter}), and \cref{sec:disks} applies it at each
attached disk. In the powered case of \cref{thm:D}(iii) the proof of coherence avoids division by
the exponent: the norm terms first occupy distinct coset fibres, and a graded rank argument
preserves their independence under the derivative operator (\cref{prop:norm}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0192}{\texttt{B0192}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where Theorems~\ref{thm:A}, \ref{thm:B},
\ref{thm:C}, \ref{thm:D}, \ref{thm:E} and~\ref{thm:F} are the results \texttt{R0515},
\texttt{R0519}, \texttt{R0517}, \texttt{R0518}, \texttt{R0516} and \texttt{R0520}, stated as
\texttt{TreeCombination}, \texttt{OneRelatorGroups}, \texttt{OneRelatorProducts},
\texttt{ReducibleComplexes}, \texttt{LocallyCyclicEdgeCombination} and \texttt{LinnellTreeDescent}
in \texttt{B0192/Statements/Main.lean}, and in the Lake project
\href{https://github.com/yifen9/math/tree/\revP/papers/P0071/lean}{\texttt{papers/P0071/lean}} of
\cite{li2026math}, which restates them in \texttt{P0071/Theorems.lean}. \Cref{app:lean} lists the
declarations of every numbered statement.

%% file: sections/defs.tex
We work in a fixed universe. Finite indexing types and finite witness groups may be replaced by
isomorphic types in the lowest universe. We do so when required by the declarations in
\cref{app:lean}. Rings and their homomorphisms are unital, $\N$ contains $0$,
$\nset n=\{0,\dots,n-1\}$, $\Z$ is written additively, and $\nc Y$ is the normal closure of a subset
$Y$ of a group. An \emph{epimorphism to $\Z$} is a surjective homomorphism onto $\Z$. Coefficients
in linear relations among elements of division rings, and scalars on free modules in the
homological arguments, act on the left. Matrices acting on columns over division rings define
right-linear maps. Their kernels, images and ranks are taken on the right.

\begin{definition}\label{def:groups}
A group $G$ is \emph{locally indicable} if every nontrivial finitely generated subgroup of $G$ has an
epimorphism to $\Z$, \emph{locally cyclic} if every finitely generated subgroup is cyclic, and
\emph{torsion-free} if every element of finite order is $1$.
\end{definition}

\begin{definition}\label{def:crossed}
Let $K$ be a division ring and $G$ a group. A \emph{crossed product} $X$ of $K$ with $G$ consists of
a ring $S$, a ring homomorphism $c\colon K\to S$ and units $u_g\in S$, $g\in G$, such that
$(a_g)_g\mapsto\sum_g c(a_g)u_g$ maps $\fs KG$ bijectively onto $S$ and for all $g,h\in G$ and
$a\in K$ there are $b,d\in K$ with $u_gc(a)=c(b)u_g$ and $u_gu_h=c(d)u_{gh}$. For $L\le G$, $X_L$
is the subring of $S$ generated by $c(K)$ and the $u_l$, $l\in L$. A \emph{division representation}
of a ring $R$ is a ring homomorphism $i\colon R\to D_i$ to a division ring; it is \emph{epic} if
$i(R)$ generates $D_i$ as a division ring. For a division representation $i$ of $X_L$ and $M\le G$,
$\cf M$ (or $\cf[i]M$) is the division subring of $D_i$ generated by $i(X_L\cap X_M)$.
\end{definition}

\begin{definition}\label{def:rank}
The \emph{rank} $\rk A$ of a matrix $A$ over a division ring $D$ is the dimension of the right
$D$-space spanned by its columns; for $A\in\Mat mn{\Mat ddD}$, $\flt A$ is the matrix over $D$
with entry $(A_{ij})_{ab}$ in row $(i,a)$ and column $(j,b)$. A division representation $i$ of a
ring $R$ is \emph{universal} if it is injective and epic and $\rk j(A)\le\rk i(A)$ for every
division representation $j$ of $R$ and every $A\in\Mat mnR$, $m,n\in\N$, the maps applied entrywise.
The \emph{inner rank} $\ir A$ of a matrix $A$ over $R$ with row set $I$ and column set $J$ is the
least $r\in\N$ with $A=PQ$ for matrices $P$ over $I\times\nset r$ and $Q$ over $\nset r\times J$,
and $0$ if there is none. The ring $R$ is a \emph{Sylvester domain} if it is nontrivial and
$\ir A+\ir B\le n$ whenever $A\in\Mat mnR$, $B\in\Mat npR$ and $AB=0$.
\end{definition}

\begin{definition}\label{def:hf}
Let $X$ be a crossed product of $K$ with $G$, $L\le G$ and $i$ a division representation of $X_L$.
Then $i$ is \emph{Hughes-free} if $L$ is locally indicable, $i$ is injective and epic, and for every
nontrivial finitely generated $H\le L$, every epimorphism $\chi\colon H\to\Z$ and every $t\in H$
with $\chi(t)=1$, the powers $i(u_t)^j$, $j\in\Z$, are left linearly independent over
$\cf{\ker\chi}$. It is \emph{Linnell} if it is injective and epic and for all $M\le L$, $n\in\N$
and $g\colon\nset n\to L$ such that $g_ag_b^{-1}\in M$ implies $a=b$, the $i(u_{g_a})$ are left
linearly independent over $\cf M$. The crossed product $X$ has a \emph{unique Linnell
representation} if some Linnell representation $i$ of $X_G$ admits, for every Linnell
representation $j$ of $X_G$, exactly one ring isomorphism $e\colon D_i\to D_j$ with $e\circ i=j$. A
group $G$ is \emph{Hughes-free embeddable} if it is locally indicable and for every division ring $K$
and crossed product $X$ of $K$ with $G$, $X_G$ has a Hughes-free division representation;
\emph{hereditarily Hughes-free embeddable} if all its subgroups are Hughes-free embeddable; and a
\emph{Lewin group} if it is locally indicable and for all such $K,X$ some division representation
of $X_G$ is Hughes-free and universal.
\end{definition}

Fisher and S\'anchez-Peralta define Linnell embeddings for torsion-free groups
\cite[Definition~2.2(2), p.~7]{FSP}; the definition above does not require $G$ to be torsion-free.
Hereditary Hughes-free embeddability of $G$ concerns every crossed product of every subgroup
$L\le G$ with a division ring, not only the restrictions $X_L$ of crossed products $X$ of $G$.

\begin{definition}\label{def:treering}
A \emph{tree action} $T$ of a group $G$ is a simple graph on a set $V$ that is a tree (nonempty,
connected and without cycles) with an action of $G$ on $V$ such that $gv,gw$ are adjacent whenever
$v,w$ are, and $gw\ne v$ whenever $v,w$ are adjacent and $gv=w$; $G_v$ is the stabiliser of $v$.
Let $X$ be a crossed product of $K$ with $G$ and $i=(i_v)_{v\in V}$ a family of division
representations $i_v\colon X_{G_v}\to D_v$. The \emph{tree ring} $\tr=\tr(T,X,i)$ is the quotient of
the free $\Z$-algebra on the disjoint union of $S$ and the $D_v$, with generators $[s]$ and $[d]_v$,
by the relations $[0]=0$, $[1]=1$, $[a+b]=[a]+[b]$, $[ab]=[a][b]$ for $a,b\in S$ and the same for
$[\,\cdot\,]_v$ on each $D_v$; $[i_v(s)]_v=[s]$ for $s\in X_{G_v}$; and
$[u_g][d]_v[u_g^{-1}]=[\theta(d)]_{gv}$ for all $g\in G$, $v\in V$, $d\in D_v$ and every ring
isomorphism $\theta\colon D_v\to D_{gv}$ with $\theta(i_v(s))=i_{gv}(u_gsu_g^{-1})$ whenever $s\in
X_{G_v}$ and $u_gsu_g^{-1}\in X_{G_{gv}}$. Let $\trof\colon S\to\tr$, $s\mapsto[s]$. For a division
representation $U$ of $\tr$, $\resX U=U\circ\trof|_{X_G}$.
\end{definition}

The relations of $\tr$ may be imposed for all homogeneous units in place of the distinguished ones.

\begin{corollary}\label{cor:homogeneous}
Let $T$, $X=(S,c,u)$ and $i$ be as in \cref{def:treering}. Let $h$ be a unit of $S$ with
$h=c(a)u_g$ for some $a\in K$ and $g\in G$, let $v\in V$, $d\in D_v$, and let
$\theta\colon D_v\to D_{gv}$ be a ring isomorphism with $\theta(i_v(s))=i_{gv}(s')$ whenever
$s\in X_{G_v}$, $s'\in X_{G_{gv}}$ and $s'=hsh^{-1}$. Then $[h][d]_v[h^{-1}]=[\theta(d)]_{gv}$ in
$\tr$. Consequently there is a ring isomorphism from $\tr$ onto the quotient of the same free
algebra by the relations of \cref{def:treering} with the last family replaced by these relations,
sending $[s]$ to $[s]$ and $[d]_v$ to $[d]_v$ for all $s\in S$, $v\in V$ and $d\in D_v$.
\end{corollary}

\begin{proof}
Since $h=c(a)u_g$ is a unit, $a\ne0$, and $c(a)^{-1}=c(a^{-1})$ belongs to every vertex crossed
product. Put $e=i_{gv}(c(a))$. If $s\in X_{G_v}$ and $u_gsu_g^{-1}\in X_{G_{gv}}$, then
$s'=hsh^{-1}=c(a)u_gsu_g^{-1}c(a^{-1})$ lies in $X_{G_{gv}}$, so $\theta'(y)=e^{-1}\theta(y)e$
satisfies $\theta'(i_v(s))=i_{gv}(u_gsu_g^{-1})$. The defining relation for $\theta'$ reads
$[u_g][d]_v[u_g^{-1}]=[c(a^{-1})][\theta(d)]_{gv}[c(a)]$; multiplying by $[c(a)]$ on the left and
by $[c(a^{-1})]$ on the right gives $[h][d]_v[h^{-1}]=[\theta(d)]_{gv}$, as
$h^{-1}=u_g^{-1}c(a^{-1})$. The relations for the $u_g$ are the case $a=1$, so the two quotient
maps are mutually inverse.
\end{proof}

\begin{definition}\label{def:admissible}
For groups $A,B$ with coproduct $A*B$, an element $w\in A*B$ is \emph{admissible} if it is
conjugate to no element of the image of $A$ or of $B$ and $w\ne z^n$ for all $z\in A*B$ and
$n\ge2$. For $n\in\N$ let $q_n\colon A*B\to\Gn n=(A*B)/\nc{w^n}$ be the quotient map.
\end{definition}

%% file: sections/test.tex
In \cref{sec:edge} a character is chosen only after a matrix is fixed, and two matrices $A,B$ from
one edge must use the same character: it is chosen for $\diag(A,B)$ and serves both, because twisting
never lowers rank. \Cref{prop:matrix} shows that such matrix-dependent characters give
Hughes-freeness; its engine is the descent of a minimal coset relation through a Laurent expansion
(\cref{lem:complexity,prop:direction}).

\begin{lemma}\label{lem:facts}
Let $X$ be a crossed product of $K$ with $G$, $L\le G$, and $i$ a division representation of $X_L$.
\begin{enumerate}[label=(\roman*)]
\item The units of $X_L$ of the form $c(a)u_g$ with $a\in K$, $g\in L$ form a subgroup $V_L$ of the
unit group, $c(a)u_g\mapsto g$ is a well-defined surjective homomorphism $\deg\colon V_L\to L$, and
$-1\in V_L$ has degree $1$; an element of $V_L$ has degree $1$ if and only if it is $c(a)$ for
some $a\ne0$, and every $c(a)$ with $a\ne0$ lies in $V_L$. Every element of $X_L$ is a finite sum of elements $c(a)u_g$ with
$g\in L$, and $X_L$ with $c$ and $(u_l)_{l\in L}$ is a crossed product of $K$ with $L$. For
$M\le L$, $\cf M$ is the division subring generated by the $i(v)$, $v\in V_L$, $\deg v\in M$.
\item If $i,j$ are Hughes-free representations of $X_L$, there is exactly one ring isomorphism
$e\colon D_i\to D_j$ with $e\circ i=j$. Let $M\le L$. If $i$ is Hughes-free, there are a
Hughes-free representation $j$ of $X_M$ and a ring homomorphism $e\colon D_j\to D_i$ with
$e(j(s))=i(s)$ for $s\in X_M$. If $i$ is Linnell, then $X_M\to\cf M$, $s\mapsto i(s)$, is a Linnell
representation of $X_M$.
\item Let $f\colon R\to D$, $g\colon R\to E$ be ring homomorphisms to division rings whose images
generate $D$ and $E$ as division rings. If for all $n\in\N$ and $A\in\Mat nnR$ the matrix $f(A)$ is
invertible exactly when $g(A)$ is, there is a ring isomorphism $e\colon D\to E$ with $e\circ f=g$.
Any two universal representations $i,j$ of $R$ admit exactly one ring isomorphism
$e\colon D_i\to D_j$ with $e\circ i=j$.
\item If $R$ is a Sylvester domain, it has a universal representation $i$ with $\rk i(A)=\ir A$ for
all $A\in\Mat mnR$; every universal representation $i$ of $R$ has this property; and for every
universal representation $i$ of $R$, division ring $B$, $d\in\N$, ring homomorphism $\rho\colon R\to\Mat ddB$ and $A\in\Mat mnR$,
$\rk\flt{\rho(A)}\le d\rk i(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Coordinates are unique, $u_1\in c(K)$, and the multiplication rules preserve the form
$c(a)u_g$.

(ii) Hughes proves that Hughes-free division rings of fractions are unique up to isomorphism
\cite{Hughes70} (see \cite[p.~7]{FSP}); Dicks, Herbera and S\'anchez prove that there is exactly one such
isomorphism over the crossed product, by comparing rational evaluations
\cite[Theorem~7.1 and Lemma~7.2]{DHS}. The argument here is the following. By (i), elements of $D_i$ are values
under $v\mapsto i(v)$ of the terms over $V_L$ introduced below, and the Hughes-free condition makes
every character of a finitely generated subgroup power independent in the sense used before
\cref{prop:direction}. By induction on the weight of \cref{lem:complexity}, using the expansion of
\cref{lem:complexity}(c) along such a character, a term has value $0$ under $i$ exactly when it has
value $0$ under $j$, and is undefined under $i$ exactly when it is undefined under $j$. Hence the
value of a term under $i$ determines its value under $j$, which defines ring homomorphisms
$D_i\to D_j$ and $D_j\to D_i$ over $X_L$; they are mutually inverse and unique, since a ring
homomorphism out of an epic division representation is determined on its image. For restriction,
let $j\colon X_M\to\cf M$ be the corestriction of $i$ and $e$ the inclusion. It is injective and
epic, $M$ is locally indicable, and for $H\le M$ the division closures $\cf{\ker\chi}$ formed for
$j$ and for $i$ coincide, so $j$ is Hughes-free. In the same way the Linnell condition for
subgroups of $M$ is inherited by the corestriction.

(iii) Elements of $D$ are values $f(l)f(A)^{-1}f(r)$, and the bordered matrix
$\left(\begin{smallmatrix}A&r\\l&0\end{smallmatrix}\right)$ is invertible under $f$ exactly when this
value is nonzero, its bordered value with row $(0,-1)$ and column $(0,1)$ being the inverse; so the
correspondence of values is a ring isomorphism. Two universal representations of $R$ have the same
ranks, as each dominates the other, hence they invert the same square matrices; the first part
gives $e$, and epicity gives its uniqueness.

(iv) A ring is a Sylvester domain if and only if it has a rank-preserving homomorphism to a division
ring, and if and only if it has a fully inverting one \cite[Theorem~3, p.~248]{DicksSontag}. Here we
construct the division ring directly. Call a triple $(A,l,r)$ with $A\in\Mat nnR$, a row $l$ and a
column $r$ \emph{full} if $\ir A=n$, and call two full triples $(A,l,r)$ and $(A',l',r')$
equivalent if the bordered matrix of $(\diag(A,A'),(l,-l'),(r,r'))$ has inner rank at most $n+n'$.
The Sylvester inequality makes this an equivalence relation compatible with the block sum, the
sign change of $l$ and the corresponding product, and the classes form a division ring $F$ into
which $R$ maps by $a\mapsto((1),(a),(1))$; a matrix over $R$ has rank over $F$ equal to its inner
rank. A factorisation through $k$ columns gives one over every division ring, so every
representation has rank at most the inner rank; hence $R\to F$, corestricted to its division
closure, is universal, and every universal representation, dominating it, has rank equal to inner
rank. Finally a factorisation $A=PQ$ through $\ir A$ columns gives $\flt{\rho(A)}=\flt{\rho(P)}\,
\flt{\rho(Q)}$ through $d\ir A$ columns, and $\ir A=\rk i(A)$.
\end{proof}

Terms and monomials over a group $U$ are defined together: a term is a monomial or $m+t$; a
monomial is $u\in U$ or $t^{-1}m$. Under $\varphi\colon U\to D^\times$ a term has a value in $D$ or is
undefined, the inverse of $0$ being undefined. The weight is $w(u)=1$, $w(m+t)=w(m)\oplus w(t)$,
$w(t^{-1}m)=\omega^{\omega^{w(t)}}\otimes w(m)$ (natural sum and product). Units act by
$(t^{-1}m)v=t^{-1}(mv)$, $v(t^{-1}m)=(tv^{-1})^{-1}m$, termwise on sums, and $t\equiv t'$ if a
bijection of monomials matches equal units and pairs $f^{-1}m$, $f'^{-1}m'$ with $f'\equiv v^{-1}f$,
$m'\equiv v^{-1}m$ for some $v$, recursively to finite depth. A term is \emph{primitive} if it and
every inverted term in it have a monomial with last unit $1$; $\langle t\rangle$ is generated by the
units of $t$.

\begin{lemma}\label{lem:complexity}
Let $U$ be a group.
\begin{enumerate}[label=(\alph*)]
\item Every term satisfies $w(t)<\varepsilon_0$ and $w(tv)=w(t)$, and $t\equiv t'$ implies
$w(t)=w(t')$.
\item Every $t$ is equivalent to $pu$ with $p$ primitive, the units of $p$ in $\langle t\rangle$ and
$u\in\langle t\rangle$. If $p$ is primitive, the units of $q$ lie in $H\le U$ and $p\equiv qx$, then
$x\in H$ and the units of $p$ lie in $H$.
\item Let $V$ be a group, $\gamma\in\mathrm{Aut}(V)$, $W=V\rtimes_\gamma\Z$, $\sigma$ an
automorphism of a division ring $E$, $\nu\in V$, and let $\varphi\colon V\to E^\times$ be a group
homomorphism satisfying $\varphi(\gamma^kv)=\sigma^k(\varphi(v))$ for all $k\in\Z$, $v\in V$, and
$\varphi(\nu)=-1$.
The expansion of a term $f$ over $W$ (partial Laurent series in $X$ with coefficients terms over $V$
or absent: $(v,n)\mapsto vX^n$, coefficientwise sums, $\gamma$-twisted products, inverses,
defined when every present coefficient has a value and one value is nonzero, by
\eqref{eq:test-inverse} from the first nonzero one) evaluates to the value
of $f$ under $(v,n)\mapsto\varphi(v)X^n$ in $E(\!(X;\sigma)\!)$, both undefined together. If it is
defined, every coefficient $c_n$ has weight at most $w(f)$, and if $w(c_n)=w(f)$ then all other
coefficients are absent and $f\equiv c_n\cdot(1,n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Natural sum is strictly increasing in each argument, natural product is strictly increasing in
one argument when the other is positive, all weights are positive, and $\varepsilon_0$ is closed
under $\oplus$, $\otimes$ and $\alpha\mapsto\omega^\alpha$; induction on terms gives $w(t)<\varepsilon_0$.
Right multiplication by a unit changes units only, and an equivalence matches monomials of equal
weight recursively.

(b) By induction on the depth of inversion every term is equivalent to a \emph{normal} one, in
which every inverted term is primitive, with units in $\langle t\rangle$: in a monomial
$c\cdot f^{-1}m$ the inverted term $f$ is first brought to the form $pv$ with $p$ primitive, and
$f^{-1}m$ is replaced by the equivalent monomial $q^{-1}m'$, where $q$ is $p$ with its units
conjugated by $vc^{-1}$ and $m'$ is the normal form of $(vc^{-1})^{-1}m$; all new units lie in the
subgroup generated by $c$ and the units of $f^{-1}m$. A normal term becomes primitive after right
multiplication by the inverse of the last unit of its first monomial, which lies in $\langle
t\rangle$. For the second part write $q\equiv p'v$ by the first part, with $p'$ primitive and the units of
$p'$ and $v$ in the subgroup generated by the units of $q$, so $p\equiv p'(vx)$. One proves, by
strong induction on the length of a primitive $p'$, that every primitive term equivalent to $p'u$ or
to $up'$ has $u$ and all its units in the subgroup generated by the units of $p'$. A monomial with
last unit $1$ is matched with a monomial of $p'u$ (or $up'$). The two last units differ by $u$ and by
factors coming from matched inverted subterms, which are primitive and shorter than $p'$, so they lie
in that subgroup by induction. Applied to $p\equiv p'(vx)$, this puts $vx$ and the units of $p$ in
the subgroup generated by the units of $q$, hence $x$ as well, and that subgroup lies in $H$.

(c) Write $f$'s expansion as $(a_n)_n$, each $a_n$ absent or a term over $V$. If $a_N$ is the first
present coefficient whose value is nonzero, the inverse has at $X^{j-N}$, $j\ge0$, the coefficients
\begin{equation}\label{eq:test-inverse}
b_0=\gamma^{-N}(a_N^{-1}),\qquad b_j=\Bigl(\sum_{0\le i<j}b_i\,\gamma^{i-N}(\nu a_{N+j-i})\Bigr)
\gamma^{j-N}(a_N^{-1})\quad(j\ge1),
\end{equation}
where summands with $a_{N+j-i}$ absent are omitted, and $b_j$ is absent if no summand remains. This
is a left inverse computed from earlier coefficients, so evaluation commutes with expansion, by
induction on $f$. For the weights, let $e(\alpha)$ be the leading exponent of the Cantor normal form
of $\alpha>0$, $e(0)=0$, and $e_2(\alpha)=e(e(\alpha))$. Then
$e(\alpha\oplus\beta)=\max(e(\alpha),e(\beta))$, $e(\alpha\otimes\beta)=e(\alpha)\oplus e(\beta)$ for
$\alpha,\beta>0$, so $e_2$ of a natural sum or product is at most the maximum of the values of
$e_2$, and $\alpha<\omega^{\omega^T}$ whenever $e_2(\alpha)<T$. Monomial weights are pure powers of
$\omega$. Over a sum the bounds add. In the convolution of two bounded expansions with bounds
$\omega^a$ and $\omega^b$, a coefficient reaches the product bound $\omega^{a\oplus b}$ only if one
summand does, which forces both factors to reach their bounds and to be supported at single
positions. For inversion let $T=w(f)$ and $d=a_N$. If $w(d)<T$, then $e_2(w(\gamma^{-N}(d^{-1})))=
w(d)<T$ and $e_2(w(a_n))\le e(w(a_n))\le e(T)<T$ for all present $a_n$, as $T<\varepsilon_0$;
induction in \eqref{eq:test-inverse} gives $e_2(w(b_j))<T$, so every present $b_j$ has weight
less than $\omega^{\omega^T}$, the weight of $f^{-1}$. If $w(d)=T$, then by induction all other
$a_n$ are absent, only $b_0$ is present, and the expansion of $f^{-1}$ is $b_0$ at one position.
\end{proof}

The bound in (a) is the least one: for every $u\in U$ and every ordinal $\alpha<\varepsilon_0$ there
is a term $t$ with $\alpha<w(t)$.

Fix a surjective homomorphism $\deg\colon U\to G$, a homomorphism $\varphi\colon U\to D^\times$ and
$\varepsilon\in U$ with $\deg\varepsilon=1$, $\varphi(\varepsilon)=-1$ (by \cref{lem:facts}(i),
$U=V_L$ and $\varphi=i$ for a crossed product). Let $\cf[\varphi]M$ be generated by the $\varphi(u)$,
$\deg u\in M$. A homomorphism $\beta\colon P\to\Z$, $P\le G$, is \emph{power independent} if for every
$t\in U$ with $\deg t\in P$, $\beta(\deg t)=1$, the $\varphi(t)^j$, $j\in\Z$, are left linearly
independent over $\cf[\varphi]{\ker\beta}$. Gr\"ater proves that a division ring of fractions of a crossed product of a locally
indicable group is Hughes-free, and also strongly Hughes-free, exactly when it is free for some Conradian left-order
\cite[Corollary~8.3]{Graeter}.

\begin{proposition}\label{prop:direction}
Suppose that every nontrivial finitely generated $P\le G$ has an epimorphism $\alpha\colon P\to\Z$
such that every $\beta\colon Q\to\Z$, $Q\le P$, with $\alpha|_Q=m\beta$ for an integer $m>0$ is power
independent. Then for all $M\le G$, $n\in\N$ and $g\colon\nset n\to U$ such that
$\deg(g_a)\deg(g_b)^{-1}\in M$ implies $a=b$, the $\varphi(g_a)$ are left linearly independent over
$\cf[\varphi]M$. For a crossed product $X$ of $K$ with $G$, $L\le G$ and a division representation $i$
of $X_L$: if $i$ is Hughes-free, it is Linnell; if $L$ is locally indicable and $i$ is Linnell, it is
Hughes-free.
\end{proposition}

\begin{proof}
Coefficients in $\cf[\varphi]M$ are values of terms over the units of degree in $M$ ($\varepsilon$
gives signs). A \emph{relation over $M$} is an equation $\sum_{a\in s}q_a\varphi(g_a)=0$ with $s$
finite and nonempty, $g$ as in the statement and each $q_a$ such a term whose value is defined and
nonzero. Suppose that a relation exists, over some $M$, and choose one whose multiset of weights
$\{w(q_a)\}$ is minimal for the Dershowitz--Manna order, which is well founded by
\cref{lem:complexity}(a). By \cref{lem:complexity}(b) we may take every $q_a$ primitive, the unit
taken out on the right being absorbed into $g_a$ (it has degree in $M$), and after a right
translation one representative is $1$. Let $Q$ be generated by the degrees of the units of the
$q_a$, so $Q\le M$, and $P$ by $Q$ and the $\deg g_a$. Then $P$ is finitely generated, and it is
nontrivial, since a relation with one index is impossible. Choose $\alpha$ as in the hypothesis and
$y\in U$ with $\deg y\in P$ and $\alpha(\deg y)=1$; with $Q=P$ and $m=1$ the hypothesis says that
$\alpha$ is power independent.

If $\alpha(Q)=0$, all $q_a$ have values in $\cf[\varphi]{\ker\alpha}$. Grouping the indices by the
height $\alpha(\deg g_a)$ and writing $\varphi(g_a)=\varphi(g_ay^{-k})\varphi(y)^k$ at height $k$,
independence of the powers of $\varphi(y)$ shows that the part of height $0$ is a relation over
$M$. It contains the representative $1$, and it is proper because $\alpha(P)\ne0$ forces some
representative to have nonzero height. Its multiset of weights is smaller, a contradiction.

Otherwise $\alpha(Q)=m\Z$ with $m>0$. Put $\beta=\alpha|_Q/m$ and choose $t\in U$ with $\deg t\in
Q$ and $\beta(\deg t)=1$; $\beta$ is power independent by hypothesis. By power independence the
subrings generated by $\cf[\varphi]{\ker\beta}$ and $\varphi(t)^{\pm1}$, and by
$\cf[\varphi]{\ker\alpha}$ and $\varphi(y)^{\pm1}$, are skew Laurent polynomial rings, and their
Ore localisations embed the division closures on $Q$ and on $P$ in the skew Laurent series rings
$\cf[\varphi]{\ker\beta}(\!(T)\!)$ and $\cf[\varphi]{\ker\alpha}(\!(X)\!)$. The comparison
homomorphism
\[
\sum_j d_jT^j\longmapsto\sum_j d_j\,\varphi(t^jy^{-mj})X^{mj}
\]
uses $\ker\beta\le\ker\alpha$ and $\alpha(\deg(t^jy^{-mj}))=0$; the conjugation rules give
multiplicativity, and $m>0$ preserves the lower support bound. It agrees with the inclusion on the
generators $\varphi(u)$, $\deg u\in Q$, of the smaller closure: with $k=\beta(\deg u)$ both send
$\varphi(u)$ to $\varphi(uy^{-mk})X^{mk}$. Expanding each $q_a$ along $t$ by
\cref{lem:complexity}(c), with $V$ the units of degree in $\ker\beta$, and writing
$k_a=\alpha(\deg g_a)$, the coefficient of $X^k$ in the image of the relation is
\[
\sum_{(a,j)\colon mj+k_a=k}c_{a,j}\,\varphi(t^jg_ay^{-k})=0,
\]
where $c_{a,j}$ is the coefficient of $q_a$ at $T^j$. Choose a height $k$ at which at least one
summand has nonzero coefficient, and discard the absent and zero coefficients. This is a relation
over $\ker\beta$: if $t^jg_ag_{a'}^{-1}t^{-j'}\in\ker\beta\le M$, then $g_ag_{a'}^{-1}\in M$, so
$a=a'$ and then $j=j'$. For fixed $k$ each $a$ contributes at most one coefficient, of weight at
most $w(q_a)$. By minimality the multiset of weights does not decrease, so no index is discarded and
$w(c_{a,j})=w(q_a)$ at every retained index. By \cref{lem:complexity}(c) every other coefficient of
$q_a$ is absent and $q_a$ is equivalent to $c_{a,j}$ shifted by $T^j$, and by the rigidity of
\cref{lem:complexity}(b) the shift lies in $\ker\beta$, so $j=0$, and all units of $q_a$ have degree
in $\ker\beta$. Hence $\beta(Q)=0$, contradicting $\alpha(Q)=m\Z\ne0$.

A Hughes-free $i$ meets the hypothesis, since a relation over $\cf{\ker\beta}$ lives on the
finitely generated subgroup generated by its kernel letters and the lift. Conversely the
$u_{t^j}$, $j\in\Z$, lie in distinct right cosets of $\ker\chi$ and differ from $u_t^j$ by units
of $c(K)$.
\end{proof}

For $H\le G$ call $M\le H$ \emph{coset independent in $H$} if for every finite family of
$u_a\in U$ with $\deg u_a\in H$, such that $\deg(u_au_b^{-1})\in M$ implies $a=b$, the
$\varphi(u_a)$ are left linearly independent over $\cf[\varphi]M$. For a filter $l$ on a set $I$ and
homomorphisms $\chi_s\colon H\to\Z$, $s\in I$, the \emph{eventual kernel} is
$N=\{h\in H:\chi_s(h)=0\text{ for $l$-almost all }s\}$.

\begin{lemma}\label{lem:ultra-rank}
Let $H\le G$, $l$ an ultrafilter on a set $I$, $\chi_s\colon H\to\Z$ homomorphisms, $R$ a ring,
$f\colon R\to D$ and $g_s\colon R\to\ls D$ ($z$ central) ring homomorphisms. Suppose that every
$u\in U$ with $\deg u\in H$ has some $r\in R$ with $f(r)=\varphi(u)$ and
$g_s(r)=\varphi(u)z^{\chi_s(\deg u)}$ for all $s$, and that for all $n\in\N$ and $A\in\Mat nnR$,
$\rk g_s(A)=\rk f(A)$ for $l$-almost all $s$. Then the eventual kernel of the $\chi_s$ is coset
independent in $H$.
\end{lemma}

\begin{proof}
Let $\mathcal U$ be the ultraproduct of the division rings $\ls D$ along $l$, a division ring, and
$p\colon R\to\mathcal U$, $r\mapsto[(g_s(r))_s]$. Ranks in $\mathcal U$ are almost-everywhere ranks,
since a full minor and a factorisation are finite witnesses; so $p(A)$ is invertible exactly when
$f(A)$ is. By \cref{lem:facts}(iii), applied to the corestrictions of $f$ and $p$ to the division
rings their images generate, there is a ring isomorphism $e$ between these with $e\circ f=p$. For $\deg u\in N$,
$e(\varphi(u))=[(\varphi(u)z^{\chi_s(\deg u)})_s]$ is the constant class of $\varphi(u)$, so $e$
sends $\cf[\varphi]N$ into the constant classes, a copy of $D$. Let $\sum_ac_a\varphi(u_a)=0$ with
$c_a\in\cf[\varphi]N$ and $u_a$ as in the definition, and let $e(c_a)$ be the class of $d_a\in D$.
For $a\ne b$, $\deg(u_au_b^{-1})\notin N$, so $\chi_s(\deg u_a)\ne\chi_s(\deg u_b)$ for almost all
$s$. For almost all $s$ the series $\sum_ad_a\varphi(u_a)z^{\chi_s(\deg u_a)}$ vanishes and has
distinct exponents, so all $d_a=0$ and all $c_a=0$.
\end{proof}

\begin{lemma}\label{lem:eventual-kernel}
Let $\deg$ be surjective, $H\le G$ finitely generated, $l$ a proper filter on a set $I$ and
$\chi_s\colon H\to\Z$ nonzero homomorphisms whose eventual kernel is coset independent in $H$.
Then there is an epimorphism $\alpha\colon H\to\Z$ such that every $\beta\colon Q\to\Z$, $Q\le H$,
with $\alpha|_Q=m\beta$ for an integer $m>0$ is power independent.
\end{lemma}

\begin{proof}
Let $N$ be the eventual kernel. The image of $N$ in the finitely generated abelian group $H_{\rm ab}$
is finitely generated. Almost all $\chi_s$ kill a fixed finite set of lifts of its generators,
hence kill $N$. The subgroup of $\mathrm{Hom}(H,\Z)$ annihilating $N$ is finitely generated, say by
$\eta_1,\dots,\eta_r$, and its common kernel is $N$: if $\eta_1(h)=\dots=\eta_r(h)=0$, then $\chi_s(h)=0$ for each of the
almost all $s$ with $N\le\ker\chi_s$, since such a $\chi_s$ lies in the subgroup generated by the
$\eta_k$, so $h\in N$. Fix $s$ with $N\le\ker\chi_s$ and let $\alpha$ be $\chi_s$ divided by a generator of its
image, so $\alpha$ is an epimorphism with $\ker\alpha=\ker\chi_s$, and
$N=\ker\alpha\cap\ker\eta_1\cap\dots\cap\ker\eta_r$. Removing the $\eta_k$ one at a time gives steps
$M=M'\cap\ker\eta$ with $M'/M$ trivial or infinite cyclic, and coset independence passes from $M$ to
$M'$. If $M'/M\cong\Z$, generated by the coset of $\deg\tau$, independence over $\cf[\varphi]M$
makes the powers of $\varphi(\tau)$ independent over it and realises $\cf[\varphi]{M'}$ as the Ore
division ring of the skew Laurent polynomial ring over $\cf[\varphi]M$ in $\varphi(\tau)$. Clear
common left denominators of a putative dependence over $\cf[\varphi]{M'}$ and expand the resulting
Laurent polynomials: distinct $M'$-cosets, split into their $M$-cosets, remain distinct, which
contradicts independence over $\cf[\varphi]M$. So $\ker\alpha$ is coset independent in $H$. If
$\alpha|_Q=m\beta$ and $\beta(\deg t)=1$, the $\deg t^j$ lie in distinct cosets of $\ker\alpha$,
as $\alpha(\deg t^j)=mj$, and $\ker\beta\le\ker\alpha$; so the $\varphi(t)^j$ are independent over
$\cf[\varphi]{\ker\beta}$.
\end{proof}

For $H\le L$ and $\chi\colon H\to\Z$ let $\tw i\chi\colon X_H\to\ls D$ ($z$ central) be the additive
map with $\tw i\chi(c(a)u_g)=i(c(a)u_g)z^{\chi(g)}$; by \cref{lem:facts}(i) it is a ring
homomorphism. Below $i$ also denotes the restriction of $i$ to $X_H$.

\begin{proposition}\label{prop:matrix}
Let $X$ be a crossed product of $K$ with $G$, $L\le G$ and $i$ a division representation of $X_L$.
Then $i$ is Hughes-free if and only if $i$ is epic and for every nontrivial finitely generated
$H\le L$, every $n\in\N$ and every $A\in\Mat nn{X_H}$ there is a nonzero homomorphism
$\chi\colon H\to\Z$ with $\rk\tw i\chi(A)\le\rk i(A)$.
\end{proposition}

\begin{proof}
\emph{The reverse inequality.} Always $\rk i(A)\le\rk\tw i\chi(A)$: $\tw i\chi$ has Laurent
polynomial entries and $i$ is their value at $z=1$. Choose a maximal set of columns of $i(A)$ that
are independent, multiply the corresponding columns of $\tw i\chi(A)$ by powers of $z$ so that they
become polynomial in $z$, and substitute $z=1+X$. A dependence of these columns over the division
ring of fractions $D(z)$ of $D[z]$, cleared of denominators and divided by the common least power of
$X$, would specialise at $X=0$ to a nonzero dependence of the chosen columns of $i(A)$; and a
polynomial matrix has the same rank in every division ring containing the polynomials. So these
columns stay independent.

\emph{Necessity.} As $L$ is locally indicable, $H$ has an epimorphism $\chi\colon H\to\Z$. It is
power independent by the Hughes-free test, since for $t\in V_L$ with $\chi(\deg t)=1$ the element
$i(t)^j$ is an element of $\cf{\ker\chi}$ times $i(u_{\deg t})^j$ (\cref{lem:facts}(i)). So $\cf H$,
generated by the units of degree in $H$ (\cref{lem:facts}(i)), embeds in skew Laurent series along
a height-one unit $t$, and $t\mapsto tz$ gives $j\colon\cf H\to\ls D$ with
$j(i(v))=i(v)z^{\chi(\deg v)}$; the polynomial map stays injective since the central exponents
differ. Then $j\circ i=\tw i\chi$ on the units $c(a)u_g$, hence everywhere, and $j$ preserves rank.

\emph{Sufficiency.} Use the setting before \cref{prop:direction} with $U=V_L$ and $\varphi=i$. Fix a
nontrivial finitely generated $H\le L$. For a finite set $s$ of square matrices over $X_H$ the block
diagonal sum has rank $\sum_{A\in s}\rk f(A)$ under every $f$, so by the reverse inequality the
character $\chi_s\ne0$ given for it satisfies $\rk\tw i{\chi_s}(A)=\rk i(A)$ for all $A\in s$. Take
an ultrafilter $l$ on the finite sets $s$ refining the filter of tails $\{s\supseteq s_0\}$. Then
\cref{lem:ultra-rank} applies to $R=X_H$, $f=i$ and $g_s=\tw i{\chi_s}$, the map $p$ of its proof
being $x\mapsto[(\tw i{\chi_s}(x))_s]$, so the eventual kernel of the $\chi_s$ is coset independent
in $H$. By \cref{lem:eventual-kernel} some epimorphism $\alpha\colon H\to\Z$ satisfies the
hypothesis of \cref{prop:direction} on $H$. As $H$ was arbitrary, \cref{prop:direction} shows that
$i$ is Linnell (injective by the case $M=1$), the $\alpha$ make $L$ locally indicable, and the last
clause of \cref{prop:direction} gives Hughes-freeness.
\end{proof}

%% file: sections/tree.tex

Here $T$ is a tree action of $G$ on $V$, $X$ a crossed product of $K$ with $G$, $i_v\colon X_{G_v}\to
D_v$ division representations and $\tr=\tr(T,X,i)$.

\begin{lemma}\label{lem:transversal}
Let $M\le L\le G$ and let $i$ be a division representation of $X_L$.
\begin{enumerate}[label=(\roman*)]
\item Let $I$ be finite and $s\colon I\to L$ such that each $g\in L$ has some $a$ with $gs_a^{-1}\in M$.
If $i$ is epic, the $i(u_{s_a})$ span $D_i$ over $\cf M$; if $i$ is Linnell and $s_as_b^{-1}\in M$
implies $a=b$, they form a basis.
\item If $M$ is locally indicable of finite index in $L$, any Linnell representations $i,j$ of $X_L$
admit exactly one ring isomorphism $e\colon D_i\to D_j$ with $e\circ i=j$.
\item Let $M$ have finite index in $L$, $i$ be Linnell and $E$ a ring in which $xy=1$ implies $yx=1$.
If $f\colon S\to E$ and $\rho\colon\cf M\to E$ are ring homomorphisms with $\rho(i(x))=f(x)$ for
$x\in X_M$, some ring homomorphism $p\colon D_i\to E$ has $p(i(x))=f(x)$ for $x\in X_L$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For homogeneous $v$ of degree $g$ and $gs_a^{-1}\in M$, $i(v)=i(vu_{s_a}^{-1})i(u_{s_a})$ lies in
the span $W$, so $Wi(v)\subseteq W$. The $d$ with $Wd\subseteq W$ form a subring, closed under
inverses since $y\mapsto yd$ is injective on the finite-dimensional $W$; by epicity it is $D_i$, and
$1\in W$. Independence is the Linnell condition.

(iii) Choose exactly one representative $s_a$ of each right $M$-coset in $L$; by (i) the
$i(u_{s_a})$ form a left basis of $D_i$ over $\cf M$. Let $\tau\colon D_i\to E$ be the additive map
with $\tau(c\,i(u_{s_a}))=\rho(c)f(u_{s_a})$ for $c\in\cf M$. For homogeneous $v$ of degree in $L$,
$u_{s_a}v=wu_{s_b}$ with $w$ homogeneous of degree in $M$, so $\tau(y\,i(v))=\tau(y)f(v)$. The basis
expansion of $1$ gives $\tau(1)=1$. The set of $a\in D_i$ with $\tau(ya)=\tau(y)\tau(a)$ for all $y$
contains the $i(v)$ and is closed under sums and products; if it contains $a\ne0$, then
$\tau(a^{-1})\tau(a)=\tau(1)=1$, so $\tau(a)\tau(a^{-1})=1$ by the hypothesis on $E$, and
$\tau(ya^{-1})\tau(a)=\tau(y)$ gives $\tau(ya^{-1})=\tau(y)\tau(a^{-1})$. By epicity $\tau$ is a ring
homomorphism, and only the values of $f$ on $X_L$ were used.

(ii) By \cref{lem:facts}(ii) the corestrictions of $i$ and $j$ to the division closures of
$i(X_M)$ and $j(X_M)$ are Linnell, hence Hughes-free by \cref{prop:direction}, so there is a ring
isomorphism between these closures over $X_M$. The argument of (iii), which uses $f$ only on
$X_L$, applies with $E=D_j$ and $f=j$, and with $E=D_i$ and $f=i$; the two homomorphisms are mutually inverse over
$X_L$, and they and $e$ are unique by epicity.
\end{proof}

Fix a vertex $\bar x$ in each orbit, $t_x\in G$ with $t_xx=\bar x$, and a set $E_0$ of adjacent pairs
consisting of one orientation of one edge in each edge orbit.

\begin{lemma}\label{lem:treerep}
\begin{enumerate}[label=(\roman*)]
\item Let every $i_v$ be epic. If $f\colon S\to E$ and $p_v\colon D_v\to E$ are ring homomorphisms with
$p_v\circ i_v=f$ on $X_{G_v}$, exactly one ring homomorphism $q\colon\tr\to E$ has $q\circ\trof=f$.
\end{enumerate}
Let now $G$ have a locally indicable subgroup of finite index and every $i_v$ be Linnell.
\begin{enumerate}[label=(\roman*),resume]
\item If $gx=y$, exactly one ring isomorphism $e\colon D_x\to D_y$ has $e(i_x(s))=i_y(u_gsu_g^{-1})$
for $s\in X_{G_x}$.
\item There are such isomorphisms $e_x\colon D_x\to D_{\bar x}$ for $g=t_x$, and for $(v,w)\in E_0$ an
epic division representation $j$ of $X_{G_v\cap G_w}$ and ring homomorphisms $D_j\to D_v$, $D_j\to D_w$
composing with $j$ to $i_v$ and $i_w$.
\item $\tr$ is nontrivial.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) A ring homomorphism out of $D_v$ is determined on $i_v(X_{G_v})$, so
$d\mapsto f(u_g)p_v(d)f(u_g)^{-1}$ is $p_{gv}\circ\theta$; the relations hold and $q$ is unique. (ii) Conjugation by
$u_g$ carries $X_{G_x}$ onto $X_{G_y}$ and cosets to cosets; apply \cref{lem:transversal}(ii). (iii) Let
$j$ be $i_v$ onto the closure of $i_v(X_{G_v\cap G_w})$ and use \cref{lem:transversal}(ii).
(iv) Fix $o\in V$ and the data of (iii). For an oriented edge $a$ of the quotient graph with
source $\bar x$ let $D_a$ be the edge division ring of its edge and $f_a\colon D_a\to D_{\bar x}$ the
map of (iii) followed by $e_x$, and choose a left basis $B_a\ni1$ of $D_{\bar x}$ over $f_a(D_a)$. A
\emph{step} is a pair $(a,b)$ with $b\in B_a$, its \emph{basis label}. A \emph{reduced labelled
path} is a path of steps in the quotient graph starting at $\bar o$ in which no step $(a,1)$ directly
follows a step along the reverse $a^{-1}$ of $a$. The \emph{endpoint fibre} $\Phi_x$ is the group of
finitely supported functions on the reduced labelled paths ending at $\bar x$ with values in
$D_{\bar x}$, a left $D_{\bar x}$-module and, through $e_x$, a left $D_x$-module; the \emph{frame} of
$x$ is the unit $[u_{t_x}]$ of $\tr$.

For an oriented edge $a$ from $\bar x$ to $\bar y$ the \emph{crossing} $\Phi_x\to\Phi_y$ sends a
coefficient $d=\sum_{b\in B_a}f_a(c_b)b$ at a path $p$ to the coefficients $f_{a^{-1}}(c_b)$ at the
paths $p(a,b)$, except that, when $p$ ends with a step $(a^{-1},b')$, the summand with $b=1$ is sent
to the coefficient $f_{a^{-1}}(c_1)b'$ at $p$ with that step deleted. The crossings of $a$ and
$a^{-1}$ are mutually inverse additive isomorphisms, and the crossing of $a$ carries left
multiplication by $f_a(c)$ to left multiplication by $f_{a^{-1}}(c)$. Translate the crossings to all
edges of $T$ by the homogeneous units; the intertwining identities of the edge division rings make
the translated crossing independent of the chosen transporter. Composition along the unique
geodesic from $o$ to $x$ gives additive isomorphisms $\tau_x\colon\Phi_o\to\Phi_x$ with $\tau_o=1$.
For a homogeneous unit $u$ of degree $g$ put
\[
\rho(u)=\tau_{gx}^{-1}A(u,x)\tau_x,
\]
where $A(u,x)$ is left multiplication, in the frames of $x$ and $gx$, by the image in
$D_{\bar x}$ of $u_{t_{gx}}uu_{t_x}^{-1}\in X_{G_{\bar x}}$; equivariance of the crossings makes this
independent of $x$. For $d\in D_v$ let $\rho_v(d)=\tau_v^{-1}(e_v(d)\,\cdot\,)\tau_v$. The
multiplication rules and the coefficient relations make $\rho$ a ring homomorphism on $S$ with
$\rho_v\circ i_v=\rho$ on $X_{G_v}$, so (i) gives $\rho\colon\tr\to\mathrm{End}(\Phi_o)$.

For evaluation, a step along $a$ from $x$ to $y$ with basis label $b$ contributes the product
$[u_{t_y}][u_{t_x}]^{-1}[b]_{\bar x}$; the value of a path is obtained by multiplying the value of
the path without its last step on the left by this product, and $\mathrm{ev}_x\colon\Phi_x\to\tr$
multiplies the value of each path on the left by its coefficient in $[\,\cdot\,]_{\bar x}$. The
identities $[u_{t_y}][u_{t_x}]^{-1}\cdot[u_{t_x}][u_{t_y}]^{-1}=1$ and
$[u_{t_y}][u_{t_x}]^{-1}[f_a(c)]_{\bar x}=[f_{a^{-1}}(c)]_{\bar y}[u_{t_y}][u_{t_x}]^{-1}$ show that
$\mathrm{ev}$ of a crossing is the step factor times $\mathrm{ev}$, also when a step is cancelled.
Hence $m\mapsto[u_{t_x}]^{-1}\mathrm{ev}_x(\tau_xm)$ does not depend on $x$ and takes $\rho(r)m$
to $r$ times its value at $m$. The empty path $m_0$ with coefficient $1$ has value
$[u_{t_o}]^{-1}$, a unit, so $r\mapsto\rho(r)m_0$ is injective, and $1\ne0$ as $m_0\ne0$.
\end{proof}

Let $E(x,y)\subseteq S$ consist of the finite sums of $c(a)u_g$, $a\ne0$, $gy=x$. A matrix $A$
with $m$ rows and $n$ columns \emph{satisfies nullity} if $AB=0$ implies $\ir A+\ir B\le n$ and, when
also $AC=1$ for some $C$, $m+\ir B\le n$.

An element $a\in\tr$ is a \emph{vertex entry from $y$ to $x$} if $a=0$, or $\bar x=\bar y$ and
$[u_{t_x}]a[u_{t_y}]^{-1}$ lies in the image of $D_{\bar x}$; sums, products and inverses of vertex
entries are vertex entries. For $x\colon I\to V$, a column $c\in\tr^I$ is a \emph{vertex column} if
for some $v$ every $c_a$ is a vertex entry from $v$ to $x_a$, and an \emph{edge column} if for some
$(v,w)\in E_0$ every $c_a$ is a vertex entry from $v$ to $x_a$ plus one from $w$ to $x_a$. A matrix
$A$ with rows indexed by $I$ and finitely many columns has a \emph{local column} if $Ab$ is a vertex
column for some column $b$ with a unit coordinate.

\begin{lemma}\label{lem:local-column}
Let the $i_v$ be epic, let the isomorphisms $e_x$ and the edge division representations of
\cref{lem:treerep}(iii) be given, and let $T$ have finitely many edge orbits. Let $I$ and $J$ be sets
of the lowest universe, $J$ finite, $x\colon I\to V$, $o\in V$ and $A\in\Mat IJ\tr$ a matrix
whose columns are edge columns and which has no local column. If $b\in\tr^J$ and for every $a\in I$
either $(Ab)_a=0$ or $x_a=o$ and $(Ab)_a=1$, then $b=0$. If moreover $I$ is finite and $\tr$ is
nontrivial, $A$ satisfies nullity.
\end{lemma}

\begin{proof}
The construction in the proof of \cref{lem:treerep}(iv) uses only epicity of the $i_v$ and the data
of \cref{lem:treerep}(iii); take it with base point $o$, and let $m_j=\rho(b_j)m_0$. Suppose $b\ne0$;
then some $m_j\ne0$, as $r\mapsto\rho(r)m_0$ is injective. For each column $j$, with edge $(v,w)$,
consider the two transports $\tau_v m_j$ and $\tau_w m_j$ to the endpoints of its edge, and choose,
among all these transported vectors, a nonzero coefficient at a path of maximal length, say at the
path $p$ of $\tau_v m_j$. Crossing the edge from $v$ to $w$ cannot produce a longer path. By the
definition of the crossing, the coefficient at $p$ therefore has only its edge coordinate in the
basis expansion, it lies in $f_a(D_a)$ for the oriented edge $a$ of $p$'s last step, and $p$ is
nonempty with last step along the reverse of the edge from $v$ to $w$. At the selected path $p$, all
other incoming oriented edges give zero: for a column whose edge lies in another orbit or is
oriented the other way, a nonzero coefficient at $p$ of its transport would, after one crossing,
give a nonzero coefficient at a longer path. For the columns $k$ of the orbit of $(v,w)$ in this orientation, the
coefficients at $p$, multiplied by the frame, are edge coefficients $b'_k$ which are vertex entries
at the far endpoint, at least one of them nonzero and hence a unit; put $b'_k=0$ for the other
columns. Now read the path $p$ in the equations: each $(Ab)_a$ is $0$ or $1$, and $\rho(1)m_0=m_0$
has no coefficient at a nonempty path, so the coefficient at $p$ of the transport of
$\rho((Ab)_a)m_0$ to $x_a$ vanishes. For a vertex entry $s$ from an endpoint of the edge of column
$k$ to $x_a$, the coefficient at $p$ of the transport of $\rho(s)m_k$ to $x_a$, multiplied by the
frame, differs from $sb'_k$ by a vertex entry from the far endpoint. Summing over the entries of
$A$, every $(Ab')_a$ is a vertex entry from one vertex, so $Ab'$ is a vertex column and $b'$ has a
unit coordinate: $A$ has a local column, a contradiction. Hence $b=0$.

For nullity let $I$ be finite and $\tr$ nontrivial. If $AB=0$, the first part applied to the
columns of $B$ gives $B=0$, so $\ir A+\ir B\le n$. If $AC=1$, the first part applied to column $k$
of $C$ with $o=x_k$ gives $C=0$, hence $1=0$ in the matrix ring over $I$, so $I$ is empty and
$m=0$.
\end{proof}

\begin{proposition}\label{prop:finite-quotient}
\begin{enumerate}[label=(\roman*)]
\item Let every $i_v$ be epic. Then $\tr$ is a Sylvester domain if and only if $\trof(A)$ satisfies
nullity for all finite sets $I,J$ in the lowest universe, $x\colon I\to V$, $y,z\colon J\to V$ with $y_b=z_b$ or $y_b,z_b$
adjacent, and $A\in\Mat IJ{X_G}$ with $A_{ab}\in E(x_a,y_b)+E(x_a,z_b)$.
\item If $G$ has a locally indicable subgroup of finite index, every $i_v$ is Linnell and $T$ has a
finite quotient (a finite $F\subseteq V$ meets every orbit and contains a translate of both ends of
every edge together), then $\tr$ is a Sylvester domain.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) In a Sylvester domain the first inequality holds and $AC=1$ gives $m=\ir1_m\le\ir A$.
Conversely, for a statement $\Pi$ implying
the second inequality for all matrices, call $A$ $\Pi$-bounded if it has the second property and, given
$\Pi$, nullity. If $A\oplus1_k$ is $\Pi$-bounded, so is $A$: pad $B$ and $C$; given $\Pi$, for minimal
$A\oplus1_k=PQ$ the last $k$ rows $Y$ of $P$ and the blocks $Z,Z'$ of $Q$ satisfy $YZ'=1$, $YZ=0$, so
$k+\ir A\le k+\ir Z\le\ir(A\oplus1_k)$. By block shears $A+BU^{-1}C$ is $\Pi$-bounded if
$\begin{psmallmatrix}A&B\\-C&U\end{psmallmatrix}$ is, where $U$ is invertible; in particular
\[
\begin{pmatrix}A&ce_a\\-e_b^{t}&1\end{pmatrix}\ \Longrightarrow\ A+ce_ae_b^{t}.
\]
As the $i_v$ are epic, $\tr$ is the union of $L_0=\trof(S)$, $L_{k+1}$ the sums of products of
elements of $L_k$ and their inverses, and a matrix over $L_{k+1}$ is a Schur term over $L_k$: a
product $bc$ is introduced with a new row and column through the Schur complement of
$\begin{psmallmatrix}a&b\\-c&1\end{psmallmatrix}$, an inverse of a unit $t$ by a pivot $t$, and
iterating, with block diagonal pivots for distinct entries, gives the assertion. So all
matrices are $\Pi$-bounded once all $\trof(A)$ are; $\Pi$ false gives the second inequality, then
$\Pi$ true nullity; and $1\ne0$, as in a zero ring the $1\times0$ matrix has $AC=1$
for the empty $C$, so nullity gives $1\le0$. Any $A$ over $X_G$ is a matrix of the condition plus summands $ce_ae_b^t$,
$c\in E(x_a,v)$; the display moves each along a walk from $y_b$ to $v$ into new columns on adjacent
pairs: at each step of the walk the new row has vertex $y_b$ and the new column has endpoints
$(y',y_b)$, where $y'$ is the next vertex of the walk.

(ii) We prove nullity for the matrices of (i). The finite quotient gives finitely many edge
orbits, $\tr\ne0$ by \cref{lem:treerep}(iv), and \cref{lem:treerep}(iii) gives the data of
\cref{lem:local-column}. Scaling columns by units $[u_g]$, every column is a vertex column or an edge
column. Induct on the number of columns. If $A$ has a local column $b$ with unit coordinate $b_j$,
replace column $j$ by $Ab$, a column operation. If $Ab=0$, delete it. Otherwise $(Ab)_a\ne0$ for some
$a$, and this vertex entry has a vertex entry $c$ as inverse. Left multiplication by the matrix $P$
with vertex entries that subtracts $(Ab)_yc$ times row $a$ from row $y\ne a$ clears that column
except at $a$; clearing row $a$ by column operations, which add right multiples of this column to
the others, changes only row $a$. It remains to prove nullity for $PM$ with row $a$ deleted, $M$ the
other columns, and its columns are again vertex or edge columns. If $A$ has no local column, no
column is a vertex column, as a vertex column is a local column with $b$ a unit vector, and
\cref{lem:local-column} gives nullity.
\end{proof}

For $N\le G$ let $\trof_N\colon X_N\to\tr_N$ be the tree ring of the action of $N$ on $T$, of $X_N$ and
of the restrictions $X_{N_v}\to\cf[i_v]{N_v}$ of the $i_v$. For nonempty $G$-invariant $W\subseteq V$ inducing a
connected graph, $T_W$ is the action on $W$.

\begin{lemma}\label{lem:subtree}
\begin{enumerate}[label=(\roman*)]
\item If $G$ has a locally indicable subgroup of finite index and the $i_v$ and the representations
$j_w$ of $X_{G_w}$, $w\in W$, are Linnell, exactly one ring isomorphism
$e\colon\tr(T,X,i)\to\tr(T_W,X,j)$ has $e([s])=[s]$ for $s\in S$.
\item If $G$ is finitely generated, $T_W$ has a finite quotient for some $W$.
\item Let $l$ be a filter on $\Lambda$ and $H_\lambda\le G$ with $g\in H_\lambda$ for
$l$-almost all $\lambda$, for every $g$. Then every finitely generated $M\le G$ satisfies
$M\le H_\lambda$ for $l$-almost all $\lambda$. Let the $i_v$ be epic. If $l$ is proper and $\tr_{H_\lambda}$ is a Sylvester domain
for $l$-almost all $\lambda$, so is $\tr$. For $M\le G$ and a finite matrix $A$ over $X_M$, for
$l$-almost all $\lambda$ the following holds: if $M\le H_\lambda$, then
$\ir\trof_{H_\lambda}(A)=\ir\trof(A)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The point of $W$ nearest to $v$ is fixed by $G_v$; restriction of division rings, \cref{lem:transversal}(ii)
and \cref{lem:treerep}(i) give inverse homomorphisms over $S$. (ii) Fix $o\in V$ and let $W$ be the union of the
geodesics from $o$ to its translates; translates of the vertices on the geodesics to the images of $o$
under finitely many generators cover it. (iii) A finitely generated $M$ is generated by finitely many $g$, each in $H_\lambda$ for almost all
$\lambda$, and finitely many such sets of $\lambda$ meet in one. Each $s\in S$ and, being rational in $i_v(X_{G_v})$, each element of $D_v$ lies in the
$H_\lambda$-data for almost all $\lambda$; partial evaluation and \cref{lem:treerep}(i) give a ring
homomorphism $q$ from $\tr$ to the reduced product of the $\tr_{H_\lambda}$ (the product modulo
almost everywhere equality). The coordinate maps $p_\lambda\colon\tr_{H_\lambda}\to\tr$ induce a map
from this reduced product to the reduced product of copies of $\tr$, and its composite with $q$ is
the diagonal. For the inner ranks, a minimal factorisation of $q(\trof(A))$ in the reduced product
lifts to factorisations over $\tr_{H_\lambda}$ for almost all $\lambda$, which bounds
$\ir\trof_{H_\lambda}(A)$ above, and the $p_\lambda$ carry factorisations over $\tr_{H_\lambda}$ back
to $\tr$, which bounds it below. For a zero product $AB=0$ over $\tr$, lift $q(A)$ and $q(B)$ to families
$(A_\lambda)$, $(B_\lambda)$; for almost all $\lambda$, $A_\lambda B_\lambda=0$, $p_\lambda(A_\lambda)=A$ and
$p_\lambda(B_\lambda)=B$, so the Sylvester inequality over $\tr_{H_\lambda}$ and
$\ir p_\lambda(Y)\le\ir Y$ give it over $\tr$. Nontriviality transfers in the same way, as $l$ is
proper.
\end{proof}

%% file: sections/edge.tex
By \cref{prop:matrix}, $\resX U$ is Hughes-free once it is epic and every square matrix over $X_H$,
$H\le G$ nontrivial and finitely generated, has a nonzero character of $H$ whose twist does not raise
its rank. After walk insertions every column is a part $P$ transported from one end $v$ of an edge
plus a part $Q$ transported from the other end $w$, and a twist acts on the two parts through
different stabilisers. \Cref{lem:vary} separates them on the kernel, \cref{lem:restrict-rank} turns
this into a rank inequality, and \cref{prop:incidence} chooses one character for all entries.

Throughout, $V_X$ is the group of units $c(a)u_g$, $a\ne0$, of $X_G$ and $\deg\colon V_X\to G$,
$c(a)u_g\mapsto g$; for a division representation $j$ of $X_G$ and $E\le G$, $\cf[j]E$ is generated
by the $j(u)$ with $\deg u\in E$ (\cref{lem:facts}(i)). For $H\le G$ and vertices $x,y$, an
\emph{$H$-entry from $y$ to $x$} is a finite sum of elements $u\in V_X$ with $\deg u\in H$ and
$\deg(u)y=x$. Families $v,w\colon I\to V$ form an \emph{edge transversal} if for each $k$ either
$v_k=w_k$ or $v_k,w_k$ are adjacent, and $k=l$ whenever $v_k,w_k$ are adjacent and some $g\in G$ maps
$(v_k,w_k)$ to $(v_l,w_l)$ or $(w_l,v_l)$.

\subsection{Varying one edge}\label{sec:edge-vary}

\begin{lemma}\label{lem:restrict-rank}
Let $f\colon D\to F$ be a homomorphism of division rings, $I$, $\mu$, $\iota_k$ and $\kappa_k$
($k\in I$) finite sets, $N$ a square matrix over $D$ indexed by $\bigsqcup_k\iota_k$ and $A$ a matrix
over $D$ with rows $\mu$ and columns $\bigsqcup_k\iota_k$ such that $AN=0$ and $\im N=\ker A$. Let
$Y_k\in\Mat{\iota_k}{\kappa_k}D$, $Z_k\in\Mat{\kappa_k}{\bigsqcup_l\iota_l}D$, $B_k\in\Mat{\iota_k}{\kappa_k}F$
and $r_k\colon\kappa_k\to\iota_k$ be such that the rows $\{k\}\times\iota_k$ of $N$ form $Y_kZ_k$ and the
rows of $Y_k$ and of $B_k$ indexed by $r_k(c)$, $c\in\kappa_k$, form identity matrices. If $A'$ is a
matrix over $F$ of the shape of $A$ with $\rk(A'\diag(B_k))\le\rk(A\diag(Y_k))$, then
$\rk A'\le\rk A$, and if moreover $A'=f(A)$, then $\im f(N_k)\subseteq\im B_k$ for every $k$, where
$N_k$ is the matrix of the rows $\{k\}\times\iota_k$ of $N$.
\end{lemma}

\begin{proof}
Let $n=\sum_k\card{\iota_k}$ and $b=\sum_k\card{\kappa_k}$. For $M$ with $n$ columns and $W$ with $n$
rows, rank and nullity of $M$ on $\im W$ give $\rk(MW)+\dim(\im W\cap\ker M)=\rk W$, hence
\begin{equation}\label{eq:edge-restriction}
\rk M+\rk W\le n+\rk(MW),\quad\text{with equality if and only if }\ker M\subseteq\im W.
\end{equation}
The identity rows give $\rk\diag(Y_k)=\rk\diag(B_k)=b$. As $\ker A=\im N$ and $N_k=Y_kZ_k$,
$\ker A\subseteq\im\diag(Y_k)$, so \eqref{eq:edge-restriction} is an equality for $(A,\diag(Y_k))$:
\[
\rk A=n-b+\rk(A\diag(Y_k)).
\]
For $(A',\diag(B_k))$ it gives $\rk A'\le n-b+\rk(A'\diag(B_k))\le n-b+\rk(A\diag(Y_k))=\rk A$. If
$A'=f(A)$ then $\rk A'=\rk A$, so both inequalities are equalities and $\ker A'\subseteq\im\diag(B_k)$
by \eqref{eq:edge-restriction}. Since $A'f(N)=f(AN)=0$, the columns of $f(N)$ lie in $\ker A'$, and
comparing blocks gives $\im f(N_k)\subseteq\im B_k$.
\end{proof}

\begin{lemma}\label{lem:vary}
Let $X$ be a crossed product of $K$ with $G$, $T$ a tree action of $G$ and $i=(i_v)$ a family of
epic division representations $i_v$ of $X_{G_v}$; suppose $\tr$ is a Sylvester domain and $U$ is a
universal division representation of $\tr$ with target $D_U$. Let $I$, $\mu$ and $\iota_k$ ($k\in I$)
be finite sets, $(v,w)$ an edge transversal indexed by $I$, $H\le G$, $x\colon\mu\to V$ and
$s_{kb}\in V_X$ for $b\in\iota_k$. Let $P,Q$ be matrices over $X_H$ with rows $\mu$ and columns
$\bigsqcup_k\iota_k$ such that $P_{a,(k,b)}$ is an $H$-entry from $\deg(s_{kb})v_k$ to $x_a$,
$Q_{a,(k,b)}$ is an $H$-entry from $\deg(s_{kb})w_k$ to $x_a$, and $Q_{a,(k,b)}=0$ whenever $v_k=w_k$.
Put $\hat P_{a,(k,b)}=U(\trof(P_{a,(k,b)}s_{kb}))$, define $\hat Q$ in the same way, $A=\hat P+\hat Q$,
$E_k=G_{v_k}\cap G_{w_k}$ and $F_k=\cf[\resX U]{E_k}$. Let $N$ be a square matrix over $D_U$
indexed by $\bigsqcup_k\iota_k$ with $AN=0$ and $\im N=\ker A$, let $n_k\in\N$,
$W_k\in\Mat{\iota_k}{\nset{n_k}}{F_k}$ and $Z_k\in\Mat{\nset{n_k}}{\bigsqcup_l\iota_l}{D_U}$ be such that
the rows of $N$ indexed by $\{k\}\times\iota_k$ form the matrix $W_kZ_k$ and the rows of $Z_k$ are
left linearly independent over $F_k$, and put $Y=\diag(W_k)_{k\in I}$. Then every square matrix $L$
over $D_U$ indexed by $\mu$ with $LAY=0$ satisfies $L\hat QY=0$.
\end{lemma}

\begin{proof}
Let $\Lambda=\operatorname{End}_\Z(D_U)$, $\lambda(d)\in\Lambda$ left multiplication by $d$, and
$\gamma=\lambda\circ U$. As $E_k\le G_{v_k}$, there is $f_k\colon F_k\to D_{v_k}$ with $U([f_k(a)]_{v_k})=a$.
Let $A_\tr$, $\hat Q_\tr$ be the matrices over $\tr$ with entries $\trof((P+Q)_{a,(k,b)}s_{kb})$ and
$\trof(Q_{a,(k,b)}s_{kb})$, and $M=\diag([f_k(W_k)]_{v_k})$, so $U(A_\tr M)=AY$. Let $N'$ have the rows of
the $Z_k$ as rows, so $YN'=N$ and $AYN'=0$. Fix $k$; we show that the block $k$ of columns of $L\hat QY$
is zero. If $v_k=w_k$, this block is zero because $Q_{a,(k,b)}=0$, and there is nothing to prove.
Henceforth $v_k$ and $w_k$ are adjacent.

\emph{The derivation.} Fix an additive $\zeta\in\Lambda$ commuting with $\lambda(F_k)$. We
construct $p\colon V\to\Lambda$ and an additive $\delta\colon\tr\to\Lambda$ with
$\delta(ab)=\delta(a)\gamma(b)+\gamma(a)\delta(b)$,
\begin{equation}\label{eq:edge-delta}
\delta(\trof u)=p_{\deg(u)y}\gamma(\trof u)-\gamma(\trof u)p_y\ \ (u\in V_X,\ y\in V),\qquad
\delta([d]_y)=[p_y,\gamma([d]_y)],
\end{equation}
$p_{v_k}-p_{w_k}=\zeta$ and $p_{v_l}=p_{w_l}$ for $l\ne k$. Put
$B(y,y')=\gamma(\trof h)\zeta\gamma(\trof h)^{-1}$ if $\deg(h)(v_k,w_k)=(y,y')$ for some $h\in V_X$
(two choices differ by a factor of degree in $E_k$, which commutes with $\zeta$) and $B(y,y')=0$
otherwise; then $B(\deg(h)y,\deg(h)y')\gamma(\trof h)=\gamma(\trof h)B(y,y')$. The tree gives $p$ with
$p_y-p_{y'}=B(y,y')-B(y',y)$ for adjacent $y,y'$; no inversions give $p_{v_k}-p_{w_k}=\zeta$, the
transversal condition gives $p_{v_l}=p_{w_l}$ for $l\ne k$, and equivariance of $B$ along paths shows that
$p_{\deg(h)y}\gamma(\trof h)-\gamma(\trof h)p_y$ is independent of $y$. For elements of a fixed degree the
right-hand side of the first formula of \eqref{eq:edge-delta} is additive, using the same $y$ for all
summands. For a product use $y$ for the right factor and its translate for the left factor; the two
middle terms cancel. So \eqref{eq:edge-delta} defines ring homomorphisms $a\mapsto(\gamma(a),\delta(a))$
from $S$ and from each $D_y$ into the square-zero extension $\Lambda\oplus\Lambda$, and they agree on
$X_{G_y}$ because the degrees of its homogeneous units fix $y$. \Cref{lem:treerep} gives $\delta$. Since
$\deg(us_{lb})v_l=x_a$ for the summands $u$ of $P_{a,(l,b)}$, and similarly for $Q$, \eqref{eq:edge-delta}
and the Leibniz rule for $M$ give
\begin{multline*}
\delta(A_\tr M)=\gamma(\hat Q_\tr M)\diag(\zeta_{(l,c)})\\
+\diag(p_{x_a})\gamma(A_\tr M)-\gamma(A_\tr M)\diag(p_{v_l}),
\end{multline*}
with $\zeta_{(l,c)}=\zeta$ for $l=k$ and $0$ otherwise.

\emph{The annihilator identity.} As $U$ is universal and $\tr$ Sylvester, $\rk(AY)=\ir(A_\tr M)$,
so $A_\tr M=P_1Q_1$ with $r=\rk(AY)$ middle columns; $U(P_1)$ has independent columns and the
columns of $U(Q_1)$ span, so $LU(P_1)=0$ and $U(Q_1)N'=0$, and the Leibniz rule for $P_1Q_1$ gives
$\lambda(L)\delta(A_\tr M)\lambda(N')=0$. The last two terms above vanish there since $LAY=0=AYN'$.
With $C$ the block $k$ of columns of $L\hat QY$, evaluation at $1$ leaves
\begin{equation}\label{eq:edge-annihilator}
\textstyle\sum_c C_{ac}\,\zeta(Z_{k,cb})=0\quad\text{for all }a,b\text{ and all additive }\zeta
\text{ commuting with }\lambda(F_k).
\end{equation}

\emph{Separating the rows.} For a row $c_0$ of $Z_k$, left independence over $F_k$ gives a left
$F_k$-linear $\ell$ on row vectors with $\ell(Z_{k,c_0})=1$ and $\ell(Z_{k,c})=0$ for $c\ne c_0$. Its
coordinate restrictions $\zeta_b$ commute with $\lambda(F_k)$, and summing \eqref{eq:edge-annihilator}
for $\zeta=\zeta_b$ over $b$ gives $C_{ac_0}=0$.
\end{proof}

Yin treats ranks on graph rings by other means: for $*$-regular coefficient rings under a
support condition on conditional expectations ((H) there), \cite[conclusion~2]{Yin398} states that the
actual rank is greatest among Sylvester ranks agreeing with the vertex ranks; for graphs of arbitrary
rings, \cite[lines~30--65]{Yin983} states that a greatest extension of compatible vertex Sylvester
ranks exists and that its rank is the input width minus a supremum over positive primitive trial
formulas (equation~(3) there). Here the variation is a derivation of $\tr$, and what is used is the
annihilator identity of \cref{lem:vary} together with one character for all entries.

\subsection{Choosing the character}\label{sec:edge-character}

In \cref{lem:transport,lem:transport-rank} we use the data fixed before \cref{prop:direction}: a
surjective homomorphism $\deg\colon U\to G$ and a homomorphism $\varphi\colon U\to D^\times$ to the unit
group of a division ring, with the division subrings $\cf[\varphi]M$ and power independence as defined
there, and, in \cref{lem:transport} only, $\varepsilon\in U$ with $\deg\varepsilon=1$ and
$\varphi(\varepsilon)=-1$; moreover $G$ acts on a set $V$. Write $\bar d$ for the constant series $d\in D\subseteq\ls D$. For $J\le G$ and
$\psi\colon J\to\Z$ put $\psi(g)=0$ for $g\notin J$ and $u^\psi=\overline{\varphi(u)}z^{\psi(\deg u)}$
for $u\in U$. For $P\le J$, a \emph{character twist} of $\psi$ on $P$ is a ring homomorphism
$k\colon\cf[\varphi]P\to\ls D$ with $k(\varphi(u))=u^\psi$ whenever $\deg u\in P$. For $r,c\in V$ the
\emph{transport relation} $\sim_{r,c}$ (for $\psi$) is the least relation between $D$ and $\ls D$ that
contains $(0,0)$, is closed under sums and contains
\[
\bigl(\varphi(h)\,a\,\varphi(g),\ h^\psi k(a)g^\psi\bigr)
\]
for $h,g\in U$ with $\deg h,\deg g\in J$ and $\deg(h)\deg(g)c=r$, $P\le G_{\deg(g)c}$, $k$ a character
twist of $\psi$ on $P$ and $a\in\cf[\varphi]P$.

\begin{lemma}\label{lem:transport}
Let $E\le G$, $s,t\in U$ and $q\in\cf[\varphi]E$, and suppose that every homomorphism onto $\Z$ from a
subgroup $P\le G$ with $\deg(s)^{-1}P\deg(s)\subseteq E$ is power independent. Then there is a
finitely generated $L\le G$ such that for every $J\le G$ containing $L$ and every $\psi\colon J\to\Z$
there is $\zeta\in\ls D$ with the following properties: the coefficients of $\zeta$ lie in
$\cf[\varphi]E$; $\zeta=0$ if $q=0$, and $\zeta=1$ if $s=t$ and $q=1$; for every $v\in V$ with
$E\le G_v$ and every $h\in U$ with $\deg h\in J$,
\[
\varphi(h)\varphi(s)\,q\,\varphi(t)^{-1}\ \sim_{\deg(h)\deg(s)v,\ \deg(t)v}\
h^\psi\,\overline{\varphi(s)}\,\zeta\,\overline{\varphi(t)^{-1}};
\]
and if $\zeta=\bar q$, then $\psi(L)=0$.
\end{lemma}

\begin{proof}
If $q=0$, take $L=1$ and $\zeta=0$. If $s=t$ and $q=1$, take $L=1$ and $\zeta=1$; the pair is the
generating pair with $P=1$, $a=1$ and $g=1$. Otherwise $q'=\varphi(s)q\varphi(s)^{-1}$ is nonzero and lies in
$\cf[\varphi]{E'}$, $E'=\deg(s)E\deg(s)^{-1}$. Among the rational expressions in the $\varphi(u)$,
$\deg u\in E'$, with value $q'$ choose one of least weight (\cref{lem:complexity}(a)) and write it as a
primitive expression times a terminal unit $u$ (\cref{lem:complexity}(b)); let $a$ be the value of the
primitive part and $P\le E'$ the finitely generated group generated by the degrees of its letters, so
that $q'=a\varphi(u)$ with $0\ne a\in\cf[\varphi]P$ and $\deg u\in E'$.

We claim that for every $\alpha\colon P\to\Z$, every character twist $k$ of $\alpha$ on $P$ and every
$n\in\Z$, $k(a)=\bar az^n$ forces $\alpha=0$ and $n=0$. If $\alpha=0$, then $k$ agrees with
$d\mapsto\bar d$ on the generators $\varphi(v)$, $\deg v\in P$, hence on $\cf[\varphi]P$, and
$\bar a=\bar az^n$ gives $n=0$. Let $\alpha\ne0$, write $\alpha=m\beta$ with $m>0$ and $\beta$ an
epimorphism, and choose $y\in U$ with $\deg y\in P$ and $\beta(\deg y)=1$. By power independence of $\beta$ and
\cref{lem:complexity}(c), $\cf[\varphi]P$ embeds in the skew Laurent series ring over
$\cf[\varphi]{\ker\beta}$ in a variable $T$ twisted by conjugation with $\varphi(y)$, with $\varphi(y)\mapsto T$
and the identity on $\cf[\varphi]{\ker\beta}$; let $a=\sum_ja_jT^j$ and let $n_0$ be the least $j$ with
$a_j\ne0$. As $z$ is central, $\sum_jc_jT^j\mapsto\sum_j\overline{c_j\varphi(y^j)}z^{mj}$ is a ring
homomorphism into $\ls D$; on $\varphi(v)$, $\deg v\in P$, it gives $\overline{\varphi(v)}z^{m\beta(\deg v)}
=v^\alpha$, so it agrees with $k$ on generators, hence on $\cf[\varphi]P$. The coefficient of $z^{mn_0}$ in
$k(a)$ is therefore $a_{n_0}\varphi(y^{n_0})\ne0$, and comparison with $k(a)=\bar az^n$ gives $mn_0=n$ and
$a=a_{n_0}\varphi(y^{n_0})$. By \cref{lem:complexity}(c) the coefficient expression of $a_{n_0}$ has weight at
most that of the primitive expression, and equality would put all its letters into $\ker\beta$ by
\cref{lem:complexity}(b), whereas $\beta(P)\ne0$. So $a$ is the value of an expression of smaller weight times
the unit $\varphi(y^{n_0})$, $\deg y^{n_0}\in P$, and absorbing $y^{n_0}$ into $u$ contradicts the minimality
of the weight. This proves the claim.

Put $g=ust^{-1}$ and $L=\langle P,\deg g\rangle$. Given $J\ge L$ and $\psi$, let $k$ be a character twist
of $\psi$ on $P$; it exists by the construction in the proof of \cref{prop:matrix}, because every
homomorphism from $P$ onto $\Z$ is power independent by hypothesis ($P\le E'$). Put
$\zeta=\overline{\varphi(s)^{-1}}\,k(a)g^\psi\,\overline{\varphi(t)}$. Its coefficients lie in
$\cf[\varphi]E$: $k$ takes values in the Laurent series over $\cf[\varphi]P$, conjugation by $\varphi(s)^{-1}$
maps $\cf[\varphi]P$ into $\cf[\varphi]E$, and $\deg(s^{-1}gt)=\deg(s)^{-1}\deg(u)\deg(s)\in E$. Moreover
$\varphi(s)q\varphi(t)^{-1}=a\varphi(g)$ and $\overline{\varphi(s)}\zeta\overline{\varphi(t)^{-1}}=k(a)g^\psi$;
since $\deg(g)\deg(t)v=\deg(u)\deg(s)v=\deg(s)v$ and $P\le E'\le G_{\deg(s)v}$, the displayed pair is a
generating pair of $\sim_{\deg(h)\deg(s)v,\deg(t)v}$. If $\zeta=\bar q$, then $k(a)=\bar az^{-\psi(\deg g)}$,
and the claim for $\alpha=\psi|_P$ gives $\psi|_P=0$ and $\psi(\deg g)=0$.
\end{proof}

\begin{lemma}\label{lem:transport-rank}
Suppose that every homomorphism onto $\Z$ from a subgroup of a stabiliser $G_v$, $v\in V$, is power
independent. Let $J\le G$, $\psi\colon J\to\Z$, $\mu,\nu$ finite sets, $A\in\Mat\mu\nu D$,
$B\in\Mat\mu\nu{\ls D}$, $x\colon\mu\to V$, $y\colon\nu\to V$ and $t\colon\nu\to U$ such that
$A_{ab}\varphi(t_b)\sim_{x_a,y_b}B_{ab}\overline{\varphi(t_b)}$ for all $a,b$. Then $\rk A=\rk B$.
\end{lemma}

\begin{proof}
Multiplying column $b$ of $A$ by the unit $\varphi(t_b)$ and of $B$ by $\overline{\varphi(t_b)}$ changes
no rank, so we may assume $t_b=1$. If $(d,e)$ is a generating pair of $\sim_{r,c}$, then $\deg(hg)$ carries
$c$ to $r$ with $\deg h,\deg g\in J$; by induction over the relation, $d$ and $e$ vanish whenever exactly
one of $r,c$ lies in a given $J$-orbit. Hence both matrices are block diagonal for the decomposition of
rows and columns by the $J$-orbits of the $x_a$ and $y_b$, and it suffices to treat the rows and columns
in one orbit $Jx$. Choose $s_a,s'_b\in U$ with degrees in $J$, $\deg(s_a)x_a=x$ and $\deg(s'_b)x=y_b$,
and a character twist $l$ of $\psi$ on $J\cap G_x$; it exists by the construction in the proof of
\cref{prop:matrix}. For a generating pair $(\varphi(h)a\varphi(g),h^\psi k(a)g^\psi)$ of
$\sim_{x_a,y_b}$ write
\[
\varphi(s_a)\varphi(h)\,a\,\varphi(g)\varphi(s'_b)=\bigl(\varphi(s_ah)\,a\,\varphi(s_ah)^{-1}\bigr)\,
\varphi(s_ahgs'_b).
\]
Here $\deg(s_ahgs'_b)\in J\cap G_x$, and the conjugated coefficient lies in $\cf[\varphi]{P'}$ for
$P'=\deg(s_ah)P\deg(s_ah)^{-1}\le J\cap G_x$; on this division subring $l$ and the conjugate of $k$ by
$(s_ah)^\psi$ agree on the generators $\varphi(u)$, hence everywhere. So $\varphi(s_a)A_{ab}\varphi(s'_b)$
lies in $\cf[\varphi]{J\cap G_x}$ and $l$ maps it to $s_a^\psi B_{ab}{s'_b}^\psi$. Scaling the rows and
columns by these units therefore turns the block of $A$ into a matrix over $\cf[\varphi]{J\cap G_x}$
and the block of $B$ into its image under the injective ring homomorphism $l$, and both ranks agree.
\end{proof}

\begin{proposition}\label{prop:incidence}
Let $G$ be locally indicable, $T$ a tree action of $G$, $X$ a crossed product of $K$ with $G$ and
$i=(i_v)$ a family of Hughes-free division representations $i_v$ of $X_{G_v}$; suppose $\tr$ is a
Sylvester domain and $U$ is a universal division representation of $\tr$. Let $H\le G$ be
nontrivial and finitely generated, $\mu,\kappa$ finite sets in the lowest universe, $x\colon\mu\to V$
and $y,y'\colon\kappa\to V$ with $y_b=y'_b$ or $y_b,y'_b$ adjacent for every $b$, and let $A$ be a
matrix over $X_H$ with rows $\mu$ and columns $\kappa$ such that every $A_{ab}$ is the sum of an
$H$-entry from $y_b$ to $x_a$ and an $H$-entry from $y'_b$ to $x_a$. Then there is a homomorphism
$\chi\colon H\to\Z$ with $\chi\ne0$ and $\rk\tw{j_H}\chi(A)\le\rk j_H(A)$, where $j_H$ is the restriction
of $\resX U$ to $X_H$ and $\tw{j_H}\chi$ its twist by $\chi$ as in \cref{prop:matrix}, with values in
$\ls{D_U}$.
\end{proposition}

\begin{proof}
We apply \cref{lem:transport,lem:transport-rank} with the group $V_X$ in place of the group $U$ of
these lemmas, the degree map, $D=D_U$,
$\varphi(u)=U(\trof(u))$, $\varepsilon=c(-1)u_1$ and the vertex set $V$ of $T$; then
$\cf[\varphi]E=\cf[\resX U]E$ and $u^\chi=\overline{\varphi(u)}z^{\chi(\deg u)}$, so that
$\tw{j_H}\chi(u)=u^\chi$ for $\deg u\in H$. If $P\le G$ fixes a vertex $v$, every homomorphism from $P$
onto $\Z$ is power independent: $i_v$ is Linnell by \cref{prop:direction}, so for $\beta\colon P\to\Z$
onto and $\beta(\deg t)=1$ the $u_{\deg t}^j$, which lie in distinct right cosets of $\ker\beta$, are left
independent over the division closure of $X_{\ker\beta}$ in $D_v$, and the injective map
$d\mapsto U([d]_v)$ carries this to $D_U$.

\emph{Sorting by edge orbits.} Representatives $(v_k,w_k)$, $k\in I$, of the unoriented $G$-orbits of
the pairs $(y_b,y'_b)$ form an edge transversal; index the columns by $\bigsqcup_k\iota_k$ so that
$\deg(s_{kb})(v_k,w_k)$ is $(y_b,y'_b)$ or $(y'_b,y_b)$ for some $s_{kb}\in V_X$. Then $A=P+Q$ as in
\cref{lem:vary} (for equal endpoints put both summands into $P$). Scaling column $(k,b)$ by
$\varphi(s_{kb})$, respectively $\overline{\varphi(s_{kb})}$, changes no rank, so with $\hat P,\hat Q$ as in
\cref{lem:vary} and $\hat P^\chi_{a,(k,b)}=\tw{j_H}\chi(P_{a,(k,b)})\overline{\varphi(s_{kb})}$, similarly
$\hat Q^\chi$, we must find $\chi\ne0$ with $\rk(\hat P^\chi+\hat Q^\chi)\le\rk(\hat P+\hat Q)$.

\emph{Normalised factorisation.} Write $A$ from now on for $\hat P+\hat Q$, and let $ACA=A$ and $N=1-CA$, so $AN=0$ and
$\im N=\ker A$. A factorisation $N_k=W_kZ_k$ with $W_k$ over $F_k=\cf[\resX U]{E_k}$ of least width
$n_k$ has rows of $Z_k$ left independent over $F_k$ and an invertible square submatrix $M_k$ of $W_k$ on
rows $r_k(c)$, $c\in\nset{n_k}$; replacing $W_k,Z_k$ by $W_kM_k^{-1},M_kZ_k$, these rows of $W_k$ form the
identity and the rows of $Z_k$ stay independent.

\emph{The common character.} Apply \cref{lem:transport} to every entry $W_k(b,c)$ with $E=E_k$,
$s=s_{kb}$ and $t=s_{k\,r_k(c)}$; its hypothesis holds by the first paragraph, since a subgroup $P$ with
$\deg(s)^{-1}P\deg(s)\subseteq E_k$ fixes $\deg(s)v_k$. Let $J$ be generated by $H$ and the finitely many
groups $L$; it is nontrivial and finitely generated, and as $G$ is locally indicable there is an
epimorphism $\psi\colon J\to\Z$. Let $B_k$ have the entries $\zeta$ given by \cref{lem:transport}; by its
two constant cases the rows $r_k(c)$ of $B_k$ form the identity. If $\im\bar N_k\subseteq\im B_k$ for
every $k$, then the pivot rows give $\bar Z_k=B'$ in $\bar N_k=B_kB'$, so $(B_k-\bar W_k)\bar Z_k=0$;
comparing the coefficients of each power of $z$, which are matrices over $F_k$, and using the left
independence of the rows of $Z_k$ over $F_k$ gives $B_k=\bar W_k$. Then every $L$ lies in $\ker\psi$, and
since $\psi\ne0$ on $J$ we get $\psi(H)\ne0$. We have proved the implication
\begin{equation}\label{eq:edge-implication}
\bigl(\im\bar N_k\subseteq\im B_k\text{ for every }k\bigr)\ \Longrightarrow\ \psi(H)\ne0.
\end{equation}
Set $\chi=\psi|_H$, allowing for the moment the possibility that $\chi=0$.

\emph{Comparison of ranks.} Let $Y=\diag(W_k)$ and $B=\diag(B_k)$. For a summand $u$ of
$P_{a,(k,b)}$ we have $\deg u\in H\le J$ and $\deg(us_{kb})v_k=x_a$, and \cref{lem:transport} with
$h=u$ and $v=v_k$ relates $\varphi(us_{kb})W_k(b,c)\varphi(t)^{-1}$ to
$u^\psi\overline{\varphi(s_{kb})}B_k(b,c)\overline{\varphi(t)^{-1}}$, $t=s_{k\,r_k(c)}$, for
$\sim_{x_a,\deg(t)v_k}$. Summing over $u$ and $b$, as $u^\chi=u^\psi$ for $\deg u\in H$, the entries of
$\hat PY$ and of $\hat P^\chi B$ in column $(k,c)$, multiplied on the right by $\varphi(t)^{-1}$ and by
$\overline{\varphi(t)^{-1}}$, are related, and likewise for $\hat Q$ with $w_k$. By
\cref{lem:transport-rank},
\[
\rk\bigl[\hat P^\chi B\ \ \hat Q^\chi B\bigr]=\rk\bigl[\hat PY\ \ \hat QY\bigr].
\]
Since $\hat P^\chi B+\hat Q^\chi B=[\hat P^\chi B\ \ \hat Q^\chi B]\binom11$, and since the implication
$LAY=0\Rightarrow L\hat QY=0$ of \cref{lem:vary} gives $Z'$ with $\hat QY=AYZ'$, so that
$[\hat PY\ \ \hat QY]=AY[1-Z'\ \ Z']$, we obtain
\[
\rk\bigl((\hat P^\chi+\hat Q^\chi)B\bigr)\le\rk\bigl[\hat P^\chi B\ \ \hat Q^\chi B\bigr]
=\rk\bigl[\hat PY\ \ \hat QY\bigr]=\rk(AY).
\]
Now \cref{lem:restrict-rank}, applied to $d\mapsto\bar d$, $Y_k=W_k$ and $A'=\hat P^\chi+\hat Q^\chi$, gives
$\rk A'\le\rk A$. If $\chi=0$, every $u^\chi$ with $\deg u\in H$ is $\overline{\varphi(u)}$, so $A'=\bar A$
and \cref{lem:restrict-rank} gives $\im\bar N_k\subseteq\im B_k$ for all $k$, whence $\psi(H)\ne0$ by
\eqref{eq:edge-implication}, a contradiction. Hence $\chi\ne0$.
\end{proof}

\subsection{Proof of Theorem A}\label{sec:edge-proof}

\begin{proof}[Proof of \cref{thm:A}]
\emph{Restriction of a universal division ring.} If $G$ is locally indicable, every $i_v$ Hughes-free,
$\tr$ Sylvester and $U$ universal, then $\resX U$ is Hughes-free. It is epic: as each $i_v$ is epic, the
division closure of $U(\trof(X_G))$ contains each $U([D_v]_v)$, hence $U(\tr)$, hence $D_U$. For the rank
condition of \cref{prop:matrix} write a matrix over $X_H$ as a sum of terms $c\,e_ae_b^t$, $c\in V_X$,
move each term along a walk to its starting vertex by the insertions of \cref{prop:finite-quotient},
which add $1$ to the rank under every map to a division ring, and apply \cref{prop:incidence} once to
the final matrix.

(i) Let $G$ be locally indicable and every $i_v$ Hughes-free, hence Linnell (\cref{prop:direction}).
For finitely generated $M\le G$ restrict $X$ to $X_M$, the action to $M$ and each $i_v$ to its
division closure on $X_{M\cap G_v}$, which is Linnell (\cref{lem:facts}(ii)). By
\cref{lem:subtree} $M$ preserves a subtree $T_W$ whose action has finite quotient, and the restricted
tree ring is isomorphic over $X_M$ to the tree ring of $T_W$ with Linnell vertex data, which is a
Sylvester domain by \cref{prop:finite-quotient} ($M$ is locally indicable). Hence by \cref{lem:subtree}(iii) $\tr$ is a Sylvester domain. By \cref{lem:facts}(iv) $\tr$ has a
universal division representation, and by the previous paragraph $\resX U$ is Hughes-free for every
universal $U$.

(ii) A Hughes-free embeddable group is locally indicable by definition. Conversely let $G$ be locally
indicable and $X$ a crossed product of $K$ with $G$. Each $G_v$ is Hughes-free embeddable, so the
restricted crossed product of $K$ with $G_v$ has a Hughes-free representation, which transferred to
$X_{G_v}$ gives a Hughes-free $i_v$; by (i), $\resX U$ is Hughes-free for a universal $U$ of $\tr$.

(iii) Let $L\le G$. Then $L$ is locally indicable and acts on $T$ without inversions with stabilisers
$L\cap G_v$, which are subgroups of $G_v$ and hence Hughes-free embeddable; by (ii), $L$ is
Hughes-free embeddable.
\end{proof}

%% file: sections/lewin.tex
Throughout, $G_v\cap G_w$ is locally cyclic for adjacent $v,w$.
For the Lewin property, $\resX U$ from \cref{thm:A}(i) is compared with an arbitrary division
representation $\beta$ of $X_G$. Since $\beta$ may kill elements of an edge ring $X_E$ and is undefined on $\cf E$,
Euclidean division moves row dependences over $\cf E$ into $X_E$, giving factorisations with left
inverses over $X_E$ that $\beta$ preserves.

\begin{proof}[Proof of \cref{thm:E}]
\emph{Local indicability.} Let every $G_v$ be locally indicable, let $H\le G$ be nontrivial
and finitely generated, and put $H_v=H\cap G_v$. The geodesics from a vertex to its
$H$-translates span an invariant subtree with finitely many orbits, containing a finite connected
set $R$ that meets each orbit once. If some edge $(r,w)$, $r\in R$, is not $H_r$-equivalent to an
edge inside $R$, the signed number of crossings of $H(r,w)$ along a walk from $r$ to $hr$, well
defined without inversions, is a homomorphism $H\to\Z$ taking the value $1$ at the $k$ with $w\in kR$.
Otherwise the $H_r$, $r\in R$, generate $H$, and we choose a finite generating set of $H$ within their
union. At $r\in R$ take the generators belonging to $H_r$ and one nonidentity marker from each
nontrivial stabiliser $H_r\cap H_{r'}$ of an incident edge. These elements, together with the incident
edge groups, generate $H_r$, by the normal form for the tree of groups given by the development of $R$
by cosets, which is connected and locally injective into the tree. Every element of an incident edge
group has a nonzero power equal to a power of its marker, as the edge group is locally cyclic. Every
finitely generated enlargement of the fixed finite list inside $H_r$ may be taken to be generated by
the list and finitely many elements of the incident edge groups, so the restriction of homomorphisms
to $\Q$ from the enlargement to the list is injective; its image is nonzero when $H_r\ne1$, as $H_r\le
G_r$ is locally indicable. Choose an enlargement whose image has least dimension. Taking common
enlargements shows that every vector of this least image extends uniquely and compatibly to all larger
enlargements, hence to a homomorphism $\varphi_r\colon H_r\to\Q$, nonzero for a nonzero vector. Take
variables $l_r$ only for the nontrivial $H_r$; there is at least one, as $H\ne1$. The nontrivial
intersections form a forest on these vertices, with fewer edges than vertices, so the equations
$l_r\varphi_r(e)=l_{r'}\varphi_{r'}(e)$ on the markers have a nonzero solution, even if a marker has value
zero under one or both maps. The maps $l_r\varphi_r$ then agree on the intersections, since every element
of an intersection has a nonzero power equal to a power of its marker, and they extend to a nonzero
homomorphism $H\to\Q$, whose image is finitely generated, hence cyclic.

\emph{Split edge factors.} Let $\delta$ be a Hughes-free representation of $X_L$, let $E\le L$ have
only cyclic finitely generated subgroups and let $A$ be a matrix over $D_\delta$ with finite row set
$\iota$. Then $A=\delta(W)Z$ with $W\in\Mat\iota{\nset n}{X_E}$ having a left inverse $B$ over $X_E$ and
the rows of $Z$ left independent over $\cf E$. Minimise $n$ among factorisations $A=\delta(W)Z$ with
$BW=1_n$, without yet imposing independence on $Z$; $W=1$ is one choice, and $n=0$ occurs when $A=0$. A
dependence of the rows of $Z$ has coefficients in $\cf P$ for a finitely generated, hence cyclic,
$P\le E$. For $P=1$ they lie in $\delta(c(K))$, and a column operation $\Omega$ over $c(K)$ leaves a single
nonzero one. For $P\ne1$, Hughes-freeness makes $\Lambda=\delta(X_P)$ a skew Laurent polynomial ring whose
Ore division ring is $D_P=\cf P$; a common left denominator gives a nonzero row $c$ over $\Lambda$ with
$cZ=0$, and division on the right with remainder of smaller width, the top coefficient cancelled
through the twisting automorphism, reduces $c\Omega$, $\Omega$ invertible over $\Lambda$, to a single nonzero entry
$(c\Omega)_i$. In both cases row $i$ of $\Omega^{-1}Z$ vanishes, and $\Omega$ lifts to $X_E$ since $\delta$ is injective
there. Deleting this row, column $i$ of $W\Omega$ and row $i$ of its left inverse $\Omega^{-1}B$ lowers $n$.

\emph{The Lewin property.} Let every $G_v$ be a Lewin group. If $T$ has no edge, it is one vertex $v$ and
$G=G_v$ is Lewin. Otherwise $G$ is locally indicable. Given $X$, choose Hughes-free $i_v$ on $X_{G_v}$ and a
universal $U$ of $\tr(T,X,i)$; by \cref{thm:A}(i) and its proof, $\delta=\resX U$ is Hughes-free and $\tr$
is a Sylvester domain. Let $\beta$ be a division representation of $X_G=S$ and $A$ a matrix over $S$; we
show $\rk\beta(A)\le\rk\delta(A)$. An \emph{entry from $y$ to $x$} is a sum of homogeneous units of degrees
$g$ with $gy=x$. Labelling all rows by $v$ and all columns by an edge $(v,w)$ makes $A$ an incidence matrix
plus single entries. A single entry from $u$ in column $b$ is moved along the walk from the start $y_b$ of
that column to $u$: for its first edge $(y_b,y')$ adjoin a row labelled $y_b$ with $-1$ in column $b$ and
$1$ in a new column labelled $(y',y_b)$, which receives the entry. Both ranks grow by one and every column
stays on an actual edge. So the columns are grouped by representatives $(v_j,w_j)$ of distinct edge
orbits, each with a chosen homogeneous transporter; right multiply each column by its transporter and
denote the resulting matrix by $A=P+Q$, $P$ having entries from $v_j$ and $Q$ from $w_j$ in the columns of
orbit $j$. Both ranks are unchanged. Let $C$ be square with $\im C=\ker\delta(A)$, and factor its rows
$C_j$ at orbit $j$ as $\delta(W_j)Z_j$ as above over $E_j=G_{v_j}\cap G_{w_j}$, with left inverses $B_j$.
As $\beta(B_j)\beta(W_j)=1$ and $\delta(B_j)\delta(W_j)=1$, both $Y'=\diag\beta(W_j)$ and
$Y=\diag\delta(W_j)$ have rank the number $b$ of their columns, and $\ker\delta(A)\subseteq\im Y$. With $N$
the number of columns of $A$,
\begin{multline*}
\rk\beta(A)\le N-b+\rk\bigl[\beta(P)Y'\ \ \beta(Q)Y'\bigr]
\le N-b+\rk\bigl[\delta(P)Y\ \ \delta(Q)Y\bigr]\\
=N-\rk Y+\rk\bigl(\delta(A)Y\bigr)=\rk\delta(A).
\end{multline*}
The first step is $\rk M+\rk Y'\le N+\rk(MY')$ for $M=\beta(A)$ together with
$\beta(A)Y'=[\beta(P)Y'\ \ \beta(Q)Y']\binom11$. In the second, both matrices are images of one matrix
$[PW\ \ QW]$ over $S$ with entries from $v_j$ or $w_j$, as $X_{E_j}\subseteq X_{G_{v_j}}\cap X_{G_{w_j}}$.
Such entries vanish between distinct orbits, and translating the rows and columns of one orbit to its
representative $v$ by homogeneous units gives a matrix $M$ over $X_{G_v}$ with $\rk\beta(M)\le\rk
\eta(M)=\rk\delta(M)$ for a Hughes-free universal representation $\eta$ of $X_{G_v}$: $\eta$ and the restriction of $\delta$ to
$\cf{G_v}$ are Linnell (\cref{prop:direction}, \cref{lem:facts}(ii)), hence isomorphic over $X_{G_v}$
(\cref{lem:transversal}(ii)), and ranks over $\cf{G_v}$ and $D_\delta$ agree. The third step is the
implication $\Theta\,\delta(A)Y=0\Rightarrow \Theta\,\delta(Q)Y=0$ of \cref{lem:vary} (with all transporters $1$),
which gives $Z'$ with $\delta(Q)Y=\delta(A)YZ'$, so $[\delta(P)Y\ \ \delta(Q)Y]=\delta(A)Y[1-Z'\ \ Z']$,
together with $\rk Y=b$. The last is $\rk(MY)+\dim(\im Y\cap\ker M)=\rk Y$ for $M=\delta(A)$ with
$\ker\delta(A)\subseteq\im Y$. So $\delta$ is universal and $G$ is Lewin.
\end{proof}

If every $G_v$ is Hughes-free embeddable, so is $G$: the $G_v$ are locally indicable, hence so is
$G$ by \cref{thm:E}, and \cref{thm:A}(ii) applies. If every $G_v$ is hereditarily Hughes-free
embeddable, then each $G_v$, as a subgroup of itself, is locally indicable, and \cref{thm:E} and
\cref{thm:A}(iii) show that $G$ is hereditarily Hughes-free embeddable. Under the hypotheses of the
Lewin part of \cref{thm:E}, for Hughes-free $i_v$, $X_G$ has a Hughes-free universal representation
and $\tr(T,X,i)$ a universal one, and for every universal $U$ of $\tr(T,X,i)$ and every Hughes-free
$\eta$ on $X_G$, $\eta$ is universal and $\rk\eta(A)=\rk\resX U(A)$ for all $A\in\Mat mn{X_G}$. Here
$\resX U$ is Hughes-free by \cref{thm:A}(i), and the isomorphisms of \cref{lem:facts}(ii) between
Hughes-free representations of $X_G$ preserve ranks.

\begin{corollary}\label{cor:free-stabilisers}
If $T$ is a tree action of a group $G$ on $V$ such that every $G_v$ is free and $G_v\cap G_w$ is locally cyclic for all adjacent $v,w\in V$, then every subgroup of $G$ is a Lewin group.
\end{corollary}

\begin{proof}
Let $H\le G$. A group $F'$ with an injective homomorphism $f$ to a free group $F$ acts through $f$ on the
Cayley tree of $F$ without inversions and with trivial stabilisers; the trivial group is a Lewin group,
since a crossed product of $K$ with it is $K$, and trivial edge groups are locally cyclic, so $F'$ is a
Lewin group by \cref{thm:E}. Now $H$ acts on the tree with stabilisers $H\cap G_v$, which embed in the
free groups $G_v$ and are therefore Lewin groups, and with locally cyclic edge groups
$H\cap G_v\cap G_w$; by \cref{thm:E}, $H$ is a Lewin group.
\end{proof}

Jaikin-Zapirain proves that the class of Lewin groups is closed under subgroups
\cite[Theorem~3.7, p.~16]{JZ}.

%% file: sections/descent.tex
This section proves \cref{thm:F} and the extremal incidence formula of \cref{cor:incidence}. For a
locally indicable normal subgroup $N$ of finite index, a rank bound over $X_N$ points one way only;
the other way comes from a matrix representation of $\tr$ over a Hughes-free division ring of $X_N$
in which the cosets of $N$ are visibly independent.

\begin{proof}[Proof of \cref{thm:F}]
Below, $i=(i_v)_v$ denotes Linnell representations of the $X_{G_v}$.

\paragraph{The coset matrix.} Let $N\trianglelefteq G$ have finite index, $B$ a Hughes-free
representation of $X_N$ (so $N$ is locally indicable), $\tr$ a Sylvester domain and $U$ a
universal representation of $\tr$ with $\rk U(\trof A)\le\rk B(A)$ for all square $A$ over $X_N$. We
show that $\resX U$ is Linnell. Put $Q=G/N$, choose $s(a)\in a$ for $a\in Q$, $v_a=u_{s(a)}$, let
$\pi_N\colon S\to X_N$ keep the terms $c(k)u_g$ with $g\in N$, and define
\begin{equation}\label{eq:descent-matrix}
f(x)_{ab}=B\bigl(\pi_N(v_a\,x\,v_b^{-1})\bigr),\qquad e(c)=\diag\bigl(\theta_a(c)\bigr)_{a\in Q},
\end{equation}
where $\theta_a\colon D_B\to D_B$ satisfies $\theta_a(B(x))=B(v_axv_a^{-1})$ on $X_N$; it exists by
\cref{lem:facts}(ii), the twisted representation being Linnell, hence Hughes-free by
\cref{prop:direction}. From $\pi_N(zn)=\pi_N(z)n$ for $n\in X_N$ and $y=\sum_cv_c^{-1}\pi_N(v_cy)$
we get $\pi_N(xy)=\sum_c\pi_N(xv_c^{-1})\pi_N(v_cy)$, so $f\colon S\to\Mat QQ{D_B}$ is a ring
homomorphism ($\pi_N(v_av_b^{-1})=\delta_{ab}$), and $f=e\circ B$ on $X_N$ by normality. In the row
of the identity coset, $f(v_a)_{1b}$ is $B(v_1)\ne0$ for $b=a$ and $0$ otherwise, so
$\sum_ae(c_a)f(v_a)=0$ gives $\theta_1(c_a)B(v_1)=0$ and $c_a=0$ for all $a$.

\paragraph{Extension and comparison.} For each $v$, $N\cap G_v$ is locally indicable of finite index
in $G_v$; the closures of $X_{N\cap G_v}$ in $i_v$ and in $B$ are Linnell, hence Hughes-free, and
identified by \cref{lem:facts}(ii), and \cref{lem:transversal} extends this identification
followed by $e$ to $D_v\to\Mat QQ{D_B}$, where one-sided inverses are two-sided. \Cref{lem:treerep}
gives $g\colon\tr\to\Mat QQ{D_B}$ with $g\circ\trof=f$. Let $C=\cf[\resX U]N$. If $B(A)$ is
invertible of size $n$, so is $g(\trof A)=e(B(A))$; a factorisation $\trof A=PR$ through $r<n$
columns would give $(g(\trof A)^{-1}g(P))g(R)=1_n$, which, read over $D_B$, factors the identity
matrix $1_{n\card Q}$ through $r\card Q$ columns with $r<n$; this is impossible over a division ring,
as $Q$ is nonempty. So $\ir\trof A=n$ and $U(\trof A)$ is invertible by \cref{lem:facts}(iv). The converse is the
hypothesis. By \cref{lem:facts}(iii) there is an isomorphism $\varphi\colon D_B\to C$ with
$\varphi B=U\trof$ on $X_N$; let $j$ be $\varphi$ followed by $C\subseteq D_U$.

\paragraph{Transfer of a relation.} Let $b_l\in D_B$, $r_l\in\tr$ with $\sum_lj(b_l)U(r_l)=0$. As $B$
is epic, by the proof of \cref{lem:facts}(iii) $b_l=B(\lambda_l)B(A_l)^{-1}B(\rho_l)$ with $A_l$ square
over $X_N$, $B(A_l)$ invertible. The block sum of the triples $(\trof\lambda_l,\trof A_l,\trof(\rho_l)r_l)$, whose values under $U$ and $g$ are
$j(b_l)U(r_l)$ and $e(b_l)g(r_l)$ because $U(\trof A_l)$ and $g(\trof A_l)$ are invertible, is a triple $(\lambda,A,\rho)$ over
$\tr$, $A$ of size $m$ and invertible under $U$ and $g$, with $U$-value $0$ and $g$-value
$y=\sum_le(b_l)g(r_l)$. By the bordered test of \cref{lem:facts}(iii) and \cref{lem:facts}(iv),
$A^+=\bigl(\begin{smallmatrix}A&\rho\\ \lambda&0\end{smallmatrix}\bigr)$ has inner rank $m$, say
$A^+=\bigl(\begin{smallmatrix}P\\ p\end{smallmatrix}\bigr)\bigl(\begin{smallmatrix}R&q\end{smallmatrix}\bigr)$
with $P,R$ of size $m$. Then $g(P)g(R)=g(A)$ is invertible, so $g(P)$ is, and
$y=g(p)g(R)g(A)^{-1}g(P)g(q)=g(p)g(q)=0$, the corner of $g(A^+)$.

\paragraph{Linnell property.} If $\sum_ac_aU(\trof v_a)=0$ with $c_a\in C$, the transfer and the
coset matrix give $c_a=0$. Writing $x\in S$ as $\sum_ax_av_a$ with $x_a\in X_N$ and using
injectivity of $j\circ B$, $U\trof$ is injective; $\resX U$ is epic since the $i_v$ are. For
$M\le G$, $h_1,\dots,h_n$ in distinct right $M$-cosets and a finite right transversal $r$ of
$M\cap N$ in $M$, \cref{lem:transversal} expands each coefficient in $\cf M$ over $\cf{M\cap N}$ on
the $u_{r_b}$; the $r_bh_a$ lie in distinct $(M\cap N)$-cosets, and grouping by $N$-cosets, the
independence above and the Linnell property of $C\cong D_B$ inside each $N$-coset kill all
coefficients.

\paragraph{The local hypothesis.} Let $G$ be finitely generated with a locally indicable subgroup
of finite index, whose normal core $N_0$ is again locally indicable. By \cref{lem:subtree} we may
pass to an invariant subtree with finite quotient; then $\tr$ is Sylvester by
\cref{prop:finite-quotient} and has a universal $U$ by \cref{lem:facts}(iv). Let $\tr_{N_0}$ be the tree ring of $N_0$ acting on $T$ with the
closures of the $X_{N_0\cap G_v}$ in the $i_v$, which are Linnell, hence Hughes-free
(\cref{prop:direction}). By \cref{thm:A}(i) it has a universal representation $U'$, and
$B=\resX{U'}$ on $X_{N_0}$ is Hughes-free. The canonical homomorphism $\tr_{N_0}\to\tr$ of
\cref{lem:treerep} followed by $U$ is a division representation of $\tr_{N_0}$, so universality
of $U'$ gives $\rk U(\trof A)\le\rk B(A)$ for square $A$ over $X_{N_0}$, and $\resX U$ is Linnell
by the steps above. For general $G$ and finitely generated $M\le G$, $M$ has a locally indicable subgroup of finite index, so the case just treated applies to $M$; restricting $X$, $T$ and $i$ to $M$ gives
a Sylvester tree ring $\tr_M$ with a universal $U_M$ inducing a Linnell representation of $X_M$,
unique up to unique isomorphism by \cref{lem:transversal}; call it $W_M$.

\paragraph{Proof of (i).} A Linnell representation of $X_G$ restricts to Linnell closures on the
$X_{G_v}$ by \cref{lem:facts}(ii). Conversely, with $H_F=\langle F\rangle$ for finite $F\subseteq G$
and an ultrafilter containing all $\{F:F\supseteq F_0\}$, let $D$ be the division closure of the
image of $X_G$, $x\mapsto(W_{H_F}(x))_F$, defined for almost all $F$, in the ultraproduct of the $D_{W_{H_F}}$. A square $A$
over $X_M$, $M$ finitely generated, has in $D$ the rank of $W_{H_F}(A)$ for almost all $F$, which
is that of $W_M(A)$ as the closure of $X_M$ in $W_{H_F}$ is Linnell; by \cref{lem:facts}(iii) the
closure of $X_M$ in $D$ is Linnell. If $\sum_ac_au_{h_a}=0$ in $D$ with $c_a\in\cf P$
and the $h_a$ in distinct right $P$-cosets, the $c_a$ lie in $\cf M$ for a finitely generated $M\le P$,
and the Linnell closure of $X_{M'}$, $M'=\langle M,h_1,\dots,h_n\rangle$, in which the $h_a$ lie in
distinct right $M$-cosets, gives $c_a=0$; with $P=1$ this is injectivity, so $D$ is Linnell. Two Linnell representations of $X_G$ give every square matrix
the rank under the relevant $W_{H_F}$, and \cref{lem:facts}(iii) gives an isomorphism, unique since both representations are epic.

\paragraph{Proof of (ii).} As all $\tr_M$ for finitely generated $M$ are Sylvester, so is $\tr$ by \cref{lem:subtree}; it has a
universal representation by \cref{lem:facts}(iv). For universal $U$, $\resX U$ is epic, and for
square $A$ over $X_M$, \cref{lem:subtree} gives $\ir\trof A=\ir\trof_{H_F}(A)$ for large $F$, that
is $\rk U(\trof A)=\rk U_{H_F}(\trof_{H_F}(A))$ by \cref{lem:facts}(iv), which is $\rk W_M(A)$ as in (i); as in (i), $\resX U$ is
Linnell. Assertion (b) is \cref{lem:facts}(iv). For (c), for a finite right transversal $s$ of $N$ the
$\resX U(u_{s(a)})$ are independent over $\cf N$ by the Linnell property and span by
\cref{lem:transversal}.
\end{proof}

The factor $d$ in \cref{thm:F}(ii)(b) cannot be lowered: for every tree ring $\tr(T,X,i)$, every
division representation $U$ of it and every $d\in\N$, the matrix $A=(1)\in\Mat11{\tr(T,X,i)}$ and
$\rho\colon a\mapsto U(a)1_d$ satisfy $\rk U(A)=1$ and $\rk\flt{\rho(A)}=d\rk U(A)$.

Let $G$ be locally indicable and every $i_v$ Hughes-free. The $i_v$ are Linnell by
\cref{prop:direction}, and every finitely generated subgroup is a locally indicable subgroup of
finite index of itself, so \cref{thm:F}(ii) applies; by \cref{thm:A}(i), $\resX U$ is moreover
Hughes-free for every universal $U$. If $j=(j_v)_v$ is a second family of Hughes-free
representations of the $X_{G_v}$, there is exactly one ring isomorphism
$e\colon\tr(T,X,i)\to\tr(T,X,j)$ with $e([x])=[x]$ for $x\in S$: \cref{lem:transversal}(ii) with
$M=L=G_v$ identifies $i_v$ and $j_v$ over $X_{G_v}$, and \cref{lem:treerep}(i) gives ring
homomorphisms both ways over $S$, mutually inverse and unique as the $i_v$ and $j_v$ are epic.

For \cref{cor:incidence} write $o(x)=\bar x$ with $\bar x$, $t_x$ as before \cref{lem:treerep},
and put $\phi_x=\trof(u_{t_x})$, a unit of $\tr$; vertex entries are as defined before \cref{lem:local-column}, and edge transversals as at the start of \cref{sec:edge}. For finite $I,\mu,\iota_j$, $\iota=\coprod_j\iota_j$,
$x\colon\mu\to V$, matrices $P,Q\in\Mat\mu\iota\tr$ with $P_{a,(j,b)}$, $Q_{a,(j,b)}$ vertex entries
from $v_j$, $w_j$ to $x_a$, a division representation $U$ of $\tr$, division subrings
$F_j\subseteq D_U$ and, for $n\colon I\to\N$, a family $W=(W_j)_j$ of $W_j\in\Mat{\iota_j}{\nset{n_j}}{F_j}$, put $Y=Y_W=\diag(W_j)$,
$A_W=(U(P)Y\ \ U(Q)Y)$ and $\kappa(W)=\card\iota-\sum_j\rk W_j+\rk A_W$.

\begin{proposition}\label{cor:incidence}
\begin{enumerate}[label=(\roman*)]
\item If every finitely generated subgroup of $G$ has a locally indicable subgroup of finite index,
the $i_v$ are Linnell, $U$ is universal, $(v_j,w_j)$ is an edge transversal, $Q_{a,(j,b)}=0$ when
$v_j=w_j$ and $F_j=\cf{G_{v_j}\cap G_{w_j}}$ in $\resX U$, then there are $l,r\colon I\to\N$ and
families $L=(L_j)_j$, $\Omega=(\Omega_j)_j$ with $L_j\in\Mat{\iota_j}{\nset{l_j}}{F_j}$ and
$\Omega_j\in\Mat{\iota_j}{\nset{r_j}}{F_j}$ such that $\rk U(P+Q)=\kappa(L)=\kappa(\Omega)$, and for every
$n\colon I\to\N$ and every family $W$ of $W_j\in\Mat{\iota_j}{\nset{n_j}}{F_j}$:
$\rk U(P+Q)\le\kappa(W)$; equality implies $\ker U(P+Q)\subseteq\im Y_W$ and
$\im W_j\subseteq\im\Omega_j$ for all $j$; and $\ker U(P+Q)\subseteq\im Y_W$ implies
$\im L_j\subseteq\im W_j$ for all $j$.
\item If $F_j=\cf{M_j}$ in $\resX U$ with $M_j\le G_{v_j}\cap G_{w_j}$, let $\Gamma=\coprod_j\nset{n_j}$
and $y\colon\Gamma\sqcup\Gamma\to V$ be $v_j$ on the first and $w_j$ on the second copy of $(j,b)$. For
finite $J$, injective $t\colon J\to V$ and $r\colon\mu\to J$, $c\colon\Gamma\sqcup\Gamma\to J$ with
$o(x_a)=t(r(a))$, $o(y_b)=t(c(b))$, there are $B_j\in\Mat{r^{-1}(j)}{c^{-1}(j)}{D_{t(j)}}$ with
$U(\phi_{x_a})(A_W)_{ab}U(\phi_{y_b}^{-1})=U([B_j(a,b)]_{t(j)})$ whenever $r(a)=c(b)=j$, and
$\kappa(W)=\card\iota-\sum_j\rk W_j+\sum_j\rk B_j$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) $\tr$ is Sylvester by \cref{thm:F}(ii). Rank--nullity on $\im Y$ gives $\rk U(P+Q)\le\kappa(W)$,
with equality if and only if $\ker U(P+Q)\subseteq\im Y$ and $U(Q)\im Y\subseteq U(P+Q)\im Y$.
Let $Z$ have column space $\ker U(P+Q)$ and factor its row blocks as $L_jZ_j$, $L_j$ over $F_j$,
rows of $Z_j$ left independent over $F_j$; then $\ker U(P+Q)\subseteq\im Y_L$. The derivation
$\delta$ of the proof of \cref{lem:vary} satisfies $\delta(a)=p_x\gamma(a)-\gamma(a)p_y$ for every
vertex entry $a$ from $y$ to $x$, by \eqref{eq:edge-delta} for the frames and the Leibniz rule, and
this is all that proof uses of its entries; so $\Theta U(P+Q)Y_L=0$ implies $\Theta U(Q)Y_L=0$,
whence $U(Q)Y_L=U(P+Q)Y_LZ'$ and $L$ attains. If $\ker U(P+Q)\subseteq\im Y_W$, then
$L_jZ_j=W_jZ'_j$ and row independence gives $\im L_j\subseteq\im W_j$. Both equality conditions
pass to sums of the spaces $\im W_j$, so finite dimension gives a greatest attaining family $\Omega$.
(ii) Every element of $F_j=\cf{M_j}$ is $U(b)$ for a vertex entry $b$ from $v_j$ to $v_j$, and
likewise for $w_j$, by induction on the division closure: for a homogeneous unit $h$ of $X$ of degree
$g\in M_j$ (such as $c(a)$ with $a\ne0$, or $u_g$), the element $\trof(h)$ is a vertex entry because $g$
fixes $v_j$, and so is $1$; sums, products and negatives of vertex entries
are vertex entries; and if $c=U(b)\ne0$, then $b\ne0$; write $\phi_{v_j}b\phi_{v_j}^{-1}=[c']_{o(v_j)}$ with $c'\ne0$ in the vertex
division ring; then $b'=\phi_{v_j}^{-1}[c'^{-1}]_{o(v_j)}\phi_{v_j}$ is a vertex entry with $b'b=1$, and
$c^{-1}=U(b')$.
Hence, as $M_j\le G_{v_j}\cap G_{w_j}$, $A_W$ is the image under $U$ of a matrix of vertex entries
from $y_b$ to $x_a$; entries between different orbits vanish, and conjugation by the $\phi$ makes
$A_W$, after permuting rows and columns, block diagonal with blocks $U([B_j]_{t(j)})$ of rank $\rk B_j$.
\end{proof}

For finite tracial graphs, \cite[(3), (4)]{Yin981} gives the nullity of an incidence operator as a
maximum over edge projections, with a least and a greatest maximising family; \cref{cor:incidence}
is a statement over division rings, proved with the algebraic edge derivation of \cref{lem:vary} and
with control of the coefficients.

%% file: sections/relator.tex
This section proves \cref{thm:C}; its engine is \cref{prop:transporter}.
For $A*B$ acting on its coset tree (edges $\{gA,gB\}$ labelled $g$) and $w=ab$ with $a\in A$ and
$b\in B$ nontrivial and $b^2\ne1$, a period $p$ of $w$ (defined below) and its translate $wp$ are
\[
A\;\text{---}\;aB\;\text{---}\;abA\;\text{---}\;abaB\;\text{---}\;ababA,
\]
$p$ being the first two edges, labelled $a$ and $ab$. The inductive step preserves the length of $p$;
what decreases is the number of \emph{transporters} of $p$, the elements carrying an edge of $p$ to
an edge of $p$, here $1$, $aba^{-1}$ and $ab^{-1}a^{-1}$.

Throughout, $T$ is a tree action of a group $P$ on a vertex set $V$. An element $w\in P$ is a
\emph{proper power} if $w=b^k$ for some $b\in P$ and $k\ge2$. For adjacent $x,y$, $T_{xy}$ is
$T$ with all edges $\{gx,gy\}$, $g\in P$, deleted, and the \emph{component stabiliser} $P^{xy}_v$ of
$v\in V$ consists of the $g\in P$ with $gv$ joined to $v$ in $T_{xy}$. The action is \emph{free on
edges} if only $1$ fixes two adjacent vertices. A subset $R$ of a group $H$ \emph{detects characters}
of $H$ if every homomorphism $H\to\Z$ vanishing on $R$ is zero. A \emph{period} of $w\in P$ is a walk
$p$ from a vertex $o$ to $wo$ with at least one edge such that $p$ followed by $wp$ is a path. A
homomorphism $q\colon P\to G$ is \emph{relatively Hughes-free over $T$} if for every locally indicable
group $H$, homomorphism $a\colon H\to G$, division ring $K$ and crossed product $X$ of $K$ with $H$
such that every $X_{a^{-1}(q(P_v))}$, $v\in V$, has a Hughes-free division representation, also $X_H$
has one. An element $w\in P$ has a \emph{conjugate basis} if there are $s\colon P/\nc w\to P$ with
$s(g)\nc w=g$ and an isomorphism from the free group on $P/\nc w$ onto $\nc w$ sending each $g$ to
$s(g)ws(g)^{-1}$.

\subsection{Deleting an edge orbit}\label{sec:relator-deletion}

\begin{lemma}\label{lem:staggered}
Let $P$ be a finitely generated locally indicable group with a tree action $T$, let $n\in\N$, let
$D_0\supseteq D_1\supseteq\dots\supseteq D_n$ be graphs on $V$ contained in $T$ and invariant under
$P$, and let $R_0,\dots,R_{n-1}\subseteq P$ be such that each $R_i$ is empty or a conjugacy class of
$P$ and no element of $R_i$ is a proper power. Put $R_{<i}=\bigcup_{j<i}R_j$.
Suppose that for every $i<n$ and $w\in R_i$ there are adjacent $x,y$ such that only $1$ fixes both,
$x$ is joined to $wx$ and $y$ to $w^{-1}y$ in $D_i$ with the edge $\{x,y\}$ removed, $x$ is not
joined to $wx$ in $D_{i+1}$, and every element of $R_{<i}$ lies in $P^{xy}_v$ for some $v\in V$. If
$R_{<n}$ detects characters of $P$, then every subgroup of $P$ containing $R_{<n}$ is $P$, and $g=1$
whenever $g\in P$, $v\in V$ and $v$ is joined to $gv$ in $D_n$.
\end{lemma}

The proof is given in \cref{app:deletion}.

\begin{proposition}\label{prop:deletion}
Let $P$ be a locally indicable group with a tree action $T$, let $w\in P$ be not a proper power, let
$p$ be a walk from a vertex $o$ to $wo$ such that $p$ followed by $wp$ is a path, and let $\{x,y\}$ be
an edge of $p$ such that only $1$ fixes $x$ and $y$. Then $P/\nc w$ is locally indicable and
$\nc w\cap P^{xy}_v=1$ for every $v\in V$.
\end{proposition}

The proof is given in \cref{app:deletion}.

\subsection{Vertex assembly and the transporter induction}\label{sec:relator-induction}

\begin{lemma}\label{lem:extension}
Let $G$ be a group, $K$ a division ring and $X$ a crossed product of $K$ with $G$.
\begin{enumerate}[label=(\roman*)]
\item If $N$ is a normal subgroup of $G$, $X_N$ has a Hughes-free division representation and $G/N$
is Hughes-free embeddable, then $X_G$ has a Hughes-free division representation.
\item If $N$ is a normal subgroup of $G$ and $N$ and $G/N$ are Hughes-free embeddable, then so is
$G$; if $N$ and $G/N$ are hereditarily Hughes-free embeddable, then so is $G$.
\item If $f\colon G\to H$ is a homomorphism and $\ker f$ and $H$ are hereditarily Hughes-free
embeddable, then so is $G$.
\item If $f$ is a homomorphism from $G$ to a free group or to $\Z$ and $X_{\ker f}$ has a
Hughes-free division representation, then so has $X_G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $B$ be a Hughes-free representation of $X_N$ and $s$ a section of $G\to G/N$. Conjugation by
$u_{s(a)}$ extends to $D_B$ by \cref{lem:facts}(ii) and $u_{s(a)}u_{s(b)}u_{s(ab)}^{-1}\in X_N$; with
these constants and twisted coefficients, symbols $v_a$ acting on finitely supported columns give a
crossed product $Y$ of $D_B$ with $G/N$ into which $X_G$ embeds by coset expansion. Let $j$ be a
Hughes-free representation of $Y$ and $i$ its restriction to $X_G$. It is epic, because $D_j$ is the
division closure of $D_B$, which is generated by the image of $X_N$, and of the $v_a$, which are images of
the $u_{s(a)}$. For the criterion of \cref{prop:direction} let $P\le G$ be nontrivial and finitely
generated. If $P\le N$, the test takes place in $B$. Otherwise choose $\alpha\colon P\to\Z$ induced by an
epimorphism of the image of $P$ in the locally indicable group $G/N$. If $\beta\colon Q\to\Z$, $Q\le P$,
satisfies $\alpha|_Q=m\beta$ with $m>0$, then $\beta$ kills $Q\cap N$; distinct powers of an element of
$\beta$-height one have images in distinct cosets of the image of $\ker\beta$ in $G/N$, the coefficient
division ring $\cf{\ker\beta}$ lies in the division closure of the corresponding subring of $Y$, and the
Linnell property of $j$ (\cref{prop:direction}) gives the power independence of $\beta$. (ii) $G$ is
locally indicable as an extension of locally indicable groups, and (i) applies to every crossed product;
for the hereditary statement apply this to $L\cap N\trianglelefteq L$ and $L/(L\cap N)\cong LN/N\le G/N$
for every $L\le G$. (iii) follows from (ii) for each $L\le G$ with $\ker(f|_L)\le\ker f$ and
$L/\ker(f|_L)\cong f(L)$. (iv) A character factors through the free group on one letter with the same
kernel. Through $f$, $G$ acts without inversions on the Cayley tree of the free group with all
stabilisers $\ker f$, and is locally indicable as $\ker f$ and the free group (a Lewin group by
\cref{thm:E}) are; apply \cref{thm:A}(i).
\end{proof}

The extension theorem for Hughes-free embeddability is due to Hughes \cite{Hughes72}, as
\cite[p.~5]{FGS} records.

For a family of elements $r_i\in P$ and vertices $v_i$ of a second tree action $U$ of $P$ ($i\in I$),
and a vertex $z$ of $U$, let $N_z$ be the subgroup generated by the $ar_ia^{-1}$ with $i\in I$, $a\in P$
and $av_i=z$.

\begin{lemma}\label{lem:vertex-assembly}
Let $T$ and $U$ be tree actions of $P$, $r\colon I\to P$ and $v\colon I\to V(U)$ with $r_iv_i=v_i$ for
every $i$ and $v_i,v_j$ in distinct orbits for $i\ne j$, and suppose that for every $i$ and every
neighbour $y$ of $v_i$ only $1$ in $N_{v_i}$ fixes $y$. Let $q'\colon P\to G$ be surjective with kernel
$\nc{r_i:i\in I}$, and suppose that for every $i$ the quotient map of $P_{v_i}$ by the normal closure of
$r_i$ in $P_{v_i}$ is relatively Hughes-free over the action of $P_{v_i}$ on $T$ and $r_i$ has a conjugate
basis in $P_{v_i}$. Then $q'$ is relatively Hughes-free over $T$, and there are $s\colon I\times G\to P$
with $q'(s_j)=j_2$ for $j=(j_1,j_2)$ and an isomorphism from the free group on $I\times G$ onto $\ker q'$ sending each $j$
to $s_jr_{j_1}s_j^{-1}$.
\end{lemma}

\begin{proof}
The subgroups $N_z$ satisfy $N_z\le P_z$ and $aN_za^{-1}=N_{az}$, and only $1$ in $N_z$ fixes a neighbour of
$z$; for $z$ outside the orbits of the $v_i$, $N_z=1$, and $N_{v_i}$ is the normal closure of $r_i$ in
$P_{v_i}$, as the $v_i$ lie in distinct orbits. For each vertex $z$ of $U$ let $\Phi_z=(P/N_z)\times
P^{\N}$, where $P/N_z$ is the set of left cosets, and let $a\in P$ act from $\Phi_z$ to $\Phi_{az}$ by
$(tN_z,m)\mapsto(ta^{-1}N_{az},m)$. An element of $P_z\cap P_y$, $y$ adjacent to $z$, acts on $\Phi_z$
freely, since $ta^{-1}N_z=tN_z$ means $a\in N_z$; the factor $P^{\N}$ makes the numbers of free orbits on
$\Phi_z$ and on $\Phi_y$ equal, and matching the orbits gives bijections $\Phi_z\to\Phi_y$ intertwining
the actions of $P_z\cap P_y$. Transporting along paths to a base vertex as in \cref{lem:treerep} gives a
representation of $P$ on the functions $\Phi_o\to\Z$ in which $g\in P_z$ acts trivially exactly when
$g\in N_z$. It kills every $r_i$, so $\ker q'\cap P_z=N_z$. Hence $\ker q'$ acts freely on edges and,
being generated by elements fixing vertices (an extra edge orbit would carry a signed crossing character
vanishing on vertex stabilisers), has a quotient tree $W$ on which $G$ acts without inversions with
stabilisers $q'(P_z)$.

Let $a\colon H\to G$ and $X$ be as in the definition of relative Hughes-freeness. Then $H$ acts on $W$
through $a$, the stabiliser of the image of $z$ being $H_z=a^{-1}(q'(P_z))$. If $z$ is not a translate of
some $v_i$, $q'$ is injective on $P_z$ and $H_z$ acts on $T$ through $(q'|_{P_z})^{-1}\circ a$, with
stabilisers contained in the groups $a^{-1}(q'(P_u))$; restricting their Hughes-free representations and
applying \cref{thm:A}(i) to $H_z$ gives one for $X_{H_z}$. If $z=bv_i$, conjugation by $b$ reduces to
$z=v_i$, where $q'$ induces an isomorphism of $P_{v_i}/N_{v_i}$ onto $q'(P_{v_i})$, and the relative
Hughes-freeness of the quotient map of $P_{v_i}$ gives a Hughes-free representation of $X_{H_z}$.
\Cref{thm:A}(i) on $W$ finishes, $H$ being locally indicable. Finally $\ker q'$ is the free product of the
$N_z$ along a subtree of representatives of its vertex orbits; the translates of $v_i$ in it correspond
to the cosets of $q'(P_{v_i})$ in $G$, and $N_{v_i}$ has the conjugate basis of $r_i$, indexed by
$P_{v_i}/N_{v_i}\cong q'(P_{v_i})$. For each $i$ the product of a transversal of $G/q'(P_{v_i})$ with this
index set indexes exactly $G$, which gives the basis indexed by $I\times G$.
\end{proof}

For $w\in P$, its \emph{conclusion} on a subgroup $J\ni w$ acting on $T$ means: the quotient map of $J$
by the normal closure of $w$ in $J$ is relatively Hughes-free over the action of $J$ on $T$, and $w$ has a
conjugate basis in $J$.

\begin{lemma}\label{lem:star}
Let $P$ be locally indicable with a tree action $T$ that is free on edges, let $w\in P$ be not a proper
power, let $p$ be a period of $w$, and let $J$ be generated by $w$ and the transporters of $p$. If the
conclusion of $w$ holds on $J$, it holds on $P$.
\end{lemma}

\begin{proof}
Keep the edges of $T$ that lie in no translate $gp$, and add for every coset $gJ$ a centre joined by
spokes to all vertices of the union of the translates $hp$, $h\in gJ$. Translates $gp$ and $g'p$ sharing an
edge differ by a transporter, so they have the same centre; the union of the translates with one centre
is connected, because $w$ joins consecutive copies and the transporters give overlaps; and distinct unions
share no edge. So the new graph $U$ is connected, and a simple cycle in it would lift, through paths
inside these unions, to a closed trail in $T$ without repeated edges; $U$ is a tree, on which $P$ acts
without inversions. The centre $J$ has stabiliser $J$, and its neighbours are vertices of $T$. By
\cref{prop:deletion} for $J$, which is locally indicable, only $1$ in the normal closure of $w$ in $J$
fixes a neighbour, because the stabiliser of a vertex of $T$ lies in its component stabiliser. So
\cref{lem:vertex-assembly}, with $I$ a point, $r=w$ and the centre $J$, gives the conclusion of $w$ on $P$:
the conjugate basis indexed by $G=P/\nc w$ is the required one.
\end{proof}

For a homomorphism $\chi\colon P\to\Z$, an \emph{interval cover} of $T$ for $P_0=\ker\chi$ is a family of
$P_0$-invariant subgraphs $Y_i\subseteq T$, $i\in\Z$, such that every edge $e$ of $T$ lies in some $Y_i$ and,
for every edge $e$, the set of $i$ with $e$ in $Y_i$ is an interval. Its \emph{level components} are the pairs $(i,c)$ with $c$ a
component of $Y_i$, two of them adjacent when they lie at successive levels and share a vertex.

\begin{lemma}\label{lem:height-cover}
\begin{enumerate}[label=(\roman*)]
\item The level components of an interval cover of $T$ form a tree, on which $P_0$ acts without
inversions.
\item Let $w,s\in P$, $p$ a period of $w$ from $o$, $\{x,y\}$ an edge such that only $1$ fixes $x$ and $y$
and some edge of $p$ is a translate of $\{x,y\}$, $\chi\colon P\to\Z$ with $\chi(s)=1$, and $r_i=s^iws^{-i}\in P_0$ for $i\in\Z$. Then
there is an interval cover of $T$ for $P_0$ such that for every $i$, $s^ip$ is a period of $r_i$, $r_i$
fixes the level component at level $i$ containing $s^io$, and for $j=i\pm1$ some edge of $s^ip$ is not
in $Y_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The level components at levels $i$ and $i+1$ containing a vertex are adjacent, and an edge of $Y_i$
lies in one component at level $i$, so the graph is connected. If two vertices of a component at level $i$
are also connected through lower levels, their unique path in $T$ lies in $Y_i$ and in the union of the
lower levels, so each of its edges lies in some $Y_j$, $j<i$, hence in $Y_{i-1}$ by the interval
condition; thus they lie in a single component at level $i-1$. Considering the highest level of a cycle,
this excludes cycles. $P_0$ preserves levels, so it acts without inversions.
(ii) Label the edges of the orbit by the injective map $g\mapsto\{gx,gy\}$, let $l\le u$ be the least and
greatest values of $\chi$ on the labels of the edges of $p$ in the orbit ($l=u$ is allowed), and let $Y_i$
keep the edges outside the orbit and the orbit edges whose label has $\chi$-value in $[i+l,i+u]$. These
are $P_0$-invariant, cover $T$ and have the interval property. The labels of the orbit edges of $s^ip$ have
values in $[i+l,i+u]$ and those of the translates $r_i^ks^ip$ the same values, as $\chi(r_i)=0$; so the
axis of $r_i$ lies in $Y_i$, $s^ip$ is a period of $r_i$, and $r_i$ fixes the level component containing
$s^io$. The edge of $s^ip$ of value $i+l$ is missing from $Y_{i+1}$, and that of value $i+u$ from
$Y_{i-1}$.
\end{proof}

\begin{proposition}\label{prop:transporter}
Let $P$ be a locally indicable group with a tree action $T$ that is free on edges, let $w\in P$ be not a
proper power, let $p$ be a period of $w$, and let $q\colon P\to P/\nc w$ be the quotient map. Then
$P/\nc w$ is locally indicable, $q$ is injective on every vertex stabiliser, $w$ has a conjugate basis,
and $q$ is relatively Hughes-free over $T$.
\end{proposition}

\begin{proof}
Let $\{x,y\}$ be an edge of $p$. By \cref{prop:deletion}, $P/\nc w$ is locally indicable and $\nc w$
meets $P^{xy}_v\supseteq P_v$ trivially, so $q$ is injective on $P_v$. The last two assertions are the
conclusion of $w$ on $P$; we prove it by strong induction on the number of transporters of $p$, which is
finite because two edges admit at most one transporter. By \cref{lem:star} it suffices to prove the
conclusion on the subgroup generated by $w$ and the transporters of $p$, whose transporters of $p$ are
those of $p$ in $P$. We may therefore assume that $P$ is generated by $w$ and the transporters of $p$; in
particular $P$ is finitely generated.

\emph{The detecting case.} If $\{w\}$ detects characters of $P$, the steps Detection, Exit and Generation
of the proof of \cref{lem:staggered} in \cref{app:deletion}, with $D_n=T$, no earlier relators and $\{x,y\}$ oriented so that $w$
moves $x$ away from $y$ along its axis, show that every component
stabiliser $P^{xy}_v$, being finitely generated and locally indicable without nonzero homomorphisms to
$\Z$, is trivial, and that $P=\langle a\rangle$ with $w=a^{\pm1}$. So $P$ is generated by $w$, which has
infinite order as $P$ is torsion-free; the quotient is trivial, which makes $q$ relatively Hughes-free,
and $w$ alone is the basis.

\emph{The character kernel.} Otherwise some epimorphism $\chi\colon P\to\Z$ kills $w$, and as $P$ is
generated by $w$ and the transporters, $\chi$ is nonzero on a transporter. Let $P_0=\ker\chi$, $\chi(s)=1$ and
$r_i=s^iws^{-i}\in P_0$, $i\in\Z$. Then $\chi$ induces an epimorphism $\psi\colon P/\nc w\to\Z$, $q$ restricts
to a surjection $P_0\to\ker\psi$, and its kernel $\nc w$ is the normal closure of the $r_i$ in $P_0$. Choose an
orbit of edges met by $p$ and apply \cref{lem:height-cover}: its level components form a tree $\mathcal Y$ with an
action of $P_0$; let $v_i$ be the level component at level $i$ containing $s^io$. The $v_i$ lie at distinct
levels, hence in distinct $P_0$-orbits, $r_iv_i=v_i$, $s^ip$ is a period of $r_i$, and $N_{v_i}$ is the normal
closure of $r_i$ in $(P_0)_{v_i}$. Let $c$ be a neighbour of $v_i$, a component at level $j=i\pm1$, and $e$ an
edge of $s^ip$ not in $Y_j$. As $Y_j$ is $P_0$-invariant, it contains no translate of $e$, so $c$ is connected
in $T$ with the $(P_0)_{v_i}$-orbit of $e$ deleted; an element of $N_{v_i}$ fixing $c$ maps a vertex of $c$ to a
vertex of $c$ and lies in a component stabiliser for $e$, so it is $1$ by \cref{prop:deletion} for
$(P_0)_{v_i}$, $r_i$ and $s^ip$. Conjugation by $s^{-i}$ takes the transporters of $s^ip$ in $(P_0)_{v_i}$ to
transporters of $p$ lying in $P_0$, missing the one on which $\chi$ is nonzero, so the induction hypothesis
gives the conclusion of $r_i$ on $(P_0)_{v_i}$. By \cref{lem:vertex-assembly}, $q|_{P_0}$ is relatively Hughes-free
over $T$ and $\nc w$ has a basis indexed by $\Z\times\ker\psi$; multiplying the section at level $i$ by
$s^i$ on the right gives the conjugate basis of $w$, as $(i,g)\mapsto g\,q(s)^i$ is a bijection
$\Z\times\ker\psi\to P/\nc w$. Finally let $a\colon H\to P/\nc w$ and $X$ be as in the definition of
relative Hughes-freeness, and $N=\ker(\psi\circ a)$. The preimages under $a|_N$ of the $q((P_0)_v)$ lie in those of
the $q(P_v)$, so the relative Hughes-freeness of $q|_{P_0}$ gives a Hughes-free representation of $X_N$, and
\cref{lem:extension}(iv) for $\psi\circ a$ gives one of $X_H$.
\end{proof}

\subsection{One-relator products}\label{sec:relator-products}

\begin{proof}[Proof of \cref{thm:C}(i) and (ii)]
Let $A,B$ be locally indicable and $w$ admissible. The coset tree of $A*B$, with vertices $g\bar A$,
$g\bar B$ for the images of the factors and edges $\{g\bar A,g\bar B\}$ labelled $g$, is a tree by
alternating normal forms; the action is free on edges with vertex stabilisers the conjugates of
$\bar A$ and $\bar B$, so $A*B$ is locally indicable by \cref{thm:E}.
Cyclic reduction gives a conjugate $w'=cwc^{-1}=a_1b_1\cdots a_mb_m$, $m\ge1$, with all $a_j\in\bar A$,
$b_j\in\bar B$ nontrivial, which is not a proper power. Its prefixes $a_1,a_1b_1,\dots$ label a walk $p$
from $\bar A$ to $w'\bar A$, a period of $w'$ since consecutive labels of the alternating sequence
differ. \Cref{prop:transporter} for $w'$, with $\nc{w'}=\nc w$, shows that $\Gn1$ is locally indicable,
$q_1$ is injective on $\bar A$ and $\bar B$, and $q_1$ is relatively Hughes-free over the coset tree.
It also gives a conjugate basis $s'$ of $w'$; then $s(g)=s'(gq_1(c)^{-1})c$ satisfies $q_1(s(g))=g$, and
$\nc w$ is free on the elements $s(g)ws(g)^{-1}=s'(gq_1(c)^{-1})\,w'\,s'(gq_1(c)^{-1})^{-1}$, $g\in\Gn1$,
so $w$ has the conjugate basis $s$. For (i), take $a$ the inclusion of $L$, locally indicable as a
subgroup of $\Gn1$: the preimages of the $q_1(g\bar Ag^{-1})$ and $q_1(g\bar Bg^{-1})$ are the
intersections of $L$ with the conjugates of $q_1(A)$ and of $q_1(B)$, as in the hypotheses. For (ii) take
$L=\Gn1$, these conjugates being isomorphic to $A$ and $B$; for hereditarily Hughes-free embeddable
$A,B$, every $L\le\Gn1$ meets them in groups isomorphic to subgroups of $A$ and $B$, so $\Gn1$ is
hereditarily Hughes-free embeddable.
\end{proof}

\begin{proof}[Proof of \cref{thm:C}(iii)]
Let $A,B$ be hereditarily Hughes-free embeddable, hence locally indicable, $n>0$ and $H\le\Gn n$. If
$H$ is hereditarily Hughes-free embeddable it is locally indicable, so torsion-free, as a nontrivial
finite cyclic group has no epimorphism to $\Z$. Conversely let $H$ be torsion-free. By the proof of
(i) and (ii), $\Gn1$ is hereditarily Hughes-free embeddable and $\nc w$ is free on the
$e_g=s(g)ws(g)^{-1}$, $g\in\Gn1$; each $hwh^{-1}$ equals some $xe_gx^{-1}$ with $x\in\nc w$, as
$hs(q_1(h))^{-1}\in\nc w$. The image $M$ of $\nc w$ in $\Gn n$ is the kernel of $\pi\colon\Gn n\to\Gn1$
and is generated by the images $a_g$ of the $e_g$, whose orders divide $n$. Any elements $v_g$ with $v_g^n=1$
in a group $D$ define a homomorphism $M\to D$, $a_g\mapsto v_g$, because the homomorphism on $\nc w$
given on the basis kills every $(xe_gx^{-1})^n$, hence all conjugates of $w^n$, which generate
$\ker(\nc w\to M)$. So $M$, with the generators $a_g$, has the universal property of the free product of
cyclic groups of order $n$ indexed by $\Gn1$.

Now $L=\ker(\pi|_H)\le M$ is torsion-free, so each $\langle a_g\rangle$ acts freely on $M/L$ and there
are $b_g\colon M/L\to M$ with $b_g(a_g^{-1}x)=b_g(x)a_g$. Let $F$ be free on symbols $c_{g,x}$,
$(g,x)\in\Gn1\times M/L$, and let $a_g$ act on maps $f\colon M/L\to F$ by
\[
(a_gf)(x)=c_{g,x}^{-1}\,c_{g,a_g^{-1}x}\,f(a_g^{-1}x).
\]
The products telescope, so $a_g^{\ord(a_g)}$ acts trivially and, by the universal property, the action
extends to $M$. With $\varepsilon\colon F\to M$, $c_{g,x}\mapsto b_g(x)$, induction on words gives
$(mf)(x)=(m1)(x)f(m^{-1}x)$ and $\varepsilon((m1)(x))=m$, where $1$ is the constant map. So
$l\mapsto(l1)(L)$ is a homomorphism $L\to F$, injective as $\varepsilon$ recovers $l$. Free groups are
hereditarily Hughes-free embeddable by \cref{thm:E} and \cref{thm:A}(iii) for their Cayley trees, hence so
is $L$, and \cref{lem:extension}(iii) for $\pi|_H\colon H\to\Gn1$ completes the proof.
\end{proof}

%% file: sections/fox.tex
This section proves the coherence criterion used for \cref{thm:D} and \cref{thm:B}. If $p(w)$ has
order $n$, the derivative of $w^n$ is the norm $\sum_{c\in C}c$ of $C=\langle p(w)\rangle$ times
that of $w$ \eqref{eq:fox-norm}. Over a normal subgroup $H$ with $C\cap H=1$, the terms $sc$ of the
norm occupy distinct $H$-cosets. This proves independence before applying the common operator
induced by the derivative, and a graded-sum argument proves injectivity of that operator; no
division by $\card C$ occurs. We begin with the coherence and scalar-extension notions.

\begin{definition}\label{def:coherent}
A ring $R$ is \emph{left coherent} if its finitely generated left ideals are finitely presented, and
\emph{left and right coherent} if $R$ and $\op R$ are left coherent. Let $\varphi\colon R\to D$ be a
ring homomorphism to a division ring, and for an $R$-linear $g\colon\fs RI\to\fs RJ$ let
$\scx\varphi g\colon\fs DI\to\fs DJ$ be the $D$-linear map with
$\scx\varphi g(e_a)=\varphi_*(g(e_a))$, $\varphi_*$ applying $\varphi$ coefficientwise. Then
$\varphi$ has \emph{right flat dimension at most one} if
$\ker\scx\varphi g=\spn_D\varphi_*(\ker g)$ for all sets $I,J,L$ and $R$-linear
$g\colon\fs RI\to\fs RJ$, $f\colon\fs RJ\to\fs RL$ with $\im g=\ker f$. For a field $k$ and a group
$H$, $\varphi\colon k[H]\to D$ is \emph{Linnell} if it is injective, $\varphi(k[H])$ generates $D$
as a division ring, and for all $L\le H$, $n\in\N$ and $g\colon\nset n\to H$ such that
$g_ag_b^{-1}\in L$ implies $a=b$, the $\varphi(g_a)$ are left linearly independent over the division
subring generated by the $\varphi(al)$, $a\in k$, $l\in L$.
\end{definition}

\begin{lemma}\label{cor:exactness}
A ring homomorphism $\varphi\colon R\to D$ to a division ring has right flat dimension at most
one if and only if $\im\scx\varphi d=\ker\scx\varphi g$ for all sets $T,I,J,L$ and $R$-linear maps
$\fs RT\xrightarrow d\fs RI\xrightarrow g\fs RJ\xrightarrow f\fs RL$ with $\im d=\ker g$ and
$\im g=\ker f$, and if and only if the same holds for every left $R$-module $M$ and all such maps
together with a surjective $R$-linear $\pi\colon\fs RL\to M$ with $\im f=\ker\pi$.
\end{lemma}

\begin{proof}
$\im\scx\varphi d=\spn_D\varphi_*(\im d)$; conversely let $d$ be the map from the free module on
$\ker g$. For the second form take $M=\fs RL/\im f$ and $\pi$ the quotient map.
\end{proof}

A group algebra $k[N]$ is the crossed product of $k$ with $N$ with $c(a)=a1$ and $u_g=g$. For a
homomorphism $p\colon F(I)\to G$ from the free group on $I$, a \emph{derivation along $p$} is a map
$d\colon F(I)\to W$ to a left $k[G]$-module with $d(ab)=d(a)+p(a)d(b)$ for all $a,b$.

\begin{lemma}\label{lem:fox}
Let $k$ be a field, $I$ a set, $G$ a group, $p\colon F(I)\to G$ a homomorphism, $M=\fs{k[G]}I$ with
basis $(e_i)$, $\delta\colon M\to k[G]$ the $k[G]$-linear map with $\delta(e_i)=p(i)-1$. There is a
derivation $\partial\colon F(I)\to M$ along $p$ with $\partial(i)=e_i$. Every such $\partial$ satisfies
$\delta(\partial a)=p(a)-1$ for all $a\in F(I)$, and if $p$ is surjective, then $\ker\delta$ is the
$k[G]$-span of $\partial(Y)$ for every $Y\subseteq F(I)$ with $\ker p=\nc Y$.
\end{lemma}

\begin{proof}
Letting the generator $i$ act on $M$ by $x\mapsto e_i+p(i)x$ and taking the image of $0$ gives a derivation $\partial\colon F(I)\to M$
along $p$ with $\partial(i)=e_i$. Let $\partial$ be any such derivation, let $Y\subseteq F(I)$ with
$\ker p=\nc Y$ and let $Z$ be the $k[G]$-span of $\partial(Y)$. First $\partial(1)=0$,
$\partial(a^{-1})=-p(a)^{-1}\partial a$, and induction on words gives $\delta(\partial a)=p(a)-1$. The $a$ with $p(a)=1$ and $\partial a\in Z$ form a subgroup,
normal because $\partial(bab^{-1})=p(b)\partial a$ when $p(a)=1$, so it contains $\ker p$; as
$\partial x=\partial(xy^{-1})+p(xy^{-1})\partial y$, $p(x)=p(y)$ implies $\partial x-\partial y\in
Z$. If $p$ is surjective, then for a section $t$ of $p$ let $f\colon k[G]\to M$ be $k$-linear with $f(g)=\partial t(g)$. Then
$f(g\delta(e_i))-ge_i=\partial t(gp(i))-\partial(t(g)i)\in Z$, so $f(\delta x)-x\in Z$ for all
$x\in M$ by linearity, and $\ker\delta=Z$ because $\delta\partial r=p(r)-1=0$ for $r\in Y$.
\end{proof}

\begin{lemma}\label{lem:independent}
Let $\varphi\colon R\to D$ be an injective ring homomorphism to a division ring, making $D$ a left
$R$-module. A left $R$-module $V$ has an \emph{independent presentation} if there are an exact sequence
$B\xrightarrow{\sigma}A\xrightarrow{g}E\xrightarrow{\varpi}V\to0$ with $A,E$ projective and $B$ free
with basis $(b_\xi)_{\xi\in\Xi}$, and a $\varphi$-semilinear $e\colon A\to U$ to a left $D$-space with
$(e(\sigma(b_\xi)))_\xi$ left independent.
\begin{enumerate}[label=(\roman*)]
\item If $f\colon P_1\to P_0$ is $R$-linear between projective modules and $\operatorname{coker}f$ has an
independent presentation, then $\ker f$ is projective and every $R$-linear $\ker f\to D$ extends to $P_1$.
\item If $R/\mathfrak a$ has one for every finitely generated left ideal $\mathfrak a$, then $R$ is left
coherent.
\item If every left $R$-module has one, then $\varphi$ has right flat dimension at most one.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Extension along $\sigma$.} Every $R$-linear $\beta\colon B\to D$ is $t\circ\sigma$ for an $R$-linear $t\colon A\to D$:
take $t=m\circ\gamma\circ e$ with $\gamma$ a $D$-linear left inverse of $\fs D\Xi\to U$,
$e_\xi\mapsto e(\sigma(b_\xi))$, and $m(e_\xi)=\beta(b_\xi)$; with $\beta=\varphi\circ{}$(coordinates),
$\sigma$ is injective, so $\ker g\cong B$. (i) Put $V=\operatorname{coker}f$. Lift the identity of $V$ to $u\colon P_0\to E$ and
$v\colon E\to P_0$, then $uf$ to $w'\colon P_1\to A$ with $gw'=uf$, $vg$ to $z'\colon A\to P_1$
with $fz'=vg$, and $1-vu$ to $\eta\colon P_0\to P_1$ with $f\eta=1-vu$. Then $a=1-z'w'-\eta f$ maps
$P_1$ into $\ker f$, and $x=a(x)+z'(w'(x))$ with $w'(x)\in\ker g$ for $x\in\ker f$. So $\ker f$ is a
direct summand of $P_1\oplus\ker g$, hence projective, and an $R$-linear $\beta\colon\ker f\to D$
extends to $\beta a+tw'$, where $t\circ\sigma=\beta z'\sigma$ by the extension along $\sigma$. (ii) For a row
$f\colon R^n\to R$ with image $\mathfrak a$, (i) makes $K=\ker f$ projective with all functionals
$\varphi\circ\lambda$, $\lambda\colon K\to R$, extending to $R^n$. Choose a dual basis
$(y_\alpha,\lambda_\alpha)$ of $K$ and $x_1,\dots,x_r\in K$ whose images span
$\spn_D\varphi_*(K)$, and let $T_0$ be the union of the finite supports of the
$(\lambda_\alpha(x_l))_\alpha$. For $\alpha\notin T_0$ the extension of $\varphi\circ\lambda_\alpha$
is a $D$-linear functional on $D^n$ vanishing on every $\varphi_*(x_l)$, hence on $\varphi_*(K)$, so
$\lambda_\alpha=0$ by injectivity of $\varphi$, and $K$ is generated by the $y_\alpha$,
$\alpha\in T_0$. Jaikin-Zapirain and Linton derive coherence from global dimension at most two and weak
dimension at most one of the division ring \cite[Corollary~3.3, p.~17]{JZL}. (iii) Let $\im g'=\ker f'$ for
$g'\colon\fs R{I'}\to\fs R{J'}$ and $f'\colon\fs R{J'}\to\fs R{L'}$; the inclusion
$\spn_D\varphi_*(\ker g')\subseteq\ker\scx\varphi{g'}$ is clear. If $x\in\ker\scx\varphi{g'}$ lies
outside the span, choose a $D$-linear $l$ vanishing on the span with $l(x)=1$. The map
$y\mapsto l(\varphi_*y)$ kills $\ker g'$. By (i) for $f'$, $\ker f'$ is
projective, so the corestriction $g'\colon\fs R{I'}\twoheadrightarrow\ker f'$ has a right inverse
$s$; the composite $l\circ\varphi_*\circ s$ extends by (i) to $t\colon\fs R{J'}\to D$, and
$t(g'(y))=l(\varphi_*y)$ for all $y$, as $s(g'(y))-y\in\ker g'$. Extending $t$ $D$-linearly to
$\hat t$ on $\fs D{J'}$ gives $\hat t\circ\scx\varphi{g'}=l$, so
$1=l(x)=\hat t(\scx\varphi{g'}(x))=0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:graded-sum}
Let $D$ be a division ring and $U$ a group with a surjective homomorphism $\deg\colon U\to\Gamma$
onto a group and a homomorphism $\phi\colon U\to D^\times$ such that for every $P\le\Gamma$, every epimorphism
$\chi\colon P\to\Z$ and every $t\in U$ with $\chi(\deg t)=1$ the powers $\phi(t)^m$, $m\in\Z$, are
left independent over the division closure of $\phi(\deg^{-1}\ker\chi)$. Let $\pi\colon\Gamma\to Q$
be a homomorphism to a locally indicable group, $S$ a finite nonempty set, $b\colon S\to Q$
injective, $\mu,\nu$ finite sets and $A_a\in\Mat\mu\nu D$, $a\in S$, with labels
$r\colon\mu\to Q$, $c\colon\nu\to Q$, such that each nonzero entry $(A_a)_{ij}$ is $\phi(u)$ for
some $u\in U$ with $\pi(\deg u)c_j=r_ib_a$. Then $\rk A_a\le\rk\sum_SA_a$ for some $a\in S$. If
instead $\mu,\nu$ are arbitrary index sets and the rows lie in $\fs D\nu$, and each $A_a$ with $a\in S$
has independent rows, then so does $\sum_SA_a$.
\end{lemma}

\begin{proof}
Fix $o\in S$ and put $b'_a=b_ab_o^{-1}$ and $c'_j=c_jb_o^{-1}$, so that the condition reads
$\pi(\deg u)c'_j=r_ib'_a$; let $L$ be generated by the $b'_a$. If $L=1$, then $S=\{o\}$. Otherwise
take an epimorphism $\chi\colon L\to\Z$, put $\omega(a)=\chi(b'_a)$, $m=\min\omega$ and
$S'=\omega^{-1}(m)$, a proper subset of $S$, as $\omega(o)=\chi(1)=0$ while $\chi(b'_a)\ne0$ for some $a$, the $b'_a$
generating $L$. First,
$\rk\sum_SA_a=\rk\sum_SA_az^{\omega(a)}$ over $\ls D$. Entries vanish between a row label $x$ and a
column label $y$ not related by $\pi(\deg s)y=xl$ with $s\in U$, $l\in L$, so both ranks are sums
over the blocks of related labels; on a block with base $x$ choose $s_i,t_j\in U$ and
$l_i,m_j\in L$ with $\pi(\deg s_i)r_i=xl_i$ and $\pi(\deg t_j)c'_j=xm_j$. For $P$ the preimage of
$L$ under $\rho=x^{-1}\pi(\cdot)x$, write $\chi\circ\rho=e\psi$ with $e\in\N$ and
$\psi\colon P\to\Z$ onto, or $e=0$. As in the necessity part of the proof of \cref{prop:matrix},
the power tests for $\psi$ give a ring homomorphism $j$ from the division closure of
$\phi(\deg^{-1}P)$ to $\ls D$ with $j(\phi(u))=\phi(u)z^{\chi(\rho(\deg u))}$ (sending a
height-one unit $t$ to $tz^e$, or the inclusion if $e=0$). It maps
$\phi(s_i)(A_a)_{ij}\phi(t_j)^{-1}$, whose degree has $\rho$-image $l_ib'_am_j^{-1}$, to
\[
\phi(s_i)z^{\chi(l_i)}\,(A_a)_{ij}z^{\omega(a)}\,\phi(t_j)^{-1}z^{-\chi(m_j)},
\]
and scaling rows and columns by units and applying ring homomorphisms of division rings preserve
rank. Second, multiplying by $z^{-m}$ gives a matrix over $D[[z]]$ with constant term
$\sum_{S'}A_a$, so $\rk\sum_{S'}A_a\le\rk\sum_SA_az^{\omega(a)}$. Induction on $\card S$, applied to
$S'$, proves the first assertion. For the second, restrict a finite
dependence among rows of $\sum_SA_a$ to its finitely many rows and to the union of the supports of
these rows in all the summands $A_a$, and apply the finite case.
\end{proof}

\begin{proposition}\label{prop:norm}
Let $k$ be a field, $I$ and $J$ sets, $G$ a group, $p\colon F(I)\to G$ a surjective homomorphism
and $w\colon J\to F(I)$.
\begin{enumerate}[label=(\roman*)]
\item Let $n\colon J\to\N$ with $n_j>0$ for all $j$ and $\ker p=\nc{w_j^{n_j}:j\in J}$. Let $F$ be
a finite group of the lowest universe and $q\colon G\to F$ a homomorphism with
$\ord q(p(w_j))=n_j$ for all $j$ such that $\ker q$ is Hughes-free embeddable, and let
$\pi\colon G\to Q$ be a homomorphism to a locally indicable group. Suppose that for every finite
nonempty $S\subseteq J$ there are $j\in S$ and a derivation $d\colon F(I)\to k[G]$ along $p$ with
$d(w_j)\ne0$, $\pi$ injective on the support of $d(w_j)$, and $d(w_i)=0$ for $i\in
S\setminus\{j\}$. Then $k[L]$ is left and right coherent for every $L\le G$.
\item Let $\ker p=\nc{w_j:j\in J}$ and let $G$ be locally indicable. Suppose that for every finite
nonempty $S\subseteq J$ there are $j\in S$ and a derivation $d\colon F(I)\to k[G]$ along $p$ with
$d(w_j)\ne0$ and $d(w_i)=0$ for $i\in S\setminus\{j\}$. Then for every normal subgroup $N$ of $G$,
every Hughes-free division representation $\varphi\colon k[N]\to D$ has right flat dimension at
most one.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $M=\fs{k[G]}I$ with basis $(e_i)$ and $\delta\colon M\to k[G]$ the $k[G]$-linear map with
$\delta(e_i)=p(i)-1$. By \cref{lem:fox}, there is a derivation $\partial\colon F(I)\to M$ along $p$
with $\partial(i)=e_i$, $\delta(\partial a)=p(a)-1$ for all $a$, and $\ker\delta$ is the $k[G]$-span of
$\partial(Y)$ for every $Y\subseteq F(I)$ with $\ker p=\nc Y$.
Let $Y$ be the set of relators, $w_j^{n_j}$ in (i) and $w_j$ in (ii). In (i), $\ord p(w_j)$
divides $n_j$ and $n_j=\ord q(p(w_j))$ divides $\ord p(w_j)$; thus $C_j=\langle p(w_j)\rangle$ has
order $n_j$, $C_j\cap\ker q=1$, and
\begin{equation}\label{eq:fox-norm}
\partial(w_j^{n_j})=\sum_{m<n_j}p(w_j)^m\partial w_j=z_j,\qquad z_j=\sum_{c\in C_j}c\,\partial w_j,
\qquad cz_j=z_j\ (c\in C_j).
\end{equation}
In (ii) put $C_j=1$ and $z_j=\partial w_j$. In both cases $\ker\delta$ is generated by the $z_j$.
Finally a derivation $d\colon F(I)\to k[G]$ along $p$ equals $\lambda_d\circ\partial$ for the
$k[G]$-linear $\lambda_d\colon M\to k[G]$ with $\lambda_d(e_i)=d(i)$, as both are derivations along
$p$ equal on generators.

\paragraph{Transfers.} Left coherence means that kernels of finite rows are finitely generated;
three transfers reduce (i) to left coherence of $k[H]$ for $H=\ker q$, which is normal of finite
index. A finite free $k[G]$-module and $k[G]$ itself are finite free over $k[H]$, so the kernel of a
row over $k[G]$ is the kernel of a $k[H]$-linear map between finite free $k[H]$-modules; imposing
its finitely many coordinate equations one at a time, it is finitely generated over $k[H]$ by
coherence, hence over $k[G]$. Coherence passes from $k[G]$ to $k[L]$ for every $L\le G$: for a row
over $k[L]$ every solution over $k[G]$ is a sum of $gy_g$ with $y_g$ solutions over $k[L]$, by
decomposition into left cosets $gL$, so finitely many solutions $y_m$ over $k[L]$ generate over
$k[G]$, and taking parts on $L$ in $x=\sum b_my_m$ shows that they generate over $k[L]$. Finally
$g\mapsto g^{-1}$ gives $\op{k[L]}\cong k[L]$.

\paragraph{Diagonal presentations.} Let $H$ be normal in $G$ with $C_j\cap H=1$ for all $j$, let
$\varphi\colon k[H]\to D$ be Hughes-free (in (i) $H$ is Hughes-free embeddable), and let $V$ be a left $k[H]$-module with $k$-basis
$(v_i)_{i\in\iota}$. For a left $k[G]$-module $W$, $W\otimes_kV$ is a $k[H]$-module by
$h(y\otimes v)=hy\otimes hv$. Fix $s_x$ with $x=Hs_x$ for $x\in H\backslash G$. As $(h,x)\mapsto
hs_x$ is bijective and $hs_x\otimes v=h(s_x\otimes h^{-1}v)$, $k[G]\otimes V$ is free over $k[H]$
with basis $s_x\otimes v_i$ and $M\otimes V$ with basis $s_xe_l\otimes v_i$. The sequence
$M\otimes V\xrightarrow{\delta\otimes1}k[G]\otimes V\xrightarrow{\epsilon}V\to0$,
$\epsilon(y\otimes v)=\varepsilon(y)v$ with $\varepsilon$ the augmentation, is exact by exactness of
$\otimes_kV$. As $C_j$ acts freely on $H\backslash G$ from the right, choose $X_j$ meeting each
orbit once, so that $(x,c)\mapsto xc$ is a bijection $X_j\times C_j\to H\backslash G$. Writing
$g=hs_xc$ and using \eqref{eq:fox-norm}, $gz_j\otimes v=h(s_xz_j\otimes h^{-1}v)$, so
$\ker(\delta\otimes1)=\ker\delta\otimes V$ is generated by the $y_{jxi}=s_xz_j\otimes v_i$, $x\in
X_j$, the images under $\sigma$ of the basis of a free module $B$. Let $\kappa\colon k[G]\otimes V\to\fs D{H\backslash G\times\iota}$ apply $\varphi$ to the
coordinates; it is $\varphi$-semilinear. Put $e(y)=(\kappa((\lambda\otimes1)y))_\lambda$, $\lambda$
ranging over the $k[G]$-linear maps $M\to k[G]$. A finite dependence of the $e(y_{jxi})$ involves a
finite nonempty set $S$ of indices $j$; with $j$ and $d$ from the hypothesis and $\lambda=\lambda_d$,
$\lambda(z_l)=\sum_cc\,d(w_l)=0$ for $l\in S\setminus\{j\}$, so the coefficients of the $j$-family
vanish once the vectors $\kappa((\lambda\otimes1)y_{jxi})$, $x\in X_j$, $i\in\iota$, are independent, which is
shown in the next paragraph, and induction on
$\card S$ finishes. So every $V$ has an independent presentation over $\varphi$; with
$V=k[H]/\mathfrak a$, \cref{lem:independent}(ii) gives left coherence of $k[H]$.

\paragraph{One norm orbit.} Let $\beta=d(w_j)=\lambda(\partial w_j)=\sum_{g\in T}a_gg$, $a_g\ne0$, with
$\pi$ injective on $T$. For $g\in G$ write $s_xg=h_{x,g}s_{xg}$, $h_{x,g}\in H$. Then
$s_xg\otimes av_i=h_{x,g}(s_{xg}\otimes ah_{x,g}^{-1}v_i)$, so
\begin{equation}\label{eq:fox-translate}
\kappa(s_xg\otimes av_i)=\varphi(h_{x,g})\,\theta_{xg}\bigl(\varphi_*[ah_{x,g}^{-1}v_i]\bigr)
=:\tau_{g,a}(x,i),
\end{equation}
where $[v]\in\fs k\iota$ are coordinates and $\theta_y$ places $\fs D\iota$ in the fibre $y$. Let
$T_\beta$ be $D$-linear with $T_\beta(e_{x,i})=\sum_g\tau_{g,a_g}(x,i)$. Then
$\kappa\circ(\rho_\beta\otimes1)=T_\beta\circ\kappa$ for right multiplication
$\rho_\beta$ by $\beta$, so
$\kappa((\lambda\otimes1)y_{jxi})=T_\beta\bigl(\sum_{c\in C_j}\tau_{c,1}(x,i)\bigr)$. The vector
$\tau_{c,1}(x,i)$ lies in the fibre $xc$; these fibres are distinct for distinct $(x,c)$, and in
each fibre the vectors for $i\in\iota$ are a unit times the images of the $k$-independent
coordinates of $h_{x,c}^{-1}v_i$, hence independent over $D$. So the family is independent, hence also
its sums over $c$. It remains that $T_\beta$ is injective. Let $A_g$ be the matrix of $e_{x,i}\mapsto
\tau_{g,a_g}(x,i)$. Its nonzero entries are $\varphi(bh_{x,g})$, $b\in k^\times$, homogeneous units
of degree $h_{x,g}$ with $\pi(h_{x,g})\pi(s_{xg})=\pi(s_x)\pi(g)$; its rows are independent since
$x\mapsto xg$ is injective and $h_{x,g}^{-1}$ acts bijectively on $V$. With labels $\pi(s_x)$, $\pi(s_y)$ and the distinct $\pi(g)$,
\cref{lem:graded-sum} applies, in its form for arbitrary index sets, by \cref{lem:facts}(i) and the power tests of Hughes-free representations on all
subgroups (proof of \cref{prop:direction}).

\paragraph{Proof of (ii).} Take $H=N$ with the given $\varphi$, all $C_j=1$, $X_j=N\backslash G$, every
left $k[N]$-module $V$ and $\pi$ the identity of the locally indicable group $G$. The
argument above gives the independent presentation of every $V$, and \cref{lem:independent}(iii) applies.
\end{proof}

%% file: sections/disks.tex
We begin with the combinatorial model of two-complexes and its paths.

\begin{definition}\label{def:complex}
A \emph{polygonal complex} $Y$ consists of sets $V,E,\Delta$ of vertices, edges and disks, maps
$s,t\colon E\to V$, and for each $d\in\Delta$ a vertex $x_d$ and a path $b_d$ from $x_d$ to $x_d$.
\emph{Paths} are the formal expressions generated by the empty path $1_x$ from $x$ to $x$, each edge
$e$ from $s(e)$ to $t(e)$, the reverse $p^{-1}$ from $y$ to $x$ of $p$ from $x$ to $y$, and the
concatenation $pq$ of $p$ from $x$ to $y$ and $q$ from $y$ to $z$. Recursively, $\pw{1_x}=1$,
$\pw e=e$, $\pw{p^{-1}}=\pw p^{-1}$, $\pw{pq}=\pw p\,\pw q$ in the free group $F(E)$, and
$\edges(1_x)=\emptyset$, $\edges(e)=\{e\}$, $\edges(p^{-1})=\edges(p)$,
$\edges(pq)=\edges(p)\cup\edges(q)$. For $\Sigma\subseteq\Delta$ let
$\Pres\Sigma=F(E)/\nc{\pw{b_d}:d\in\Sigma}$, let $\loops\Sigma x\le\Pres\Sigma$ consist of the images
of $\pw p$ for the paths $p$ from $x$ to $x$, and let $\fg Yx=\loops\Delta x$. A nonempty
$\Sigma\subseteq\Delta$ has a \emph{reducing disk} if there are $d\in\Sigma$ and
$e\in\edges(b_d)\setminus\bigcup_{a\in\Sigma\setminus\{d\}}\edges(b_a)$ such that for every vertex
$y$ and all paths $p$ from $x_d$ to $y$ and $q$ from $y$ to $y$ with $e\notin\edges(q)$, the images
of $\pw{b_d}$ and $\pw p\,\pw q\,\pw p^{-1}$ in $\Pres{\Sigma\setminus\{d\}}$ differ. The complex is
\emph{reducible} if every nonempty $\Sigma\subseteq\Delta$ has a reducing disk, and has \emph{no
proper powers} if for all $d\in\Delta$, paths $p$ from $x_d$ to $x_d$ and $n\ge2$, the image of
$\pw{b_d}$ in $\Pres{\Delta\setminus\{d\}}$ is not the $n$-th power of that of $\pw p$.
\end{definition}

\begin{definition}\label{def:homotopy}
For a polygonal complex $Y$ and $\Sigma\subseteq\Delta$, $\ho\Sigma$ is the least family of
equivalence relations on the sets of paths from $x$ to $y$, for all $x,y\in V$, compatible with
reversal and concatenation and containing $(pq)r\ho\Sigma p(qr)$, $1_xp\ho\Sigma p\ho\Sigma p1_y$,
$p^{-1}p\ho\Sigma1_y$ and $pp^{-1}\ho\Sigma1_x$ for $p$ from $x$ to $y$, and $b_d\ho\Sigma1_{x_d}$ for
$d\in\Sigma$. The classes $\pcl p$ of paths from $x$ to $x$ form a group with $\pcl p\pcl q=\pcl{pq}$.
\end{definition}

\begin{corollary}\label{cor:paths}
Let $Y$ be a polygonal complex, $\Sigma\subseteq\Delta$ and $x,y\in V$. Paths $p,q$ from $x$ to $y$
satisfy $p\ho\Sigma q$ if and only if $\pw p$ and $\pw q$ have the same image in $\Pres\Sigma$, and
there is an isomorphism from $\loops\Sigma x$ onto the group of classes of paths from $x$ to $x$
sending the image of $\pw p$ to $\pcl p$ for every such path $p$.
\end{corollary}

\begin{proof}
The instances defining $\ho\Sigma$ hold in $\Pres\Sigma$. Conversely, with classes $c_z$ of paths from
$x$ to the vertices $z$ they reach, $c_x=\pcl{1_x}$, the map $e\mapsto c_{s(e)}\pcl ec_{t(e)}^{-1}$
(or $1$) telescopes to a homomorphism on $\Pres\Sigma$ taking each loop $p$ at $x$ to $\pcl p$; apply
it to $pq^{-1}$ and restrict it to $\loops\Sigma x$.
\end{proof}

Below, $Y$ is a polygonal complex and $q_\Sigma\colon F(E)\to\Pres\Sigma$ the quotient map.

\begin{lemma}\label{lem:edge-deletion}
Let $\Sigma\subseteq\Delta$.
\begin{enumerate}[label=(\roman*)]
\item For every $x\in V$ there is a homomorphism $\rho\colon\Pres\Sigma\to\Pres\Sigma$ with
$\rho(\Pres\Sigma)\subseteq\loops\Sigma x$ and $\rho(g)=g$ for $g\in\loops\Sigma x$.
\end{enumerate}
Let $e\in E\setminus\bigcup_{a\in\Sigma}\edges(b_a)$, let $A_e\le\Pres\Sigma$ be the image under
$q_\Sigma$ of the subgroup generated by $E\setminus\{e\}$, and $\tau=q_\Sigma(e)$.
\begin{enumerate}[label=(\roman*),resume]
\item $\Pres\Sigma$ is generated by $A_e\cup\{\tau\}$, and for every group $H$, homomorphism
$\varphi\colon A_e\to H$ and $s\in H$ some homomorphism $\psi\colon\Pres\Sigma\to H$ satisfies
$\psi|_{A_e}=\varphi$ and $\psi(\tau)=s$.
\item For all $z,y\in V$ and every path $p$ from $z$ to $y$ with $q_\Sigma(\pw p)\in A_e$ there is a path $r$ from $z$
to $y$ with $e\notin\edges(r)$ and $q_\Sigma(\pw r)=q_\Sigma(\pw p)$.
\item For every $x\in V$ and every path $w$ from $x$ to $x$ with $q_\Sigma(\pw w)$ conjugate to an element of $A_e$
there are a path $p$ from $x$ to some $y$ and a path $r$ from $y$ to $y$ with $e\notin\edges(r)$
and $q_\Sigma(\pw w)=q_\Sigma(\pw p\,\pw r\,\pw p^{-1})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The telescoping map of the proof of \cref{cor:paths}, now with values
$q_\Sigma(\pw{c_{s(i)}}\,i\,\pw{c_{t(i)}}^{-1})$ in $\Pres\Sigma$ for paths $c_z$ from $x$ to the
reachable vertices, $c_x=1_x$, and $1$ on edges $i$ with $s(i)$ unreachable, kills the boundaries
and fixes the loops at $x$. (ii) The words $\pw{b_a}$, $a\in\Sigma$, lie in the free factor of
$F(E)$ on $E\setminus\{e\}$. (iii) Let $I(g,v)=1$ if some path from $z$ to $v$ avoiding $e$ has
image $g$, and $0$ otherwise. For $i\ne e$ one has $I(g,s(i))=I(gq_\Sigma(i),t(i))$. By (ii) the
graph with vertices the cosets $gA_e$ and an edge from $gA_e$ to $g\tau A_e$ for every
$g\in\Pres\Sigma$ is a tree. Normalise $P(A_e)=0$ and prescribe
\[
P(g\tau A_e)-P(gA_e)=I(g\tau,t(e))-I(g,s(e));
\]
the tree property gives a well-defined potential $P$. Following a path from $z$, starting with the
image $1$, the value $I(g,v)-P(gA_e)$ at its image $g$ and endpoint $v$ is preserved, and it is
$I(1,z)-P(A_e)=1$ at the start. As $q_\Sigma(\pw p)\in A_e$, it gives $I(q_\Sigma(\pw p),y)=1$ at
the end of $p$. (iv) The cosets of paths from $x$ span a connected subgraph invariant under
$\loops\Sigma x$; $q_\Sigma(\pw w)$ fixes a coset and hence its nearest point $q_\Sigma(\pw p)A_e$
there, and (iii) applies to $p^{-1}wp$.
\end{proof}

\begin{proof}[Proof of \cref{thm:D}(i)]\proofstep{Finite disk sets.} We show that $\Pres U$ is hereditarily Hughes-free embeddable for
finite $U\subseteq\Delta$, by induction on $\card U$. For the free group $\Pres\emptyset$ use
\cref{thm:A}(iii) on its Cayley tree (\cref{sec:relator}). Otherwise choose a
reducing disk $d_0\in U$ with edge $e$, put $U'=U\setminus\{d_0\}$, $w=q_{U'}(\pw{b_{d_0}})$, so that
$\Pres{U'}/\nc w\cong\Pres U$, and use \cref{lem:edge-deletion} for $U'$. If $w=a^m$ with $m\ge2$,
mapping to $\Pres{\Delta\setminus\{d_0\}}$ and applying the retraction (i) at $x_{d_0}$ contradicts the
absence of proper powers. By (iv) and the reducing condition, $w$ is conjugate to no element of
$A_e$. If $w$ is conjugate into $\langle\tau\rangle$, it is conjugate to $\tau^{\pm1}$, and
$\Pres{U'}/\nc w=\Pres{U'}/\nc\tau\cong A_e$. Otherwise $w$ is admissible in the free product
$A_e*\langle\tau\rangle$ of (ii), whose factors are hereditarily Hughes-free embeddable by induction,
and so is the quotient by the hereditary assertion recorded in the proof of \cref{thm:C}(i) and
(ii).

\paragraph{Finite relations.} Let $p\colon P\to G$ be a surjective homomorphism and suppose that for
every finite $F\subseteq\ker p$ there are a hereditarily Hughes-free embeddable group $H_F$ and
group homomorphisms $q_F\colon P\to H_F$, $r_F\colon H_F\to G$ with $r_Fq_F=p$ and $q_F(F)=1$. Then
$G$ is hereditarily Hughes-free embeddable. For $L\le G$ the restrictions of $p$ to $p^{-1}(L)$, of
$q_F$ to $p^{-1}(L)\to r_F^{-1}(L)$ and of $r_F$ to $r_F^{-1}(L)$ satisfy the same hypotheses, so it
suffices that $G$ is Hughes-free embeddable. Fix an ultrafilter on the finite sets $F$ containing
each $\{F'\colon F'\supseteq F\}$. Local indicability: for finitely generated $T\le P$ with
$p(T)\ne1$, finitely many elements of $T\cap\ker p$ cut out the characters of $T$ vanishing on it, as
$\operatorname{Hom}(T,\Z)$ has finite rank; once $F$ contains them, an epimorphism $q_F(T)\to\Z$
(note $r_Fq_F(T)=p(T)$) composed with $q_F$ factors through $p(T)$. Let $X$ be a crossed product of
$K$ with $G$, written $u_gu_h=c(d_{g,h})u_{gh}$ and $u_gc(a)u_g^{-1}=c(\sigma_g(a))$. Its pullback
along $r_F$ is the crossed product $X_F$ of $K$ with $H_F$ given by $\sigma_{r_F(h)}$ and
$d_{r_F(h),r_F(h')}$, which has a Linnell representation $\psi_F$ by \cref{prop:direction}. Fix
lifts $\tilde g\in P$ of the $g\in G$. Since $\tilde g\tilde h\widetilde{gh}^{-1}\in\ker p$, their
$q_F$-images multiply correctly for almost every $F$, so $c(a)u_g\mapsto(\psi_F(c(a)u_{q_F(\tilde
g)}))_F$ is a ring homomorphism from $X_G$ to the ultraproduct of the division rings $D_{\psi_F}$; let
$D$ be the division closure of its image. Any finite rational expression defining a coefficient
in the closure for $M\le G$ uses only finitely many such equalities and nonzero denominators, so its
components lie almost everywhere in the closure for $r_F^{-1}(M)$. Distinct right $M$-cosets of the
original elements stay distinct after taking these lifts, since $r_Fq_F=p$. So a relation
$\sum_ac_au_{h_a}=0$ in $D$ with coefficients in the closure for $M$ and the $h_a$ in distinct right
$M$-cosets holds almost everywhere, and the Linnell property of the $\psi_F$ makes all coefficients
vanish. With $M=1$ this gives injectivity; so the representation is Linnell, hence Hughes-free by
\cref{prop:direction}.

\paragraph{Loops.} A finite subset of $\ker q_\Delta=\nc{\pw{b_d}:d\in\Delta}$ lies in
$\nc{\pw{b_d}:d\in T}$ for a finite $T$, so $q_\Delta$ factors through $\Pres T$; this gives
$\Pres\Delta$, and $\fg Yx$ is a subgroup.
\end{proof}

\begin{lemma}\label{lem:prefix}
Let $A,B,G$ be groups with $G$ locally indicable, $p\colon A*B\to G$ a surjective homomorphism,
$m\in\N$ and $(a_1,b_1),\dots,(a_m,b_m)\in A\times B$ with $\ker p=\nc{a_1b_1\cdots a_mb_m}$ and
$p(a_i)\ne1\ne p(b_i)$ for all $i$ ($A,B$ viewed in $A*B$). Put
$c_i=a_1b_1\cdots a_ib_i$. Then the $2m$ elements
$p(c_0a_1),p(c_1),p(c_1a_2),p(c_2),\dots,p(c_{m-1}a_m),p(c_m)$ are pairwise distinct.
\end{lemma}

For locally indicable factors, distinct proper prefixes of a cyclically reduced word of length at
least two are distinct in the one-relator product, by a theorem of Howie \cite{Howie82} as
recorded in \cite[Theorem~2.3(2), p.~6]{JZLS}. \Cref{lem:prefix} assumes local indicability only of
the quotient $G$ and nontriviality only of the syllable images.

\begin{proof}
For $m=0$ there is nothing to prove. Let $m>0$ and call the elements $g_1,\dots,g_{2m}$; as
$p(a_i),p(b_i)\ne1$ and $g_{2m}=1$, the word $W=g_1g_2^{-1}\cdots g_{2m-1}g_{2m}^{-1}$ in the free
group $F(G)$ on the set $G$ is cyclically reduced. Let $W_a$ be its left translate by $a\in G$ and
$S$ its set of letters.
\paragraph{Omission.} The letters other than a letter $x$ of $W$ are free modulo $\nc W$; write $W=v^n$,
$v$ no proper power in $\langle x\rangle*F(G\setminus\{x\})$; $v$ is not conjugate into the second
factor, so use the retraction deleting $x$ or the factor injections of \cref{sec:relator}.
\paragraph{Translates.} We show $F(S)\cap\nc{W_a:a\in G}=F(S)\cap\nc W$. For finite $F\subseteq G$ one shows by
strong induction on $F$, simultaneously, that an element of the free group on the letters of $W_a$,
$a\in F$, lying in $\nc{W_b:b\in F}$ lies in $\nc{W_a}$, and that for every set $U$ of letters with
$ax\in U$ if and only if $bx\in U$ ($a,b\in F$) and containing $ax$ for all $a\in F$, for some letter $x$ of $W$, the letters outside $U$ are free modulo the $W_a$, $a\in F$. For $F=\{b\}$ this is the
omission step. Otherwise the $ab^{-1}$, $a\in F$, generate a nontrivial subgroup of $G$, and a nonzero
character of it gives integer heights $h$ on a set of letters in $U$ with $h(ax)=f(a)+h(bx)$, where
$f$ is not constant on $F$. The translates of each height form proper subsets of $F$, to which the
induction applies, and the presentation of $F$ is assembled from them in increasing order of height,
the overlaps consisting of letters of intermediate height, which are free by the second assertion
for the pieces. A witness involves finitely many translates, which gives the displayed equality.
\paragraph{Labels.} In $H=F(G)/\nc{W_a:a\in G}$, with $[x]$ the image of $x$, $A*B$ acts on maps
$\phi\colon G\to H$ by $(a\phi)(g)=\phi(gp(a))$ and $(b\phi)(g)=[g][gp(b)]^{-1}\phi(gp(b))$, and the
action factors through $G$. Put $f(g)=(r\cdot1)(1)$ for any $r$ with $p(r)=g$, where $1$ is the
constant map. Then $f(1)=1$, $f(gp(a))=f(g)$ and $f(gp(b))=f(g)[g][gp(b)]^{-1}$, so the prefix of
$W$ before a positive or negative occurrence of $x$ has image $f(x)$ or $f(x)[x]$.
\paragraph{Signs.} Between consecutive occurrences of $x$ of opposite signs the word has image $1$ and
omits $x$, so it is trivial by the three steps, contradicting reducedness. With equal signs, the
segment from one occurrence to before the next lies in $\nc W$ with exponent sum $\pm1$ in $x$,
while exponent sums in $x$ on $\nc W$ are multiples of that of $W$, of absolute value at least $2$.
\end{proof}

For a field $k$, a \emph{derivation} $d\colon F(E)\to k[\Pres U]$ satisfies
$d(ab)=d(a)+q_U(a)\,d(b)$; then $d(gag^{-1})=q_U(g)\,d(a)$ whenever $q_U(a)=1$, and likewise
over any homomorphism.

\begin{lemma}\label{lem:disk-derivative}
Let $Y$ be reducible without proper powers, $k$ a field, $U\subseteq\Delta$ finite and
$\Sigma\subseteq U$ finite and nonempty. There are $j\in\Sigma$ and a derivation
$d\colon F(E)\to k[\Pres U]$ with $d(\pw{b_j})\ne0$ and $d(\pw{b_i})=0$ for
$i\in\Sigma\setminus\{j\}$.
\end{lemma}

\begin{proof}
Induct on $\card U$, with $d_0,e,U',w,A_e,\tau$ and the properties of $w$ from the proof of
\cref{thm:D}(i). Let $q\colon\Pres{U'}\to\Pres U$ be
the surjection with kernel $\nc w$.

\paragraph{The attached boundary.} We find $D\colon\Pres{U'}\to k[\Pres U]$ with
$D(ab)=D(a)+q(a)D(b)$, $D(A_e)=0$ and $D(w)\ne0$, and show that $q$ is injective on $A_e$; $D$
exists for any prescribed $D(\tau)$ by \cref{lem:edge-deletion}(ii) for the affine action
$y\mapsto D(g)+q(g)y$. If $w$ is conjugate to $\tau^{\pm1}$, the retraction onto $A_e$ killing $\tau$
kills $\nc w$, and $D(\tau)=1$ gives $D(\tau^{-1})=-q(\tau)^{-1}$, so $D(w)\ne0$. Otherwise $w$ is admissible
in $A_e*\langle\tau\rangle$, whose factors and $\Pres U$ are locally indicable by the first step of
that proof; so $q$ is injective on the factors (\cref{sec:relator}), and $w$ is conjugate to
$a_1b_1\cdots a_mb_m$ with $m\ge1$, $a_i\in A_e$, $b_i\in\langle\tau\rangle$ and $q(a_i)\ne1\ne
q(b_i)$. With $D(\tau)=1-q(\tau)$ we get $D(b)=1-q(b)$ on $\langle\tau\rangle$ and, for
$c_i=a_1b_1\cdots a_ib_i$,
\begin{equation}\label{eq:disks-prefix}
D(a_1b_1\cdots a_mb_m)=\sum_{i=1}^m\bigl(q(c_{i-1}a_i)-q(c_i)\bigr).
\end{equation}
These $2m$ elements are distinct by \cref{lem:prefix}, so the coefficient of $q(a_1)$ is $1$ in
every characteristic, and $D(w)$ is this value times a unit. The same alternating expansion and the
noncancellation of suffixes are used by Jaikin-Zapirain and Linton \cite[Theorem~5.3 and
Claim~5.5, pp.~23--24]{JZL}.

\paragraph{Selected disk.} If $d_0\in\Sigma$, take $d=D\circ q_{U'}$ and $j=d_0$; it vanishes on the
other $\pw{b_i}$ since $q_{U'}(\pw{b_i})=1$.

\paragraph{Unselected disk.} If $d_0\notin\Sigma$, induction gives $j$ and
$d'\colon F(E)\to k[\Pres{U'}]$. The words $\pw{b_i}$, $i\in\Sigma$, lie in the subgroup $F'$
generated by $E\setminus\{e\}$, and $q_{U'}(F')=A_e$. Pick $g$ in the support of $d'(\pw{b_j})$, take
coefficients on the coset $A_eg$ with $g$ removed on the right, and map $k[A_e]\to k[\Pres U]$ by
$q$. This additive map $f$ satisfies $f(ay)=q(a)f(y)$ for $a\in A_e$ and
$f(d'(\pw{b_j}))\ne0$. The derivation $d$ with $d(i)=f(d'(i))$ on letters equals $f\circ d'$ on
$F'$, so $d(\pw{b_j})\ne0$ and $d(\pw{b_i})=0$ for $i\ne j$.
\end{proof}

For example, let $k$ be a field, $G=\Z^2$, written multiplicatively, with basis $e_0,e_1$, and
$q\colon F(\{a,b\})\to G$ the homomorphism with $q(a)=e_0$, $q(b)=e_1$. There is a derivation
$d\colon F(\{a,b\})\to k[G]$ along $q$ with $d(a)=0$ and $d(b)=1-q(b)$, every such $d$ satisfies
$d(aba^{-1}b^{-1})=q(a)-q(a)q(b)+q(b)-1$ (compare \eqref{eq:disks-prefix} with $m=2$), and the
elements $1,q(a),q(b),q(a)q(b)$ are pairwise distinct.

\begin{proof}[Proof of \cref{thm:D}(ii)]
Let $j\colon H\to\Pres\Delta$ be injective, e.g.\ $H\le\fg Yx$. By the first
step of the proof of \cref{thm:D}(i) and by \cref{lem:disk-derivative} with $U=\Delta$,
\cref{prop:norm} applies with trivial finite quotient, all exponents $1$ and the identity of
$\Pres\Delta$: the group algebras of all subgroups of $\Pres\Delta$ are left and right coherent, and
a Hughes-free $\eta\colon k[\Pres\Delta]\to D_\eta$ has right flat dimension at most one. The
corestriction $\varphi$ of $\eta\circ k[j]$ to the division closure of its image is Linnell, as $\eta$ is
(\cref{prop:direction}) and $j$ maps distinct right $L$-cosets to distinct right $j(L)$-cosets. Exact
sequences of free $k[H]$-modules stay exact after extension along $k[j]$, by coset components
for $j(H)$; with the flat bound for $\eta$, and since span membership over a
division subring is reflected after extending scalars, $\varphi$ has right flat dimension at most
one. A Linnell $\psi\colon k[H]\to D$ and $\varphi$ are Hughes-free (\cref{prop:direction}; $H$
is locally indicable), so $\theta\psi=\varphi$ for an isomorphism $\theta$ (\cref{lem:facts}(ii)),
which transports the flat bound, and \cref{cor:exactness} gives the exactness form.
\end{proof}

Scalar extension along a Linnell homomorphism need not preserve injectivity. Let $Y$ have one vertex
$x$, two edges $a,b$ and no disks, $G=\fg Yx$, $\beta\colon F(\{a,b\})\to G$ the map
$w\mapsto q_\Delta(w)$, $k$ a field and $\delta\colon\fs{k[G]}{\{a,b\}}\to k[G]$ the
$k[G]$-linear map with $\delta(e_a)=\beta(a)-1$ and $\delta(e_b)=\beta(b)-1$. Then $\beta$ is
bijective, $\delta$ is injective, $k[G]$ has a Linnell homomorphism to a division ring with right
flat dimension at most one, and every Linnell homomorphism $\varphi\colon k[G]\to D$ has right flat
dimension at most one while $\scx\varphi\delta$ is not injective.

\begin{proof}[Proof of \cref{thm:D}(iii)]\proofstep{Full presentations.} With $P,P'$ the groups $\Pres\Delta$ of $Y$ and $Z$, let $u\in P*P'$
be admissible, $n>0$, $G'=(P*P')/\nc{u^n}$, again with quotient map $q_n$, and $f'$ a homomorphism from $G'$ to a finite group with $\ord f'(q_n(u))=n$. As $P,P'$ are hereditarily
Hughes-free embeddable (proof of \cref{thm:D}(i)), by \cref{sec:relator} they inject into
$G'_1=(P*P')/\nc u$, which is locally indicable and hereditarily Hughes-free embeddable, and $\nc u$
is freely generated by conjugates of $u$; let $\pi\colon G'\to G'_1$ be the quotient map. The
conjugate basis identifies $\ker\pi$ with the free product of the cyclic groups of order $n$
generated by the images of the basis elements, indexed by $G'_1$: assigning to these generators
elements of order dividing $n$ in any group defines a homomorphism on $\ker\pi$. On each of these
cyclic groups $f'$ is injective by the exact order, so the coset labels of the proof of
\cref{thm:C}(iii) embed $\ker f'\cap\ker\pi$ in a free group, and $\ker f'$ is
hereditarily Hughes-free embeddable by \cref{lem:extension}, as $\pi(\ker f')\le G'_1$. Let $u$ be conjugate to $a_1b_1\cdots a_mb_m$, $m\ge1$, with nontrivial syllables
$a_i\in P$, $b_i\in P'$. The derivation $D\colon P*P'\to k[G']$ with $D(P)=0$ and $D(b)=1-q_n(b)$
on $P'$ satisfies \eqref{eq:disks-prefix} with $q_n$ for $q$; by \cref{lem:prefix} for $G'_1$ the
$\pi$-images of the prefixes are distinct, so the value is nonzero with $\pi$ injective on its
support. Present $G'$ on both edge sets by all boundaries, with exponent $1$, and a lift $v$ of
$a_1b_1\cdots a_mb_m$, with exponent $n$. A finite selection containing $v$ is handled by
$D$, which kills the boundaries; otherwise apply \cref{lem:disk-derivative} with $U=\Delta$ in whichever of $Y$, $Z$ has a selected boundary, map coefficients to $k[G']$ by the factor map, on which $\pi$ is injective, and extend by
zero on the other alphabet. So \cref{prop:norm}, for $f'$ and $\pi$, makes the group algebra of every
subgroup of $G'$ left and right coherent.

\paragraph{Loop groups.} Inclusions and retractions (\cref{lem:edge-deletion}(i)) give
$\iota\colon A*B\to P*P'$ and $\rho$ with $\rho\iota=1$. So $u=\iota(w)$ is admissible, by applying
$\rho$, and $\iota,\rho$ induce $\alpha\colon\Gn n\to G'$ and $\beta$ with $\beta\alpha=1$ and
$\beta(q_n(u))=q_n(w)$. Take $f'=f\circ\beta$; every $H\le\Gn n$ is isomorphic to $\alpha(H)$.
\end{proof}

Under the hypotheses of \cref{thm:D}(iii) on $Y$, $Z$, $x$ and $y$, for $n=1$ the trivial group is a witness, so $k[H]$ is left and right coherent for every admissible $w\in\fg Yx*\fg Zy$, every $H\le(\fg Yx*\fg Zy)/\nc w$ and every field $k$.

%% file: sections/one.tex
This section proves \cref{thm:B}. Both assertions are reduced to one-relator products; for coherence in the main case
\cref{prop:norm} is applied to one relation with exponent $n$, over a finite quotient in which the
root has order exactly $n$.

\begin{lemma}\label{lem:witness}
Let $I$ be a set, $w\in F(I)$ with $w\ne1$ and $n\in\N$ with $n>0$. There are a finite group $F$ in
the lowest universe and a surjective homomorphism $q\colon F(I)/\nc{w^n}\to F$ such that the image
of $w$ under $q$ has order $n$.
\end{lemma}

Stebe proves that for a free group $F$, an element $g\ne1$ of $F$ and an integer $u$ there is a
homomorphism of $F$ onto a finite group in which $g$ has order $u$, onto a $q$-group when $u$ is a
power of a prime $q$, with a proof he credits to Passman \cite[Lemma~1, pp.~119--120]{Stebe}. The
proof below uses integral matrices.

\begin{proof}
Choose $f\colon I\to\N$ injective on the finitely many letters of $w$; the image $w'$ of $w$ in
$F(\N)$ is not $1$. For $a,b,c\in\Z$ let
$S(a,b,c)=\left(\begin{smallmatrix}1+ac&a-b-acb\\ c&1-cb\end{smallmatrix}\right)$, with inverse
$S(b,a,-c)$, and let $C(a)$ consist of the $v\in\mathrm{GL}_2(\Z)$ with first column $(x,y)$ and
$\card{x-ay}<\card y$. If $\card c\ge3$, $S(a,b,c)$ maps the complement of $C(b)$ into $C(a)$ (with
$t=x-by$ one has $t\ne0$, and the new first column $(x',y')$ has $x'-ay'=t$ and
$\card{y'}>\card t$), and cones with centres at distance at least $2$ are disjoint, so by the
ping-pong lemma $j\mapsto g_j=S(4nj,2n(2j+1),3n)$
defines an injective homomorphism $F(\N)\to\mathrm{GL}_2(\Z)$, and the image $A$ of $w'$ is not $1$.
Every $g_j$, hence $A$, is congruent to $1$ modulo $n$. Let $d>0$ be the greatest common divisor of
the entries of $C=A-1$. Then $n\mid d$, so $C^2\equiv0$ and $(1+C)^j\equiv1+jC\pmod{nd}$, and
$jC\equiv0\pmod{nd}$ exactly when $nd\mid jd$, that is, when $n\mid j$. So $F(I)\to
\mathrm{GL}_2(\Z/nd\Z)$ sends $w$ to an element of order $n$ and kills $w^n$; let $q$ be the induced
map onto its image.
\end{proof}

The image $\bar w$ of $w$ in $F(I)/\nc{w^n}$ then has order exactly $n$: its order divides $n$ and is
divisible by that of $q(\bar w)$. In particular $F(I)/\nc{w^n}$ is not torsion-free when $w\ne1$ and
$n\ge2$.

\begin{proof}[Proof of \cref{thm:B}]
Let $G=F(I)/\nc r$; any $w$ with $\nc w=\nc r$ may replace $r$.

\paragraph{Hereditary embeddability.} Let $G$ be torsion-free and choose such $w$ of least length.
If $w=1$, then $G\cong F(I)$, and a subgroup acts on the Cayley tree of $F(I)$ with trivial stabilisers and is a
Lewin group by \cref{thm:E}. Otherwise let $a$ be the underlying generator of the first letter of
$w$, let $\omega$ kill $a$ and
fix the other letters, and write $F(I)=\langle a\rangle*F(I\setminus\{a\})$. (1) If $w$ is conjugate
to $a^m$, then $m\ne0$, and $\bar a$ has finite order in the torsion-free group $G$, so $\nc w=\nc a$;
$\omega$ induces a section of $F(I)\to G$, and every subgroup is a Lewin group as before. (2) If $w$
is conjugate to $y=\omega(y)$, then $\nc{\omega(w)}=\nc w$ and $\omega(w)$, lacking the generator $a$, is shorter,
contradicting minimality. (3) If $w=y^m$ with $m\ge2$, then $\bar y$ has finite order, so
$\nc y=\nc w$, and $y$ is shorter than $w$ (cyclically reduce $y$), a contradiction. If (1) does not occur, (2) and (3) show that $w$ is admissible in
$\langle a\rangle*F(I\setminus\{a\})$, a coproduct of two free groups, which are hereditarily Hughes-free embeddable by
\cref{thm:A}(iii) and \cref{thm:E} on their Cayley trees, and the hereditary assertion for $\Gn1$
recorded in the proof of \cref{thm:C}(i) and (ii) applies.

\paragraph{Reductions for coherence.} By the coherence transfers in the proof of \cref{prop:norm} to
subgroups and along inversion it suffices that $k[G]$ is left coherent. Every finite row over $k[G]$
is supported on a finitely generated subgroup $L$, and its kernel over $k[G]$ is generated by its
kernel over $k[L]$, by decomposition into left cosets $gL$; so it suffices that $k[L]$ is left
coherent for finitely generated $L\le G$. Killing all letters outside a finite $I_0\subseteq I$ containing those of $r$ and of lifts of generators of $L$ is a retraction, so
$F(I_0)/\nc r$ embeds in $G$ with image containing $L$, and $I$ may be taken finite. If $r=1$, $G$
is free (see the next paragraph with $H=G$); otherwise $r=w^n$ with $n>0$ and $w$ not a proper
power. Let $t$ be the underlying generator of the first letter of a shortest conjugate of $w$; as in (2), $w$ is conjugate to no
element of $B=F(I\setminus\{t\})$, so either $w$ is conjugate to a power of $t$ or, by cyclic
reduction in $\langle t\rangle*B$, to $x_1y_1\cdots x_my_m$ with $x_i\in\langle t\rangle$,
$y_i\in B$ nonidentity and $m\ge1$ least; replace $w$ by this conjugate.

\paragraph{Powers of a letter.} Let $\nc r=\nc{t^n}$, $n>0$, and let $q\colon G\to Q$ be as in
\cref{lem:witness}. Choose $b\colon Q\to G$ with $b(x\,q(\bar t))=b(x)\bar t$ and label a step from
$x$ to $x\,q(\bar i)$ by the free letter $(i,x)$, or by $1$ if $i=t$. A reversal contributes the
inverse label, and every translate of the relation $t^n$ reads the empty word, so reading from $1$
defines a homomorphism from $\ker q$ to $F(I\times Q)$; it is injective, since substituting
$b(x)\,\bar i\,b(x\,q(\bar i))^{-1}$ for $(i,x)$ telescopes to conjugation by $b(1)$. So $\ker q$ is
free of finite index. If $H\le G$ is free of finite index, $k[G]$ is left coherent. Let
$f\colon M\to J$ be a $k[G]$-linear surjection from a finitely generated free module onto a left
ideal $J$, $s\colon J\to M$ a $k$-linear section of $f$ and $p\colon k[G]\to J$ a $k$-linear
projection. Choose $T(g)\in M$ with $f(T(g))=p(g)$ on one representative $g$ of every orbit of $H$
on $G$, and extend along the Cayley trees of these free orbits by
$T(hg)=hT(g)+s(p(hg)-h\,p(g))$ and its inverse, for free generators $h$ of $H$; extended
$k$-linearly, $T$ satisfies $fT=p$ and $T(hx)=hT(x)+s(p(hx)-h\,p(x))$ for all $x\in k[G]$. On $J$ the
correction term vanishes, as $p|_J=1$ and $J$ is $H$-invariant, so $\sigma=T|_J$ is an $H$-equivariant
section of $f$, and $1-\sigma f$ is a $k[H]$-linear projection of $M$, a finitely generated
$k[H]$-module, onto $\ker f$, which is therefore finitely generated.

\paragraph{Alternating relators.} Put $c_i=x_1y_1\cdots x_iy_i$ and
$\pi\colon F(I)/\nc{w^n}\to\Gn1=F(I)/\nc w$. For every $m\ge1$ the word $w$ is cyclically reduced in
$\langle t\rangle*B$ with nontrivial syllables and not a proper power, so it is admissible there,
and both factors are free, hence hereditarily Hughes-free embeddable as above. By the proof of
\cref{thm:C}(i) and (ii), the factors inject into $\Gn1$, which is locally indicable and
hereditarily Hughes-free embeddable, and $w$ has a conjugate basis. The $2m$ elements
$c_{i-1}x_i$, $c_i$ have distinct images in $\Gn1$ by \cref{lem:prefix}. With $q$ from
\cref{lem:witness}, the kernel argument in the proof of \cref{thm:D}(iii) makes $\ker q$
hereditarily Hughes-free embeddable. The derivation $D$ into $k[F(I)/\nc{w^n}]$ vanishing on $t$ and
sending each other letter $i$ to $1-\bar i$ gives
$D(w)=\sum_{i=1}^m(\overline{c_{i-1}x_i}-\overline{c_i})$, with distinct images under $\pi$ in the
locally indicable $\Gn1$. \Cref{prop:norm}(i) for the single relation $w^n$, with $q$ and $\pi$,
makes $k[F(I)/\nc{w^n}]$ left coherent.
\end{proof}

Let $H$ be a subgroup of a torsion-free $F(I)/\nc r$, or of $\fg Yx$ as in \cref{thm:D}(i). Then $H$
is Hughes-free embeddable, so by \cref{prop:direction} and \cref{lem:facts}(ii) every crossed product
of a division ring $K$ with $H$ has a Linnell representation, unique up to a unique isomorphism over the crossed product; for $K[H]$ this is an injective
homomorphism into a division ring generated by its image, in which elements of distinct right cosets
of any $L\le H$ are left independent over the division closure of the image of $K[L]$.

\begin{corollary}\label{cor:free-vertices}
Let $a,b\in F(I)\setminus\{1\}$ and $w\in F(I)$, where either $a\in\langle J\rangle$,
$b\in\langle I\setminus J\rangle$ and $w=ab^{-1}$ for some $J\subseteq I$, or
$a,b\in\langle I\setminus\{t\}\rangle$ and $w=atb^{-1}t^{-1}$ for some $t\in I$, $\langle J\rangle$
denoting the subgroup generated by the letters in $J$. Let $n\in\N$ with $n>0$ and
$H\le F(I)/\nc{w^n}$. Then $k[H]$ is left and right coherent for every field $k$, $H$ is hereditarily
Hughes-free embeddable if and only if it is torsion-free, and if $n=1$, $H$ is a Lewin group.
\end{corollary}

\begin{proof}
Coherence of $k[H]$ is \cref{thm:B}. The group $F(I)$ is the coproduct of the free groups
$\langle J\rangle$ and $\langle I\setminus J\rangle$, respectively $\langle t\rangle$ and
$\langle I\setminus\{t\}\rangle$, which are hereditarily Hughes-free embeddable as in the proof of
\cref{thm:B}. In it $w$ is cyclically reduced with the nontrivial syllables $a,b^{-1}$, respectively
$a,t,b^{-1},t^{-1}$, so it is conjugate into neither factor. It is not a proper power: if $w=y^l$ with $l\ge2$, a cyclically
reduced conjugate of $w$ is $z^l$ with $z$ cyclically reduced and conjugate into neither factor,
so its syllables repeat with a period $\ge2$ and there are at least $4$ of them; this excludes the
first word, and in the second it forces period two, while the two syllables in $\langle t\rangle$
are $t$ and $t^{-1}$. So $w$ is admissible,
and \cref{thm:C}(iii) gives the equivalence. For $n=1$, $F(I)/\nc w$ is the amalgamated product of
$\langle J\rangle$ and $\langle I\setminus J\rangle$ over $a=b$, respectively the HNN extension of
$\langle I\setminus\{t\}\rangle$ with $tbt^{-1}=a$; the factors inject, so on its Bass--Serre tree
the vertex stabilisers are conjugates of free groups and the edge stabilisers are cyclic, and
\cref{cor:free-stabilisers} shows that $H$ is a Lewin group.
\end{proof}

%% file: sections/appendix-deletion.tex
We use the notation and conventions of \cref{sec:relator}.

\begin{proof}[Proof of \cref{lem:staggered}]
We induct on $n$, for all groups at once. For $n=0$ the empty set detects characters, so $P$ has no
nonzero homomorphism to $\Z$ and, being finitely generated and locally indicable, is trivial. Assume the
lemma for $n$ and let data up to $n+1$ be given. If $R_n=\emptyset$, the data up to $n$ give both
assertions, the second because $D_{n+1}\subseteq D_n$. Otherwise fix $w\in R_n$ with its edge $\{x,y\}$;
$w\ne1$, as $1=1^2$. Write $C_v=P^{xy}_v$.

\emph{Retractions.} The components of $T_{xy}$ and the translates of $\{x,y\}$ form a tree on which $P$
acts with trivial edge stabilisers; trivialising along its paths the cocycle $s_{gc}^{-1}gs_c$ of chosen
transporters $s_c$ of components $c$, one obtains for every $v$ a retraction $\rho_v\colon P\to C_v$ that
kills $C_{v'}$ whenever the component of $v'$ is not a translate of that of $v$. So $C_v$ is finitely
generated. A retraction sends a conjugating element to a conjugating element, so each $R_i\cap C_v$ is
empty or one conjugacy class of $C_v$, and the data restrict to $C_v$. Call $v$ \emph{detected} if
$R_{<n}\cap C_v$ detects characters of $C_v$; as the $R_i$ are closed under conjugation, the induction
hypothesis then gives
\begin{equation}\label{eq:relator-detected}
C_v\le U\text{ for every subgroup }U\supseteq R_{<n+1},\qquad
g=1\text{ whenever }v\text{ is joined to }gv\text{ in }D_n\cap T_{xy}.
\end{equation}

\emph{Detection.} We claim that $x$ or $y$ is detected, and that every $v$ is detected if some $ax$ is
joined to $y$ in $T_{xy}$. Note that a homomorphism $P\to\Z$ vanishing on $R_{<n+1}$ is zero, and one
vanishing on $R_{<n}$ but not on $R_{<n+1}$ is nonzero at $w$. Given two homomorphisms $\alpha,\beta\colon
P\to\Z$ vanishing on $R_{<n}$ with $\alpha\ne0$, the combination $\beta(w)\alpha-\alpha(w)\beta$ vanishes on
$R_{<n+1}$, hence is zero, and $\alpha(w)\ne0$; so $\beta$ vanishes wherever $\alpha$ does. If $v$ is not
detected, there is $\beta_v\colon C_v\to\Z$ vanishing on $R_{<n}\cap C_v$ and nonzero at some $b\in C_v$, and
$\beta_v\circ\rho_v$ vanishes on $R_{<n}$, since every element of $R_{<n}$ lies in a component stabiliser,
which $\rho_v$ kills or maps into $R_{<n}\cap C_v$ by a conjugation. If neither $x$ nor $y$ is detected and
no $ax$ is joined to $y$ in $T_{xy}$, then $\alpha=\beta_x\circ\rho_x$ kills $C_y$ while
$\beta=\beta_y\circ\rho_y$ is nonzero at $b\in C_y$, a contradiction. If some $ax$ is joined to $y$ in
$T_{xy}$, the signed number of crossings of translates of $(x,y)$ along a walk from $x$ to $gx$, well defined
without inversions, is a homomorphism $\alpha\colon P\to\Z$, nonzero at $a$, that kills every component
stabiliser and hence $R_{<n}$; if some $v$ were not detected, $\beta=\beta_v\circ\rho_v$ would be nonzero at
$b\in C_v\subseteq\ker\alpha$, a contradiction.

\emph{Exit.} Let $x$ be detected; the case of $y$ is the same with $w^{-1}$ and the path from $y$ to
$w^{-1}y$. Follow the path from $x$ to $wx$ in $D_n$ without the edge $\{x,y\}$. By
\eqref{eq:relator-detected}, $wx$ is not in the component $M$ of $x$ in $D_n\cap T_{xy}$, so the path has a
first edge $(b,c)$ with $b\in M$ and $c\notin M$. It lies in $D_n$ but not in $T_{xy}$, so it is $g(x,y)$
or $g(y,x)$ for some $g$. In the first case $gx=b\in M$ gives $g=1$ by \eqref{eq:relator-detected}, and
the edge would be $\{x,y\}$. So $x$ is joined to $ay$ in $D_n\cap T_{xy}$, $a=g$, and by the detection
claim every $v$ is detected.

\emph{Generation.} Let $\Delta\subseteq T$ be invariant, let $U'\le P$ contain every $h$ with $x$ joined to
$hx$ in $\Delta\cap T_{xy}$, and let $a\in U'$ with $x$ joined to $ay$ in $\Delta\cap T_{xy}$. Then every $h$
with $x$ joined to $hx$ in $\Delta$ lies in $U'$: along a path from $x$ to $hx$ in $\Delta$, each vertex lies
in the component of $kx$ in $\Delta\cap T_{xy}$ for some $k\in U'$: the component of $y$ is that of
$a^{-1}x$, and if the path crosses a translate $k'\{x,y\}$ from the component of $kx$, then $k'x$ or
$k'a^{-1}x$ lies in that component, so $k'\in U'$, and the path arrives in the component of $k'x$ or of
$k'a^{-1}x$. Apply this to $\Delta=D_n$ and $U'=\langle a\rangle$, using
\eqref{eq:relator-detected} at $x$: $w\in\langle a\rangle$, and as $w\ne1$ is not a proper power,
$w=a^{\pm1}$. Apply it to $\Delta=T$ and a subgroup $U\supseteq R_{<n+1}$, which contains $C_x$ by
\eqref{eq:relator-detected} and $a=w^{\pm1}$: every $h\in P$ lies in $U$, as $T$ is connected.

\emph{Returns in $D_{n+1}$.} If $D_{n+1}$ contains no translate of $\{x,y\}$, then
$D_{n+1}\subseteq D_n\cap T_{xy}$ and \eqref{eq:relator-detected} gives the last assertion. Otherwise, by
invariance, $D_{n+1}$ contains all translates. If some $a'$ had $x$ joined to $a'y$ in
$D_{n+1}\cap T_{xy}$, the generation argument for $\Delta=D_n$ would give $w=a'^{\pm1}$, and $x$ would be
joined to $a'x$ in $D_{n+1}$, through $a'y$ and the edge $a'\{y,x\}$, hence also to $wx$, which is
excluded. So, by \eqref{eq:relator-detected}, a component of $D_{n+1}\cap T_{xy}$ contains at most one
vertex of the orbits $Px\cup Py$, and as only $1$ fixes $x$ or $y$, again by \eqref{eq:relator-detected}, it meets at most one translate of
$\{x,y\}$. A path in $D_{n+1}$ from $v$ to $hv$ therefore crosses at most one translate; if it crosses
$g\{x,y\}$, then $h$ carries the component of $gx$ to that of $gy$ or conversely, so a translate of $x$
and a translate of $y$ lie in one component of $D_{n+1}\cap T_{xy}$, which was excluded. So the path lies in $D_n\cap T_{xy}$ and
$h=1$.
\end{proof}

\begin{proof}[Proof of \cref{prop:deletion}]
\emph{The finite character test.} Let $\pi\colon P\to G$ be surjective with kernel $\nc w$,
$Q$ a property of elements of $P$ and $S\subseteq P$ finite and nonempty. Then $G$ is locally
indicable and every $g\in\ker\pi$ with $Q(g)$ is $1$ if and only if, for every finitely generated
$H\le P$, finite $A\subseteq P$ with $awa^{-1}\in H$ for $a\in A$, and $d\colon P\to\N$ such that
$d(as)=d(bt)$ if and only if $as(bt)^{-1}\in H$ ($a,b\in A$, $s,t\in S$) and for distinct $a,b\in A$
either $d(as)<d(bs)$ for all $s\in S$ or $d(bs)<d(as)$ for all $s\in S$, if the $awa^{-1}$ detect
characters of $H$, then $H\le\ker\pi$ and every $g\in H$ with $Q(g)$ is $1$. Necessity: an
epimorphism of the finitely generated group $\pi(H)$ onto $\Z$ would give a nonzero homomorphism
$H\to\Z$ vanishing on the $awa^{-1}$, so $\pi(H)=1$, and the assertion on $Q$ is the hypothesis. For sufficiency we use the following construction, for finitely
generated $T_0\le P$ and finite $A\subseteq P$. Put $Y=(AS)(AS)^{-1}$. Among the submonoids $C$ of $P$
with $T_0$ in their group of units $C^\times$ that contain $y$ or $y^{-1}$ for each $y\in Y$, choose one
with $\card{Y\cap C^\times}$ least, and put $H=\langle T_0,Y\cap C^\times\rangle$. As a product of elements
of $C$ is a unit only if both factors are, $(C\setminus C^\times)\cup H$ is again such a submonoid, with unit
group $H$, so we may assume $C^\times=H$. A nonzero homomorphism $\chi\colon H\to\Z$ vanishing on $T_0$ is
nonzero at some $y\in Y\cap C^\times$, and replacing $C$ by $(C\setminus C^\times)\cup\{h\in H:\chi(h)\ge0\}$
preserves the sign decisions and decreases the number of units in $Y$; so every homomorphism $H\to\Z$
vanishing on $T_0$ is zero. Order $AS$ by $as\preceq bt$ when $bt(as)^{-1}\in C$, and let $d(z)$ count
the $z'\in AS$ with $z(z')^{-1}\in C$; its ties are exactly the required $H$-coset equalities, the
comparison of $as$ and $bs$ does not depend on $s$, and keeping one $a$ in each tied class gives a set
$B\subseteq A$ for which $d$ is as in the test, with every $awa^{-1}$, $a\in A$, conjugate in $H$ to some
$bwb^{-1}$, $b\in B$.

The group $G$ is locally indicable once the following holds: for every finitely generated
$T_0\not\le\ker\pi$ and finite $A$ with $awa^{-1}\in T_0$ for $a\in A$, there is an epimorphism
$T_0\to\Z$ killing the $awa^{-1}$. Indeed, let $L\le G$ be nontrivial and finitely generated and
$T_1\le P$ finitely generated with $\pi(T_1)=L$. The group of homomorphisms $T_1\to\Z$ has finite rank,
and the relations of $G$ are products of conjugates of $w$, so there is a finite set $F$ of conjugates
$awa^{-1}$ such that every homomorphism $T_1\to\Z$ vanishing on $T_1\cap\langle F\rangle$ vanishes on
$T_1\cap\ker\pi$. An epimorphism of $T_0=\langle T_1,F\rangle$ onto $\Z$ killing $F$ is nonzero on $T_1$
and induces a nonzero homomorphism $L\to\Z$, whose image is infinite cyclic. Apply the
construction: if the $bwb^{-1}$, $b\in B$, detected characters of $H$, the test would give
$T_0\le H\le\ker\pi$. So some nonzero $\chi\colon H\to\Z$ kills them, hence all $awa^{-1}$, $a\in A$; its
restriction to $T_0$ is nonzero, and dividing by the index of its image gives the epimorphism. For $Q$,
write $g\in\ker\pi$ with $Q(g)$ as a product of conjugates $awa^{-1}$, $a\in A$, and apply the construction
to $T_0=\langle awa^{-1}:a\in A\rangle$: the $bwb^{-1}$, $b\in B$, detect characters of $H$, since a
homomorphism $H\to\Z$ killing them kills $T_0$, so the test gives $g=1$.

\emph{The staggered filtration.} The map $g\mapsto\{gx,gy\}$ is injective, since only $1$ fixes $x$ and
$y$ and there are no inversions; call $g$ the label of $\{gx,gy\}$. The labels of the edges of $p$ that lie in
the orbit of $\{x,y\}$ form a finite set $S$, nonempty as $\{x,y\}$ is an edge of $p$, and the translates $w^kp$ form a path, the axis of $w$. Apply the test with
$Q(g)$ meaning that $gv$ is joined to $v$ in $T_{xy}$ for some $v$. Given $H,A,d$, extend $d|_{AS}$
constantly on the corresponding left $H$-orbits to $f\colon P\to\N$, assigning arbitrary values to the
remaining orbits; so $f(hz)=f(z)$ for $h\in H$, $z\in AS$. For $a\in A$ let $l(a)$ and $u(a)$ be the least
and greatest values of $d$ on $aS$; by the strict comparison, $l(a)=l(b)$ forces $a=b$, and $l(a)<l(b)$
forces $u(a)<u(b)$. Take $n>\max_{a\in A}l(a)$, with $n=0$ if $A=\emptyset$. Let $D_i$ keep the edges
outside the orbit of $\{x,y\}$ and the edges whose label $g$ has $f(g)\ge i$, and let $R_i$ be the
$H$-conjugacy class of $awa^{-1}$ for the $a\in A$ with $l(a)=i$, and $R_i=\emptyset$ when no $l(a)$ equals
$i$. The $D_i$ are decreasing and $H$-invariant.

For $l(a)=i$ the axis of $awa^{-1}$ is the translate by $a$ of the axis of $w$; the labels of its edges
are the elements of $aS$ multiplied on the left by powers of $awa^{-1}\in H$, so their values lie in
$[l(a),u(a)]$ and the axis lies in $D_i$. Choose the edge of $ap$ whose label has value $u(a)$, oriented
as $(x_a,y_a)$ so that $awa^{-1}$ moves $x_a$ away from $y_a$; only $1$ fixes $x_a$ and $y_a$. The segment
of the axis from $x_a$ to $awa^{-1}x_a$, and the one from $y_a$ to $aw^{-1}a^{-1}y_a$, avoid $\{x_a,y_a\}$,
which gives the two avoiding paths in $D_i$. The first segment contains an edge whose label has value
$l(a)=i$; it is missing from $D_{i+1}$, so by uniqueness of paths $x_a$ is not joined to $awa^{-1}x_a$ in
$D_{i+1}$. For $b\in A$ with $l(b)<i$ the labels on the axis of $bwb^{-1}$ have values at most
$u(b)<u(a)$, so this axis avoids the $H$-orbit of $\{x_a,y_a\}$, and $bwb^{-1}$ lies in a component
stabiliser for the action of $H$; so do its $H$-conjugates. Translating $(x_a,y_a)$ by $H$ gives the edges
for the conjugates of $awa^{-1}$. Thus \cref{lem:staggered} applies to $H$, which is finitely generated and
locally indicable: $H$ is generated by conjugates of $w$, so $H\le\nc w$, and as $T_{xy}\subseteq D_n$ it
gives $g=1$ for every $g\in H$ with $Q(g)$. The test yields both assertions.
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:A}] \path{TreeCombination}, \path{treeCombination}, \path{R0515}, \path{thm_tree_combination}, \path{graphCombination}, \path{groupCombination}, \path{hereditaryGroupCombination}, \path{CrossedProduct.isHughesFree_treeRep_of_isSylvesterDomain}, \path{CrossedProduct.graphCombination_of_isSylvesterDomain}, \path{CrossedProduct.hasPathRankBound}, \path{CrossedProduct.exists_subgroupTwist_of_isSylvesterDomain}, \path{groupCombination_of_graphCombination}, \path{hereditaryGroupCombination_of_graphCombination}, in \path{B0192/Statements/Main.lean}, \path{B0192/Main.lean}, \path{B0192/Verify.lean}, \path{P0071/Theorems.lean}, \path{B0192/GraphRing/Combination.lean}, \path{B0192/GraphRing/SylvesterCombination.lean}, \path{B0192/GraphRing/PathRank.lean}, \path{B0192/Reduction.lean}
\item[\cref{thm:B}] \path{OneRelatorGroups}, \path{oneRelatorGroups}, \path{R0519}, \path{thm_one_relator_groups}, \path{oneRelatorEmbedding}, \path{oneRelatorCoherence}, \path{hereditary_embedding_of_shortest_relator}, \path{oneRelatorCoherence_iff_alternating}, \path{oneRelatorCoherence_of_primitive_power}, \path{isCoherent_amalgam_power}, \path{isLeftCoherent_groupAlgebra_subgroup}, \path{isCoherent_groupAlgebra_of_left}, in \path{B0192/Statements/Main.lean}, \path{B0192/Main.lean}, \path{B0192/Verify.lean}, \path{P0071/Theorems.lean}, \path{B0192/GraphRing/Relators/Theorems.lean}, \path{B0192/GraphRing/OneRelatorReduction.lean}, \path{B0192/CrossedProduct/AlternatingReduction.lean}, \path{B0192/CrossedProduct/PrimitiveRelator.lean}, \path{B0192/CrossedProduct/AmalgamPower.lean}, \path{B0192/CrossedProduct/SubgroupCoherence.lean}, \path{B0192/CrossedProduct/VirtualFreeness.lean}
\item[\cref{thm:C}] \path{OneRelatorProducts}, \path{oneRelatorProducts}, \path{R0517}, \path{thm_one_relator_products}, \path{oneRelatorProductSubgroups}, \path{oneRelatorProductEmbedding}, \path{RelativeCombination.embeddable}, \path{poweredProductSubgroups}, \path{hereditarily_embeddable_power_subgroup_iff}, \path{hereditarily_embeddable_of_cyclic_factors}, \path{cor_product_quotient}, \path{cor_product_hereditary}, in \path{B0192/Statements/Main.lean}, \path{B0192/Main.lean}, \path{B0192/Verify.lean}, \path{P0071/Theorems.lean}, \path{B0192/GraphRing/Relators/Theorems.lean}, \path{B0192/GraphRing/RelativeCombination.lean}, \path{B0192/Complex/Power/Theorems.lean}, \path{B0192/CrossedProduct/PowerSubgroup.lean}, \path{B0192/CrossedProduct/TorsionFreePower.lean}, \path{P0071/Corollaries.lean}
\item[\cref{thm:D}] \path{ReducibleComplexes}, \path{reducibleComplexes}, \path{R0518}, \path{thm_reducible_complexes}, \path{infiniteComplexEmbedding}, \path{hereditaryFiniteRelations}, \path{complexEmbedding}, \path{complexCoherence}, \path{complexFlatDimension}, \path{PolygonalComplex.flatDimension_of_linnell}, \path{flatDimension_of_fox_derivatives}, \path{poweredProductCoherence}, \path{exists_power_retraction}, in \path{B0192/Statements/Main.lean}, \path{B0192/Main.lean}, \path{B0192/Verify.lean}, \path{P0071/Theorems.lean}, \path{B0192/Complex/FiniteRelations/Theorems.lean}, \path{B0192/Complex/Theorems.lean}, \path{B0192/Criteria/Complex/Theorems.lean}, \path{B0192/Criteria/Complex/FlatDimension.lean}, \path{B0192/Criteria/Complex/FlatResolution.lean}, \path{B0192/Criteria/Fox/FlatDimension.lean}, \path{B0192/Criteria/Powers/Theorems.lean}, \path{B0192/Criteria/Powers/Retract.lean}
\item[\cref{thm:E}] \path{LocallyCyclicEdgeCombination}, \path{locallyCyclicEdgeCombination}, \path{R0516}, \path{thm_locally_cyclic_edges}, \path{locallyCyclicCombination}, \path{TreeAction.exists_monoidHom_of_representatives}, \path{lewinCombination}, \path{CrossedProduct.exists_factorization_of_locallyCyclic}, \path{CrossedProduct.columnRank_le_of_incidence}, \path{CrossedProduct.rightRank_le_treeRep_of_adj}, in \path{B0192/Statements/Main.lean}, \path{B0192/Main.lean}, \path{B0192/Verify.lean}, \path{P0071/Theorems.lean}, \path{B0192/LocallyIndicable/LocallyCyclic.lean}, \path{B0192/LocallyIndicable/Combination.lean}, \path{B0192/GraphRing/Lewin.lean}, \path{B0192/CrossedProduct/LocallyCyclicFactorization.lean}, \path{B0192/GraphRing/IncidenceBound.lean}, \path{B0192/GraphRing/PathSpecialization.lean}
\item[\cref{thm:F}] \path{LinnellTreeDescent}, \path{linnellTreeDescent}, \path{R0520}, \path{thm_linnell_descent}, \path{localGraphDescent}, \path{CrossedProduct.graphDescent_of_unique_restrictions}, \path{CrossedProduct.exists_matrix_representation}, \path{CrossedProduct.isLinnell_treeRep_of_specialization}, \path{CrossedProduct.hasUniqueLinnell_of_fg}, \path{CrossedProduct.linnellTransversalBasis}, in \path{B0192/Statements/Main.lean}, \path{B0192/Main.lean}, \path{B0192/Verify.lean}, \path{P0071/Theorems.lean}, \path{B0192/Criteria/LocalDescent/Theorems.lean}, \path{B0192/Descent/Matrix.lean}, \path{B0192/Descent/Specialization.lean}, \path{B0192/CrossedProduct/LocalUniqueness.lean}, \path{B0192/Descent/Span.lean}
\item[\cref{def:groups}] \path{IsLocallyIndicable}, \path{IsLocallyCyclic}, \path{IsTorsionFreeGroup}, in \path{B0192/Statements/Main.lean}
\item[\cref{def:crossed}] \path{CrossedProduct}, \path{CrossedProduct.sub}, \path{CrossedProduct.subUnit}, \path{CrossedProduct.coefficientField}, \path{DivRep}, \path{DivRep.comp}, \path{DivRep.IsEpic}, in \path{B0192/Statements/Main.lean}
\item[\cref{def:rank}] \path{rightRank}, \path{blockRank}, \path{DivRep.IsUniversal}, \path{innerRank}, \path{IsSylvesterDomain}, in \path{B0192/Statements/Main.lean}
\item[\cref{def:hf}] \path{CrossedProduct.IsHughesFree}, \path{CrossedProduct.HasHughesFree}, \path{CrossedProduct.IsLinnell}, \path{CrossedProduct.HasUniqueLinnell}, \path{IsHughesFreeEmbeddable}, \path{IsHereditarilyHughesFreeEmbeddable}, \path{IsLewin}, in \path{B0192/Statements/Main.lean}
\item[\cref{def:treering}] \path{TreeAction}, \path{CrossedProduct.TreeGenerator}, \path{CrossedProduct.TreeRel}, \path{CrossedProduct.treeRing}, \path{CrossedProduct.treeRingOf}, \path{CrossedProduct.treeRep}, in \path{B0192/Statements/Main.lean}
\item[\cref{cor:homogeneous}] \path{HomogeneousTreeRel}, \path{homogeneousTreeRel_of_treeRel}, \path{cor_homogeneous_conj}, \path{treeRel_eq_of_homogeneousTreeRel}, \path{toHomogeneous}, \path{fromHomogeneous}, \path{cor_homogeneous_presentation}, in \path{P0071/Presentation.lean}
\item[\cref{def:admissible}] \path{OneRelatorProducts}, \path{ReducibleComplexes}, in \path{B0192/Statements/Main.lean}
\item[\cref{lem:facts}] \path{CrossedProduct.homogeneousUnits}, \path{CrossedProduct.degree}, \path{CrossedProduct.degree_surjective}, \path{CrossedProduct.degree_negOne}, \path{CrossedProduct.unitHom_negOne}, \path{CrossedProduct.unitClosure_eq_coefficientField}, \path{CrossedProduct.sub_subset_termSet}, \path{CrossedProduct.restrict}, \path{cor_degree_ker}, \path{CrossedProduct.exists_unique_ringEquiv_of_isHughesFree}, \path{hughesFree_restriction}, \path{CrossedProduct.isLinnell_coefficientRep}, \path{exists_ringEquiv_of_isUnit_iff}, \path{DivRep.IsUniversal.existsUnique_ringEquiv}, \path{LinearRepresentation.isAdmissible_bordered_iff}, \path{LinearRepresentation.value_bordered}, \path{sylvesterUniversal}, \path{DivRep.IsUniversal.rightRank_eq_innerRank}, \path{sylvesterMatrixRank}, in \path{B0192/CrossedProduct/HomogeneousUnits.lean}, \path{B0192/CrossedProduct/Restrict.lean}, \path{P0071/Corollaries.lean}, \path{B0192/CrossedProduct/Uniqueness.lean}, \path{B0192/Restriction.lean}, \path{B0192/Descent/Restriction.lean}, \path{B0192/Fraction/Universal.lean}, \path{B0192/Fraction/SingularKernel.lean}, \path{B0192/Sylvester/Universal.lean}, \path{B0192/Sylvester/MatrixRepresentation.lean}
\item[\cref{lem:complexity}] \path{RationalTerm.tree_lt_epsilonZero}, \path{RationalTerm.tree_mulRight}, \path{RationalTerm.tree_eq_of_equiv}, \path{RationalTerm.exists_isPrimitive}, \path{RationalTerm.isPrimitive_unitSet_subset}, \path{RationalTerm.expansionBounded}, \path{RationalTerm.expansion_value}, in \path{B0192/Rational/Complexity.lean}, \path{B0192/Rational/Primitive.lean}, \path{B0192/Rational/ExpansionTree.lean}, \path{B0192/Rational/ExpansionValue.lean}
\item[\cref{prop:direction}] \path{eq_zero_of_hasPowerIndependentCharacters}, \path{not_isLinearRelation}, \path{exists_smaller_relation}, \path{linearIndependent_of_isFinitelyPowerIndependent}, \path{isPowerIndependent_of_finitely}, \path{hasPowerIndependentCharacters}, \path{exists_value_eq}, \path{exists_normalized}, \path{coefficient_relation}, \path{exists_relation_of_expansion}, \path{SkewLaurentPolynomial.exists_ringHom_closure}, \path{CrossedProduct.isFinitelyPowerIndependent_of_isHughesFree}, \path{CrossedProduct.isLinnell_of_isHughesFree}, \path{CrossedProduct.isHughesFree_of_isLinnell}, in \path{B0192/Hughes/CosetIndependence.lean}, \path{B0192/Hughes/Independence.lean}, \path{B0192/Hughes/UnitClosure.lean}, \path{B0192/Hughes/Relation.lean}, \path{B0192/Hughes/Expansion.lean}, \path{B0192/Hughes/ExpansionDescent.lean}, \path{B0192/SkewLaurent/Polynomial.lean}, \path{B0192/CrossedProduct/Linnell.lean}, \path{B0192/CrossedProduct/LinnellHughesFree.lean}
\item[\cref{lem:ultra-rank}] \path{isCosetIndependent_of_eventually_rank}, \path{eventualKernel}, \path{laurentTwist}, \path{IsCosetIndependent}, in \path{B0192/Hughes/RankTwist.lean}, \path{B0192/Hughes/CharacterGroup.lean}, \path{B0192/Hughes/LaurentTwist.lean}, \path{B0192/Hughes/CyclicQuotient.lean}
\item[\cref{lem:eventual-kernel}] \path{exists_powerIndependentAlong_of_eventualKernel}, \path{exists_finite_kernel_intersection}, \path{eventually_kernel_le}, \path{IsCosetIndependent.of_finite_intersection}, \path{IsCosetIndependent.along}, \path{IsCosetIndependent.of_cyclic_quotient}, \path{IsPowerIndependentAlong}, in \path{B0192/Hughes/LimitCharacter.lean}, \path{B0192/Hughes/CharacterGroup.lean}, \path{B0192/Hughes/KernelIntersection.lean}, \path{B0192/Hughes/CyclicQuotient.lean}, \path{B0192/Hughes/Independence.lean}
\item[\cref{prop:matrix}] \path{CrossedProduct.isHughesFree_iff_subgroupTwist}, \path{CrossedProduct.subgroupTwist}, \path{CrossedProduct.rightRank_le_subgroupTwist}, \path{CrossedProduct.subgroupTwist_homogeneous}, \path{CrossedProduct.rightRank_subgroupTwist_of_isHughesFree}, \path{CrossedProduct.columnRank_le_twist}, \path{SkewLaurentPolynomial.columnRank_evalOne_le}, \path{CrossedProduct.exists_twist_of_isHughesFree}, \path{CrossedProduct.isHughesFree_iff_rankPreservingTwists}, \path{IsPowerIndependent.exists_central_twist}, \path{exists_matrix_rank_sum}, \path{HasRankPreservingTwists.exists_powerIndependentAlong}, \path{CrossedProduct.isLinnell_of_powerIndependentCharacters}, in \path{B0192/CrossedProduct/MatrixCriterion.lean}, \path{B0192/CrossedProduct/SubgroupTwist.lean}, \path{B0192/CrossedProduct/LaurentPolynomial.lean}, \path{B0192/SkewLaurent/Specialization.lean}, \path{B0192/CrossedProduct/RankTwist.lean}, \path{B0192/Hughes/CentralTwist.lean}, \path{B0192/Sylvester/BlockDiagonal.lean}, \path{B0192/Hughes/RankTwist.lean}, \path{B0192/GraphRing/Characters.lean}
\item[\cref{lem:transversal}] \path{span_eq_top_of_mul_mem}, \path{CrossedProduct.span_transversal}, \path{CrossedProduct.linnellTransversalBasis}, \path{CrossedProduct.exists_ringHom_of_transversal}, \path{CrossedProduct.virtuallyLocallyIndicableUniqueness}, \path{map_mul_of_division_generators}, \path{CrossedProduct.exists_extension_of_isLinnell}, in \path{B0192/Descent/Span.lean}, \path{B0192/Descent/Uniqueness.lean}, \path{B0192/Descent/ScalarExtension.lean}, \path{B0192/Descent/VertexExtension.lean}
\item[\cref{lem:treerep}] \path{CrossedProduct.existsUnique_treeRingHom}, \path{CrossedProduct.exists_vertexConjugation}, \path{CrossedProduct.VertexDiagram}, \path{CrossedProduct.nonempty_vertexDiagram}, \path{InvolutiveGraph.pathShift}, \path{InvolutiveGraph.pathShift_maximal}, \path{CrossedProduct.VertexDiagram.nonempty_representation}, \path{CrossedProduct.nontrivial_treeRing_of_isLinnell}, \path{CrossedProduct.VertexDiagram.Representation.evaluate_map_emptyVector}, \path{CrossedProduct.VertexDiagram.Representation.injective_map_emptyVector}, in \path{B0192/GraphRing/UniversalProperty.lean}, \path{B0192/GraphRing/VertexConjugation.lean}, \path{B0192/GraphRing/EdgeDivisionRing.lean}, \path{B0192/GraphRing/PathShift.lean}, \path{B0192/GraphRing/PathRepresentation.lean}, \path{B0192/GraphRing/FaithfulRepresentation.lean}
\item[\cref{lem:local-column}] \path{CrossedProduct.VertexDiagram.eq_zero_of_no_local_column}, \path{CrossedProduct.VertexDiagram.satisfiesNullity_of_no_local_column}, \path{CrossedProduct.VertexDiagram.Representation.hasLocalColumn}, \path{CrossedProduct.VertexDiagram.IsEdgeColumn}, \path{CrossedProduct.VertexDiagram.HasLocalColumn}, \path{CrossedProduct.VertexDiagram.Representation.exists_incoming_coefficient}, \path{InvolutiveGraph.pathShift_maximal}, \path{CrossedProduct.IsVertexEntry}, in \path{B0192/GraphRing/ColumnInjectivity.lean}, \path{B0192/GraphRing/LocalColumn.lean}, \path{B0192/GraphRing/IncomingCoefficient.lean}, \path{B0192/GraphRing/PathShift.lean}, \path{B0192/GraphRing/VertexEntry.lean}
\item[\cref{prop:finite-quotient}] \path{CrossedProduct.isSylvesterDomain_treeRing_iff}, \path{CrossedProduct.HasPathNullity.walk}, \path{NullityBound.of_single_extension}, \path{CrossedProduct.isSylvesterDomain_treeRing_of_nullity}, \path{isSylvesterDomain_of_divisionClosure}, \path{isSylvesterDomain_of_generators}, \path{NullityBound.of_stabilization}, \path{NullityBound.of_schurComplement}, \path{nullityBound_of_withInverses}, \path{CrossedProduct.VertexDiagram.satisfiesNullity_incidenceColumns}, \path{TreeAction.finite_edgeOrbit}, \path{CrossedProduct.isSylvesterDomain_treeRing_of_finiteQuotient}, in \path{B0192/GraphRing/PathNullity.lean}, \path{B0192/GraphRing/DivisionClosure.lean}, \path{B0192/Sylvester/DivisionClosure.lean}, \path{B0192/Sylvester/Generators.lean}, \path{B0192/Sylvester/Split.lean}, \path{B0192/Sylvester/Inverse.lean}, \path{B0192/GraphRing/ColumnElimination.lean}, \path{B0192/Tree/EdgeOrbit.lean}, \path{B0192/GraphRing/Sylvester.lean}
\item[\cref{lem:subtree}] \path{TreeAction.subtree}, \path{TreeAction.exists_finset_orbitHull}, \path{TreeAction.exists_stabilizer_le_subtree}, \path{CrossedProduct.exists_equiv_subtree}, \path{TreeAction.exists_subtree_hasFiniteQuotient}, \path{CrossedProduct.existsUnique_restrictTreeRingHom}, \path{CrossedProduct.exists_reduced_treeRingHom}, \path{CrossedProduct.isSylvesterDomain_treeRing_of_eventually}, \path{CrossedProduct.eventually_innerRank_restrictedTreeMap}, \path{isSylvesterDomain_of_reducedProduct}, \path{cor_fg_eventually_le}, in \path{B0192/Tree/Subtree.lean}, \path{B0192/Tree/Projection.lean}, \path{B0192/GraphRing/Subtree.lean}, \path{B0192/Tree/FiniteQuotient.lean}, \path{B0192/GraphRing/Restriction.lean}, \path{B0192/GraphRing/Approximation.lean}, \path{B0192/GraphRing/Limit.lean}, \path{B0192/Sylvester/Approximation.lean}, \path{P0071/Corollaries.lean}
\item[\cref{lem:restrict-rank}] \path{columnRank_le_of_block_restriction}, \path{columnRank_restriction}, \path{columnRank_mul_add_finrank}, \path{columnRank_blockDiagonal'_of_pivot}, in \path{B0192/Hughes/KernelTwist.lean}, \path{B0192/Sylvester/RestrictionRank.lean}, \path{B0192/Sylvester/BlockRestriction.lean}
\item[\cref{lem:vary}] \path{CrossedProduct.hasIncidenceRankFormula_treeRing}, \path{HasIncidenceRankFormula}, \path{CrossedProduct.exists_edge_derivation}, \path{mul_derivation_mul_eq_zero}, \path{IndependentRowsOver.exists_endomorphisms}, in \path{B0192/GraphRing/IncidenceFormula.lean}, \path{B0192/Hughes/IncidenceCharacter.lean}, \path{B0192/GraphRing/EdgeVariation.lean}, \path{B0192/Sylvester/Derivation.lean}, \path{B0192/Sylvester/RowSeparation.lean}
\item[\cref{lem:transport}] \path{exists_edgeTwist}, \path{isEdgeTwist_zero}, \path{isEdgeTwist_one}, \path{IsEdgeTwist}, \path{twistRelation_of_edge}, \path{TwistRelation}, \path{IsCharacterTwist}, \path{exists_characterTwist}, \path{exists_factorization_of_unitClosure}, \path{eq_zero_of_trivial_twist}, \path{exists_smaller_of_monomial_twist}, \path{exists_twist_coefficient}, in \path{B0192/Hughes/EdgeTwist.lean}, \path{B0192/Hughes/EdgeCoefficient.lean}, \path{B0192/Hughes/StabilizerTwist.lean}, \path{B0192/Hughes/CharacterTwist.lean}, \path{B0192/Hughes/Monomial.lean}, \path{B0192/Hughes/PrimitiveCoefficient.lean}, \path{B0192/Hughes/TwistCoefficient.lean}
\item[\cref{lem:transport-rank}] \path{columnRank_eq_of_translated_twists}, \path{columnRank_eq_of_stabilizer_twists}, \path{TwistRelation.eq_zero_of_not_iff}, \path{TwistRelation.exists_normalization}, in \path{B0192/Hughes/IncidenceComparison.lean}, \path{B0192/Hughes/OrbitRank.lean}, \path{B0192/Hughes/StabilizerTwist.lean}
\item[\cref{prop:incidence}] \path{CrossedProduct.exists_subgroupTwist_of_edge_support}, \path{TreeAction.exists_edgePartition}, \path{CrossedProduct.exists_subgroupTwist_of_incidence}, \path{exists_incidence_character}, \path{exists_kernel_twist}, \path{exists_simultaneous_twist}, \path{columnRank_eq_of_incidence_twists}, \path{columnRank_add_le_fromCols}, \path{columnRank_fromCols_le_of_annihilator}, \path{exists_normalized_factorization}, in \path{B0192/GraphRing/EdgeSupport.lean}, \path{B0192/Tree/EdgePartition.lean}, \path{B0192/GraphRing/IncidenceRank.lean}, \path{B0192/Hughes/IncidenceCharacter.lean}, \path{B0192/Hughes/KernelTwist.lean}, \path{B0192/Hughes/SimultaneousTwist.lean}, \path{B0192/Hughes/IncidenceComparison.lean}, \path{B0192/Sylvester/NormalizedFactorization.lean}
\item[\cref{cor:free-stabilisers}] \path{lewin_subgroups_of_free_stabilizers}, \path{IsAmalgam.lewin_subgroups}, \path{IsHNN.lewin_subgroups}, \path{cor_free_vertices_lewin}, in \path{B0192/GraphRing/FreeStabilizers.lean}, \path{P0071/Corollaries.lean}
\item[\cref{cor:incidence}] \path{cor_incidence_minimizers}, \path{cor_incidence_local_sum}, \path{CrossedProduct.isBlockIncidenceRank_treeRing}, \path{HasIncidenceRankFormula.minimizers}, \path{blockIncidenceCost_bound}, \path{CrossedProduct.blockIncidenceCost_eq_sum}, in \path{P0071/Incidence.lean}, \path{B0192/Criteria/Incidence/Theorems.lean}, \path{B0192/Criteria/Incidence/Rank.lean}, \path{B0192/Criteria/Incidence/Minimizer.lean}, \path{B0192/Criteria/Incidence/LocalCost.lean}
\item[\cref{lem:staggered}] \path{TreeAction.IsStaggered}, \path{TreeAction.relatorsBefore}, \path{TreeAction.IsStaggered.generation}, \path{TreeAction.exists_component_retraction}, \path{TreeAction.componentStabilizer_fg}, \path{TreeAction.detectsCharacters_of_edge_complement}, \path{TreeAction.exists_generator_of_edge_orbit}, \path{TreeAction.edge_relator_reduction}, \path{TreeAction.detectsCharacters_of_paths}, \path{TreeAction.trivial_stabilizers_of_nonpower}, in \path{B0192/Tree/StaggeredRelators.lean}, \path{B0192/Tree/StaggeredInduction.lean}, \path{B0192/Tree/ComponentRetraction.lean}, \path{B0192/Tree/ComponentCharacters.lean}, \path{B0192/Tree/EdgeOrbitGenerator.lean}, \path{B0192/Tree/EdgeRelator.lean}, \path{B0192/Tree/EdgeOrbitReduction.lean}
\item[\cref{prop:deletion}] \path{TreeAction.relator_deletion}, \path{TreeAction.EdgeEmbedding.IsPeriod.deletion}, \path{TreeAction.EdgeEmbedding.IsPeriod.staggered}, \path{TreeAction.EdgeEmbedding.IsPeriod}, \path{TreeAction.EdgeEmbedding.period_of_path}, \path{StrictlyOrderedTranslates.exists_bounds}, \path{StrictlyOrderedTranslates.exists_invariant}, \path{ordered_quotient_criterion}, \path{exists_conjugates_of_mem_normalClosure}, \path{StrictlyOrderedTranslates}, \path{exists_ordered_transversal}, \path{isLocallyIndicable_iff_ordered_relators}, \path{DetectsCharacters}, \path{exists_subgroup_detecting_characters}, \path{exists_fg_subgroup_of_characters}, \path{isLocallyIndicable_iff_finite_relations}, \path{exists_ordered_translates}, in \path{B0192/Tree/RelatorDeletion.lean}, \path{B0192/Tree/PeriodQuotient.lean}, \path{B0192/Tree/TranslatedFiltration.lean}, \path{B0192/Tree/EdgeSegment.lean}, \path{B0192/Tree/TranslatedPath.lean}, \path{B0192/LocallyIndicable/TranslatedExtrema.lean}, \path{B0192/LocallyIndicable/OrderedQuotient.lean}, \path{B0192/LocallyIndicable/OrderedTransversal.lean}, \path{B0192/LocallyIndicable/OrderedRelators.lean}, \path{B0192/LocallyIndicable/ConjugateCharacters.lean}, \path{B0192/LocallyIndicable/CharacterExtension.lean}, \path{B0192/LocallyIndicable/FiniteRelations.lean}, \path{B0192/LocallyIndicable/CosetOrder.lean}
\item[\cref{lem:extension}] \path{hasHughesFree_of_quotient}, \path{extensionCombination}, \path{CrossedProduct.isHughesFree_quotientRep}, \path{isLocallyIndicable_of_quotient}, \path{ExtensionCombination}, \path{ExtensionClosure}, \path{extensionClosure}, \path{isHughesFreeEmbeddable_of_quotient}, \path{isHereditarilyHughesFreeEmbeddable_of_ker}, \path{hasHughesFree_of_free_quotient}, \path{isLewin_freeGroup}, \path{exists_freeGroupHom_of_character}, \path{hasHughesFree_of_character}, in \path{B0192/CrossedProduct/GroupExtension.lean}, \path{B0192/Propositions.lean}, \path{B0192/CrossedProduct/ExtensionClosure.lean}, \path{B0192/GraphRing/FreeQuotient.lean}, \path{B0192/GraphRing/IntegralCharacter.lean}
\item[\cref{lem:vertex-assembly}] \path{TreeAction.relators_of_vertices}, \path{TreeAction.relatorConclusion_of_vertex}, \path{TreeAction.RelativeImage}, \path{TreeAction.relativeImage_of_vertices}, \path{TreeAction.exists_vertex_quotient}, \path{TreeAction.exists_normalClosure_basis}, \path{TreeAction.StabilizerQuotient.exists_stabilizer_representation}, \path{TreeAction.StabilizerQuotient.exists_quotient_action}, \path{HasCohenLyndonBasis}, in \path{B0192/GraphRing/VertexRelators.lean}, \path{B0192/GraphRing/RelativeTreeQuotient.lean}, \path{B0192/Tree/VertexQuotient.lean}, \path{B0192/Tree/NormalClosureBasis.lean}, \path{B0192/Tree/StabilizerRepresentation.lean}, \path{B0192/Tree/StabilizerKernel.lean}, \path{B0192/GraphRing/RelatorBasis.lean}
\item[\cref{lem:star}] \path{TreeAction.relatorConclusion_of_pathSubgroup}, \path{TreeAction.incidenceTree}, \path{TreeAction.pathSubgroup}, \path{TreeAction.edgeTransporters}, in \path{B0192/Tree/IncidenceAction.lean}, \path{B0192/Tree/EdgeTransporters.lean}
\item[\cref{lem:height-cover}] \path{TreeAction.EdgeEmbedding.exists_heightCover}, \path{TreeAction.EdgeEmbedding.heightCover}, \path{TreeAction.IntervalCover}, \path{TreeAction.IntervalCover.tree}, \path{componentGraph_isTree}, \path{HasIntervalSupport}, \path{componentGraph}, in \path{B0192/Tree/HeightInterval.lean}, \path{B0192/Tree/IntervalAction.lean}, \path{B0192/Tree/ComponentTree.lean}, \path{B0192/Tree/ComponentGraph.lean}
\item[\cref{prop:transporter}] \path{TreeRelator}, \path{treeRelator}, \path{TreeAction.relatorConclusion}, \path{TreeAction.relatorConclusion_of_bound}, \path{TreeAction.RelatorConclusion}, \path{TreeAction.zpowers_eq_top_of_detects}, \path{TreeAction.relatorConclusion_of_cyclic}, \path{TreeAction.transporters_split}, \path{TreeAction.FreeOnEdges.transporters_lt}, \path{TreeAction.IntervalCover.vertexKernel_trivial_on_edges}, \path{TreeAction.relatorConclusion_of_character}, \path{TreeAction.relativeImage_of_character}, \path{exists_cyclic_cover_presentation}, in \path{B0192/Propositions.lean}, \path{B0192/GraphRing/Relators/Theorems.lean}, \path{B0192/GraphRing/TreeRelator.lean}, \path{B0192/GraphRing/CyclicRelator.lean}, \path{B0192/Tree/EdgeTransporters.lean}, \path{B0192/Tree/IntervalQuotient.lean}, \path{B0192/GraphRing/CharacterRelators.lean}, \path{B0192/GraphRing/CyclicCover.lean}
\item[\cref{def:coherent}] \path{IsLeftCoherent}, \path{IsCoherent}, \path{freeScalarExtension}, \path{HasRightFlatDimensionLEOne}, \path{ReducibleComplexes}, in \path{B0192/Statements/Main.lean}
\item[\cref{cor:exactness}] \path{flatDimension_iff_exact}, \path{cor_flat_dimension_customary}, in \path{B0192/Criteria/Complex/FlatResolution.lean}, \path{P0071/Complexes.lean}
\item[\cref{lem:fox}] \path{exists_fox_derivative}, \path{boundary_fox_derivative}, \path{ker_boundary_eq_span}, in \path{B0192/CrossedProduct/FoxDerivative.lean}, \path{B0192/CrossedProduct/FoxExactness.lean}
\item[\cref{lem:independent}] \path{HasIndependentResolution}, \path{second_syzygy_extension}, \path{flatDimension_of_independent_resolution}, \path{extend_of_independent_boundary}, \path{isLeftCoherent_of_independent_boundary}, in \path{B0192/Criteria/FlatDimension.lean}, \path{B0192/CrossedProduct/IndependentBoundary.lean}
\item[\cref{lem:graded-sum}] \path{exists_columnRank_le_sum_of_homogeneous_entries}, \path{linearIndependent_sum_of_homogeneous_entries}, in \path{B0192/Hughes/GradedRank.lean}, \path{B0192/Hughes/GradedIndependence.lean}
\item[\cref{prop:norm}] \path{PowerPresentationCoherence}, \path{powerPresentationCoherence}, \path{isLeftCoherent_of_norm_family}, \path{flatDimension_of_triangular_boundary}, \path{flatDimension_of_fox_derivatives}, \path{groupAlgebra}, \path{fox_derivative_pow}, \path{mem_range_boundary_iff}, \path{fox_derivative_ext}, \path{isLeftCoherent_groupAlgebra_of_finiteIndex}, \path{isLeftCoherent_groupAlgebra_subgroup}, \path{isCoherent_groupAlgebra_of_left}, \path{exists_second_syzygy_maps}, \path{fg_of_projective_of_extend}, \path{isLeftCoherent_of_resolution}, \path{exists_diagonal_basis_regular}, \path{exists_diagonal_basis_restrict}, \path{diagonalMap_range}, \path{diagonal_orbit_sigma}, \path{linearIndependent_sigma_of_projection}, \path{scalarCoordinates_translate}, \path{diagonalMap_sum_translate}, \path{linearIndependent_diagonal_boundary}, \path{bijective_rightTranslate}, \path{linearIndependent_induced_norm}, \path{injective_sum_inducedTranslation}, \path{CrossedProduct.linearIndependent_translates}, \path{columnRank_eq_of_homogeneous_entries}, \path{columnRank_le_of_lowest_degree}, \path{diagonal_orbit_family}, \path{linearIndependent_of_fiber_projection}, in \path{B0192/Propositions.lean}, \path{B0192/Criteria/Powers/Presentation.lean}, \path{B0192/Criteria/Powers/Boundary.lean}, \path{B0192/Criteria/Fox/FlatDimension.lean}, \path{B0192/CrossedProduct/GroupAlgebra.lean}, \path{B0192/CrossedProduct/FoxResolution.lean}, \path{B0192/CrossedProduct/PowerBoundary.lean}, \path{B0192/CrossedProduct/FiniteIndexTransfer.lean}, \path{B0192/CrossedProduct/SubgroupCoherence.lean}, \path{B0192/CrossedProduct/VirtualFreeness.lean}, \path{B0192/CrossedProduct/SecondSyzygy.lean}, \path{B0192/CrossedProduct/ProjectiveKernel.lean}, \path{B0192/CrossedProduct/Resolution.lean}, \path{B0192/CrossedProduct/DiagonalRestriction.lean}, \path{B0192/CrossedProduct/DiagonalExactness.lean}, \path{B0192/Criteria/Powers/Orbit.lean}, \path{B0192/CrossedProduct/DiagonalCoordinates.lean}, \path{B0192/CrossedProduct/DiagonalBoundary.lean}, \path{B0192/CrossedProduct/NormOrbit.lean}, \path{B0192/CrossedProduct/InducedNorm.lean}, \path{B0192/CrossedProduct/InducedTranslation.lean}, \path{B0192/CrossedProduct/GradedAction.lean}, \path{B0192/Hughes/GradedMatrix.lean}, \path{B0192/Hughes/LowestDegree.lean}, \path{B0192/Criteria/DiagonalFamily.lean}
\item[\cref{def:complex}] \path{EdgePath}, \path{EdgePath.word}, \path{EdgePath.edges}, \path{PolygonalComplex}, \path{PolygonalComplex.Path}, \path{PolygonalComplex.relations}, \path{PolygonalComplex.Presentation}, \path{PolygonalComplex.projection}, \path{PolygonalComplex.loops}, \path{PolygonalComplex.FundamentalGroup}, \path{PolygonalComplex.IsReducible}, \path{PolygonalComplex.HasNoProperPowers}, in \path{B0192/Statements/Main.lean}
\item[\cref{def:homotopy}] \path{PolygonalComplex.Homotopic}, \path{PolygonalComplex.pathSetoid}, \path{PolygonalComplex.PathClass}, in \path{B0192/Complex/Homotopy.lean}
\item[\cref{cor:paths}] \path{cor_path_quotient}, \path{PolygonalComplex.Homotopic.projection_eq}, \path{PolygonalComplex.PathClass.loop_evaluation}, \path{PolygonalComplex.PathClass.homotopic_iff_projection_eq}, \path{PolygonalComplex.PathClass.exists_equiv_loops}, in \path{P0071/Complexes.lean}, \path{B0192/Complex/Homotopy.lean}, \path{B0192/Complex/FundamentalGroup.lean}
\item[\cref{lem:edge-deletion}] \path{PolygonalComplex.exists_loop_retraction}, \path{PolygonalComplex.isHNN_of_avoids}, \path{PolygonalComplex.exists_path_avoiding}, \path{PolygonalComplex.reachable_cosets}, \path{PolygonalComplex.exists_conjugate_path}, in \path{B0192/Complex/Paths.lean}, \path{B0192/Complex/EdgeDeletion.lean}, \path{B0192/Complex/PathLabels.lean}, \path{B0192/Complex/Subtree.lean}
\item[\cref{lem:prefix}] \path{OneRelatorProductPrefixes}, \path{syllablePrefixes}, \path{oneRelatorProductPrefixes}, \path{distinct_prefixes_of_factor_injections}, \path{freeOn_of_factor_injections}, \path{subpresentation_translates}, \path{exists_edge_labels}, \path{nodup_of_prefix_values}, in \path{B0192/Propositions.lean}, \path{B0192/Tree/OneRelatorProduct/Theorems.lean}, \path{B0192/GraphRing/DistinctPrefixes.lean}, \path{B0192/GraphRing/LetterDeletion.lean}, \path{B0192/Tree/TranslatedPresentation.lean}, \path{B0192/Tree/TranslationAction.lean}, \path{B0192/Tree/PrefixValues.lean}
\item[\cref{lem:disk-derivative}] \path{PolygonalComplex.exists_derivative_of_reducible}, \path{PolygonalComplex.exists_derivative_delete_disk}, \path{IsHNN.derivative_of_conjugate}, \path{IsHNN.derivative_of_mixed}, \path{derivative_ne_zero_of_nodup}, \path{exists_derivative_of_injective}, in \path{B0192/Criteria/Complex/Theorems.lean}, \path{B0192/Criteria/RelatorDerivative.lean}, \path{B0192/Criteria/RelativeDerivative.lean}, \path{B0192/Criteria/DerivativeRestriction.lean}
\item[\cref{lem:witness}] \path{exists_map_nat_ne_one}, \path{exists_finite_order_image}, \path{finite_quotient_power_relator}, \path{IntegralMatrix.shearUnit_cone}, \path{IntegralMatrix.injective_lift_generator}, \path{IntegralMatrix.reduceUnit_lift_generator}, \path{IntegralMatrix.reduction_pow_eq_one_iff}, \path{IntegralMatrix.exists_orderOf_reduceUnit}, in \path{B0192/Tree/RootOrder.lean}, \path{B0192/Tree/IntegralRepresentation.lean}, \path{B0192/Tree/Congruence.lean}
\item[\cref{cor:free-vertices}] \path{PowerRelatorSubgroups}, \path{powerRelatorSubgroups}, \path{isCoherent_conjugacy_power}, \path{cor_two_relator_families}, in \path{B0192/Propositions.lean}, \path{B0192/CrossedProduct/PowerRelator.lean}, \path{B0192/CrossedProduct/HNNPower.lean}, \path{P0071/Corollaries.lean}
\end{itemize}
\end{small}